\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.04in,headheight=15pt,headsep=18pt]{geometry}
\usepackage{xcolor,fancyhdr,tikz,booktabs}
\usepackage[bookmarksnumbered=true,colorlinks=true,linkcolor=blue!42!black,citecolor=green!30!black,urlcolor=blue!45!black,pdfauthor={Rishi Ulin},pdftitle={Voronoi's conjecture for parallelohedra I. Dimension six}]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}
\newcommand{\vol}{\operatorname{vol}}\newcommand{\Vor}{\operatorname{Vor}}
\newcommand{\relint}{\operatorname{relint}}\newcommand{\inter}{\operatorname{int}}
\newcommand{\lin}{\operatorname{span}}\newcommand{\D}{\mathcal D}
\newcommand{\F}{\mathbb F}\newcommand{\TT}{\T\times\T}

\title{Voronoi's conjecture for parallelohedra I\\[4pt]\large Dimension six}
\author{Rishi Ulin}
\date{\small Draft of December 28, 2026}
\begin{document}
\maketitle
\begin{abstract}
We present a proposed proof of Voronoi's conjecture in dimension six.
The main difficulty is to scale facet normals consistently around
the edges of a tiling. On a product of two triangles the equations
leave one ratio undetermined. We compare this ratio around the
corresponding polygon and adjust the choices simultaneously at its edges.
Separate arguments treat a free direction and a cubical dual three-cell.
We also give a criterion in arbitrary dimension for passing from local
scalings to a single quadratic form.
\end{abstract}

\section{Introduction}
Let $P$ be a full-dimensional convex polytope in $\R^d$. If some family
of translates of $P$ covers $\R^d$ with pairwise disjoint interiors,
we call $P$ a \emph{parallelohedron}. A full lattice is the set of
integer combinations of a basis of $\R^d$. Its Voronoi cell at zero is
\[
 \Vor(\Lambda)=\{x\in\R^d:2\langle x,t\rangle\le
                    \langle t,t\rangle\text{ for all } t\in\Lambda\}.
\]
These inequalities say that zero is a nearest lattice point to $x$.
The translates by $\Lambda$ form a tiling. Voronoi \cite{Vor} asked whether
this construction, followed by an affine change of coordinates,
gives every parallelohedron. We call such a polytope \emph{affinely
Voronoi}. The proposed result of this paper is the following.

\begin{thm}\label{main}
For every six-dimensional parallelohedron $P_0$ there exist a full
lattice $\Lambda'$ in $\R^6$ and an invertible affine map $A$ such that
$A(P_0)=\Vor(\Lambda')$.
\end{thm}

Voronoi \cite{Vor} treated primitive tilings, in which exactly
$d+1$ tiles meet at every vertex. Zhitomirskii \cite[Satz~II]{Z}
required only that three tiles meet at every face of codimension
two. Ordine \cite{Ot} proved the conjecture when neither a cube nor
a triangular prism occurs as a dual three-cell
\cite[Theorem~1]{O}. Erdahl \cite[Theorem~1.1]{Erd} proved it for
zonotopes in every dimension. We will not assume any of these
restrictions.

Delaunay \cite[part~II, Th\'eor\`eme~II]{Del} settled dimension four.
Garber and Magazinov \cite{GM} gave another proof in that dimension
and outlined the argument in dimension five. We use Garber's
five-dimensional theorem \cite[Theorem~4.1]{G} for products and
projections.

Here is the geometric difficulty. Suppose two neighboring tiles have
centers $0,t$. In a Voronoi tiling their common facet is perpendicular
to $t$. After a change of coordinates there must be one positive
definite symmetric matrix $Q$ such that every such facet has normal
$Qt$. The incidences tell us which facets meet. To construct
$Q$ we must also determine relative lengths for their normals.
The ambiguity already arises at a face of codimension two where four
tiles meet. The four centers give a parallelogram. Opposite
sides must be assigned equal lengths, but the two directions can
be scaled independently.

The product of the ratios along a closed path is its gain.
The $\pi$-surface is obtained from the boundary of $P$ by deleting
the closed ridges at which four tiles meet and identifying antipodal
points. On this surface the affine Voronoi property is equivalent to
unit gain on every generic closed path \cite[Proposition~2.8]{V}.
Garber, Gavrilyuk and Magazinov \cite[Theorem~4.6]{GGM} showed that
it suffices for half-belt cycles to generate the first rational
homology of this surface. Such a cycle goes halfway around a belt
of six facets, ending at the facet opposite the first one. Garber
\cite[Theorem~6.1]{G4} verified the hypothesis in dimension four
using the classification in that dimension.

Dutour Sikiri\'c, Garber and Magazinov \cite[Lemma~3.6 and
Theorem~3.7]{V} place the logarithms of the ratios on the Venkov
complex. Its triangles are prescribed by the dual three-cells.
For $d\ge4$, vanishing of the first real cohomology suffices because
it makes this cocycle exact. The half-belt hypothesis implies the
vanishing \cite[Lemmas~4.3 and~6.4]{V}. If cohomology is nonzero
one must still test the particular geometric cocycle.

There is another way to control the ratios. If all the stars of
faces in two consecutive codimensions $k,k+1$ admit scalings unique
up to a common factor in each star, Grishukhin's criterion gives a
global scaling \cite[Theorem~1]{GrO}. See also \cite{GrU}.
The products of triangles that arise below may have a free ratio.
We must therefore make compatible choices in several stars at once.

\subsection{Idea of the proof}
We use the face-to-face lattice tiling associated to $P_0$. For a face
$J$ the \emph{dual cell} $\D(J)$ records the incident tiles and their
common faces in reverse order. An edge in dimension six gives a dual
five-cell, and a polygon gives a dual four-cell. A local scaling
assigns a vector to each directed edge of a dual cell, pointing
normally across the corresponding facet. The vectors must add to zero
on every two-face.

First consider a \emph{free direction}, one in which we can add a
nondegenerate segment to the tile by Minkowski addition and still tile
by translations. Garber \cite[Theorem~5.2 and Lemma~5.3]{G}
used a classification in dimension five to pass from an equivalence
of tilings to an affine realization. We use the description of a
lift by Grishukhin and Danilov \cite{GD}. We compare two successive
layers, including where their projected walls coincide, to recover
the missing coefficients of the quadratic form directly. The other preliminary
case occurs when eight tiles around a three-face give a cube as dual
cell. The binary subspace used in \cite[Lemma~6.1]{G} has dimension
four. In dimension six this leaves two dimensions in the quotient.
We use sections through the corners of the cube to determine the form.
The two arguments have consequences beyond dimension six.
Theorem~\ref{Free_Directions:main} lifts an affine realization of a
projection along a free direction in every dimension. By
Theorem~\ref{Product_Cells:num1}, a three-face with cubical dual cell
also suffices in every dimension $d\ge4$.

In the remaining case we choose scalings separately around each
tiling edge. On a triangular prism the two triangular bases have
prescribed ratios, but its three parallel edges can be scaled together.
We measure the disagreement across each prism and use the two
endpoints of the tiling edge to separate the directions in which
disagreements can occur. This lets us correct them one direction at a time.

Now consider a polygon $F$ whose dual four-cell is a product of two
triangles. Each edge of $F$ gives a value for the relative scale of
its two factors. An edge whose dual is a triangle times a tetrahedron
admits a change of relative scale. The same change acts on \emph{four}
polygons, one for each triangular face of the tetrahedron. We first
show that the other edges of each polygon prescribe a common value.
We then compare the prescriptions at both ends of a product edge.
Finally we show how agreement on these products suffices to recover
one length per facet pair.

\paragraph{Status.}
This is an AI-assisted proof draft. The conclusions in dimensions six
and seven in this series require independent mathematical review.
The finite incidence arguments below are given by hand.
\par\begingroup\small\tableofcontents\endgroup

\section{Dual cells and the quadratic form}\label{setup}
\subsection{The canonical tiling}
Minkowski \cite{Min} established central symmetry of the tile and
its facets in the face-to-face setting. Venkov \cite{Ven} and,
independently, McMullen \cite[Theorems~1--2]{Mc} treated arbitrary
translational tilings. See also McMullen's acknowledgement of
priority \cite{McP}. A convex polytope tiles by translations if and
only if it and all its facets are centrally symmetric and projection
along the direction space of each ridge gives a parallelogram or a
centrally symmetric hexagon. The theorem also gives the following
reduction to a lattice tiling.

After translating the center $o$
of the given tile $P_0$ to zero, the resulting tile $P=-P$ has a
face-to-face tiling $P+\Lambda$ by a full lattice, with one tile at
zero. Face-to-face means that any two intersecting tiles meet in a
face of each. See \cite[\S2, after Definition~2.1]{G}.

In these coordinates the tiling is unique. Indeed the neighbor across
a facet with center $t/2$ must have center $t$ by central symmetry.
Every tile can be reached by crossing facets successively along a
polygonal path avoiding the faces of codimension at least two.
Consequently these vectors, called \emph{facet vectors}, generate
$\Lambda$ and determine the tiling. We use this lattice throughout.
The translation set in the original tiling can be different.

For a tiling face $J$ of codimension $j$ let $\D(J)$ have one vertex
for each tile containing $J$. We identify the vertex with the center
of the tile and call it a \emph{site}. Faces of $\D(J)$ correspond to
tiling faces containing $J$, with inclusions reversed. We sometimes
refer to faces of the tiling as primal faces to distinguish them from
dual faces. The dual cell has dimension (or order) $j$. To see its
topology, take a small transverse sphere at a relative interior point
of $J$ and reverse the order of the faces on the sphere. Their chains
give the barycentric subdivision of the boundary of $\D(J)$.
Coning this subdivision gives a ball. Equivalently one takes the dual
blocks in the barycentric subdivision of the tiling. These blocks
together fill $\R^d$. In particular we can use incidence numbers,
oriented boundaries and links. We make no assumption that the
convex hull of the sites realizes this face lattice.

We say that a parallelohedron is \emph{decomposable} if it is
affinely a product of two positive-dimensional parallelohedra.
We use \emph{indecomposable} and \emph{irreducible} in the same
sense here, excluding such products. The term $3$-irreducible in
the literature refers to a separate local condition. For the
product criterion for tiling and canonical scaling see
\cite[Propositions~2--3]{GrS}. There is also a combinatorial test.
Join two opposite facet pairs when they occur in a common six-belt,
that is, among the six facets parallel to a ridge with hexagonal
projection. By Ordine's criterion \cite{Ot,OM}, this red Venkov graph
is disconnected exactly when the tile is decomposable. See
\cite[Theorem~8.2]{G} for this formulation.

A \emph{free direction} is spanned by a nonzero vector $e$ such
that $P+[-a,a]e$ is a parallelohedron for some $a>0$.
Grishukhin's six-belt criterion \cite[Theorem~1]{GrF}, with a
complete proof in \cite[Theorem~1]{DGM}, says that each six-belt
must have a facet parallel to $e$ and that this suffices. Equivalently,
on every dual triangle at least one of the three facet normals
vanishes on $e$ \cite[Lemma~2.14]{G}.

For a facet vector $t$ let $F_t=P\cap(P+t)$ and let $n_t$ be its
outward unit normal, viewed also as the linear functional $x\mapsto
\langle n_t,x\rangle$. Thus $n_{-t}=-n_t$. On some occasions it is
simpler to normalize this functional by $n_t(t)=1$ instead. We indicate
this explicitly. The multiplier on $n_t/n_t(t)$ is the multiplier on
$n_t$ times $n_t(t)$, so the vector being compared is unchanged.

\subsection{Local equations}
A \emph{local scaling} assigns a number $s_{xy}=s_{yx}>0$ to each
edge of a dual cell. The increments
$q_{xy}=s_{xy}n_{y-x}$ must have sum zero around each oriented
two-face. Before any gluing, the weights on different occurrences
of the same facet vector may be different. The two possibilities
for a two-face give particularly simple equations.
\begin{enumerate}
\item On a triangle of directed steps $t,u,v$ the three sectors of
the transverse fan are pointed, so their successive oriented wall
normals admit a positive relation $a n_t+b n_u+c n_v=0$.
They span a plane. Thus $a:b:c$ is unique.
\item On the parallelogram with successive steps $t,u,-t,-u$
the equation is $(a-c)n_t+(b-d)n_u=0$. Since the two normals are
independent this says exactly $a=c$ and $b=d$. We often call a
parallelogram a square, with no condition on angles or lengths.
\end{enumerate}
In particular the equations for $\log s_{xy}$ prescribe differences.
Put two edges in the same class if one can pass between them by moves
within a triangle or between opposite sides of a parallelogram.
The difference of two logarithmic scalings is constant on each class.
Conversely, arbitrary such constants may be added independently.
A class containing a triangle will be called active.
Agreement up to scale on a face means that \emph{one} constant works
on all its edges.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.88,every node/.style={font=\small}]
\foreach \i/\x/\y in {0/0/0,1/1.85/0,2/.72/1.32}{
 \foreach \j/\u/\v in {0/0/0,1/3.2/.65,2/1.9/2.45}{
  \coordinate (p\i\j) at (\x+\u,\y+\v);
 }}
\foreach \i in {0,1,2}{
 \draw[thick,blue!65!black] (p0\i)--(p1\i)--(p2\i)--cycle;
 \draw[thick,dashed,red!65!black] (p\i0)--(p\i1)--(p\i2)--cycle;
}
\foreach \i in {0,1,2}{\foreach \j in {0,1,2}{
 \fill (p\i\j) circle (1.85pt);
}}
\node[right] at (6,2.35) {solid:\ $A\times\{b_j\}$};
\node[right] at (6,1.6) {dashed:\ $\{a_i\}\times B$};
\end{tikzpicture}
\caption{The graph of $A\times B$ for two triangles $A$ and $B$.
The nine dots are the vertices $(a_i,b_j)$. Line crossings have no
incidence meaning. The two styles indicate the two classes of edges.}
\label{grid}
\end{figure}

For example, write $\Delta^j$ for a $j$-simplex. Fix one scaling
on each of two triangles $A,B$. In their product
$\TT$, the squares carry the same scaling to all copies of each
factor (Figure~\ref{grid}). A scaling on the product has the form
$\alpha s_A,\beta s_B$. Agreement up to scale means precisely
agreement of $\alpha/\beta$. This one number accounts for much of the
work below.

\subsection{The metric}
The canonical-scaling criterion is classical. For the equivalence
with a positive quadratic form see Deza and Grishukhin
\cite[Theorem~2, (i)--(iv)]{DG}. For the formulation on a tiling
see Ordine \cite[Theorem~4]{O} and Gavrilyuk
\cite[Theorem~3.11]{Gav}. Even if a global scaling initially
depends on the individual facets of the tiling, one can choose
a translation-invariant one \cite[Lemma~3.1]{Gav}. We give the
argument for the facet-pair formulation used below.

\begin{prop}\label{metric}
The tile $P$ is affinely Voronoi if and only if the tiling admits
a scaling depending only on the opposite facet pair.
\end{prop}
\begin{proof}
Under an affine realization, let $L$ be the linear part. Uniqueness
of the centered face-to-face tiling implies that $L$ takes the centers
to the Voronoi lattice. The bisectors pull back to normals $L^TLt$.
Their lengths give the required positive multipliers.

Conversely put $q_t=s_t n_t$ for such a choice, with $s_t=s_{-t}$.
Sum these increments on a path from zero to a lattice point.
The answer is independent of the path since every cellular loop
in the dual complex bounds a two-chain in $\R^d$. This is the
additive case of the path-independence principle of Ryshkov
and Rybnikov \cite[Theorem~3]{RR}.
Translation of a path preserves the increments, so the resulting
function is additive on $\Lambda$. Extend it linearly to $Q$ on
$\R^d$. Thus $Qt=q_t$ for every facet vector.
Integrating $x n^T$ over $\partial P$, where $n$ is the outer unit
normal, and pairing opposite facets of centroids $\pm t/2$, we find
\[
 \vol(P) I=\sum_{\{\pm t\}} |F_t|\,t n_t^T,\qquad
 \vol(P) Q=\sum_{\{\pm t\}} |F_t|\,s_t n_t n_t^T.
\]
Each sum uses one representative per pair and $|F_t|$ denotes facet
area. The first identity is the divergence theorem and the second
follows by multiplication by $Q$. The normals span, so $Q$ is
symmetric positive definite. The $Q$-Voronoi cell, defined using
squared norm $x^T Qx$, satisfies all the inequalities
\[
                  (Qt)^T x\le t^T Qt/2
\]
for facet vectors $t$. Their intersection is $P$. Both cells are
full dimensional and their volumes equal the covolume of $\Lambda$,
so they are equal. Take
$A(x)=Q^{1/2}(x-o)$ and $\Lambda'=Q^{1/2}\Lambda$.
\end{proof}

\subsection{Three-cells}
Delaunay \cite[part~I, pp.~98--99, Fig.~8]{Del} found the five
types of dual three-cells. In modern terminology they are the
tetrahedron, octahedron, pyramid over a parallelogram, triangular
prism and cube \cite[Theorem~2.7]{G}. Here one may also use the
geometry of the actual sites. Magazinov
\cite[Theorems~1.1 and~5.1]{MC} shows that their convex hull
has dimension three and realizes the dual incidences. This statement
is specific to the order under consideration.

Local scaling in orders two and three is due to Delaunay.
See \cite[Lemma~3]{O} and \cite[Theorem~1.9]{Gav}.
We recall a short proof that the three-dimensional dual cells have
local scalings. For a cube use the same multiplier on all copies of
each of its three directions. For a triangular prism scale both bases
alike and assign a common positive multiplier to the three remaining
edges. The other possibilities are a tetrahedron, a pyramid over a
parallelogram and an octahedron. At any vertex $v$ incident only with
triangles, list its neighbors $v_1,\ldots,v_s$ in cyclic order.
In the tetrahedron these neighbors form a triangle. In the other two
cases they form a parallelogram, using central symmetry for the
octahedron. The covectors on the edges $v_iv_{i+1}$ therefore span
a plane $W$, by the triangle relation or by translation of opposite
sides. All covectors are taken in the transverse three-space.

Write $q_i$ for the unit normal directed from $v$ to $v_i$.
The $q_i$ span the dual three-space, since they cut out a pointed
chamber at $v$. The triangle on $v,v_i,v_{i+1}$ prescribes positive
multipliers $a,b$ with $a q_i-b q_{i+1}\in W$. In particular all
the images of the $q_i$ modulo $W$ are nonzero and lie on the
same ray. Requiring their scaled images to coincide gives exactly
the prescribed successive ratios, so their product around $v$ is
one.

In a tetrahedron or octahedron choose a scaling separately on each
triangle. The logarithms of the factors required to match adjacent
triangles on their common edge sum to zero around each vertex by
the preceding argument. The dual graph of the boundary sphere has
its cycle space generated by these face boundaries. Hence one can
multiply each triangular scaling by a positive constant to match
them all. In a pyramid one need only match the four triangles in
order around the apex. The resulting oriented sum along the base
vanishes by adding the four triangle equations, which gives equal
scales on opposite sides of its parallelogram.

\subsection{Conventions for the proofs}
We use real coefficients for chains unless a coefficient field is
specified. The boundary of an oriented cell is the signed sum of its
facets. A cycle has zero boundary. A cochain assigns numbers to
oriented cells, changing sign under reversal. Its coboundary on a cell
is the sum of these numbers on the oriented boundary. For example,
a closed one-cochain has sum zero on each face boundary, and comes
from vertex differences if its sum vanishes on every closed path.

We write $[x]$ for the class of $x\in\Lambda$ modulo $2\Lambda$.
We use the classical parity observation of Delone and Sandakova
\cite{DS} in the form of \cite[Lemma~2.10]{G}, together with
Garber's midpoint argument \cite[Lemmas~3.3--3.5]{G}.
Distinct sites in one cell have different classes, since otherwise
their midpoint would be a lattice point in the intersection of two
distinct tiles. Such a point is interior to its own tile. If two
pairs have equal sums modulo $2\Lambda$, their midpoints differ by a
lattice translation. The contact of each pair is centrally symmetric
about its midpoint. Its relative interior determines the contact
uniquely. Thus the two contacts, with all incident tiles, are translates.
We will use this observation both for facet contacts and for pairs
farther apart in the graph of a dual cell.

\subsection{Some elementary tools}\label{toolbox}
\paragraph{The transverse fan.}
Take a point $z$ in the relative interior of a face $J$. Translate
the tiles through $z$ by $-z$ and replace each by its cone at zero.
The cones contain the vector space $\lin(J-J)$ as their common
space of lines. In the quotient by this space they are pointed
cones which cover the quotient and meet along common faces.
This collection, together with its faces, is the transverse fan.
Intersecting with a sufficiently small transverse sphere gives
the link of $J$. We use the usual convention of identifying a
functional on the quotient with a functional zero on $\lin(J-J)$.
Gavrilyuk \cite[Theorem~3.5]{Fans} proves that the star of $J$
admits a local scaling exactly when this fan is the normal fan of
a polytope. The polytope in that statement lives in the dual of the
quotient space. Its vertices need not be identified in advance with
the centers of the incident tiles.

\paragraph{A strip.}
Normalize the covector $p$ of a facet step $u$ by $p(u)=1$.
The tile lies between the two hyperplanes $p=\pm1/2$.
If $x$ and $x+u$ are sites at $J$, then for every other site $y$
there we have
\[
                   0\le p(y-x)\le1.
\]
Indeed $p(z-x)=1/2$ and $|p(z-y)|\le1/2$. If the lower bound is
attained then $y+u$ is a site as well, since $z-y\in F_u$.
At the upper bound $y-u$ is a site. This pairing at an extreme
level is used frequently. In particular a step $v$ for a different
facet pair satisfies $|p(v)|<1$, because $v/2$ lies in the relative
interior of a different facet. Thus in a triangular face with vertices
$x,x+u,y$ both bounds on $p(y-x)$ are strict.

\paragraph{Chains and complements.}
For an oriented cell $F$ and a facet $R$, the incidence number $[F:R]$
is $1$ if the chosen orientation of $R$ agrees with its boundary
orientation and $-1$ otherwise. Orient a product by listing the first
factor's coordinates first. For oriented chains $a,b$ we use
\[
 \partial(a\times b)=(\partial a)\times b+
                        (-1)^{\dim a}a\times\partial b.
\]
Homology is the space of cycles modulo boundaries. Cohomology is
defined by the transpose maps. A tilde denotes the reduced groups,
so in degree zero we discard one copy of the coefficient field.
For example, if $K$ is a nonempty proper finite subcomplex of a
triangulated $n$-sphere, Alexander duality \cite[Corollary~3.45]{H} gives
\[
       \widetilde H_i(S^n\setminus K;\R)
           \simeq \widetilde H^{n-i-1}(K;\R).
\]
In this setting one can see the formula directly. In the barycentric
subdivision erase the coordinates of vertices belonging to $K$
and renormalize the rest. Interpolating from the identity gives a
deformation retraction of the complement onto the union of the
dual blocks of simplices outside $K$. Its chains are the relative
cochains of $(S^n,K)$ in complementary degrees, with orientations
chosen dually. The formula follows from the exact sequence of the
pair and the homology of the sphere.

We also use the nerve of a finite cover by subcomplexes. Its vertices
are the members of the cover, and a subfamily is a simplex when its
intersection is nonempty. If each such intersection is contractible
then the union and the nerve have the same homology. One proof takes
the chain groups of all the intersections, with the ordinary boundary
in one direction and the alternating sum of the inclusions obtained
by dropping one index in the other. Taking homology first in the
ordinary direction leaves the chains of the nerve in degree zero.
Taking it first in the other direction leaves the chains of the
union, since the sets containing any one simplex form a simplex in
the nerve. The two computations give the same homology by successive
elimination of the exact rows or columns of this finite double complex.

\section{Lifting a metric from a projection}\label{sec:Free_Directions}
\begingroup

\noindent A parallelohedron is \emph{affinely Voronoi} if an invertible affine map sends it onto the Euclidean Voronoi cell of a full lattice. A nonzero direction $e$ is \emph{free} for $P$ if $P+[-a,a]e$ is a parallelohedron for some $a>0$. The same holds for every $a>0$ by the Minkowski--Venkov criterion \cite[\S2.3]{G}.
\begin{thm}\label{Free_Directions:num1}\label{Free_Directions:main}
Let $P$ be a parallelohedron of dimension $d\ge2$ with a free direction $e$. If its projection along $e$ is affinely Voronoi, then $P$ is affinely Voronoi.
\end{thm}
\begin{cor}\label{Free_Directions:num2}\label{Free_Directions:six}
Every six-dimensional parallelohedron having a free direction is affinely Voronoi.
\end{cor}
\begin{proof}
The projection is a parallelohedron, as also seen in Section~\ref{Free_Directions:layers}. Apply Garber's five-dimensional theorem \cite[Thm.~4.1]{G} and Theorem~\ref{Free_Directions:main}.
\end{proof}
\noindent\textbf{Context.}
Let $I$ be a nondegenerate segment in the free direction.
There are three different tiles in this argument, namely $P$, its
extension $P+I$, and their common projection $Q$. The projection
is a parallelohedron by Venkov's theorem applied to $P+I$, which
has positive width along $I$ \cite[Theorem~1]{Proj}. See also
Horv\'ath \cite[Theorem~1]{Hor} and \cite[Theorem~9 and Corollary~10]{M}.
Magazinov \cite[Theorem~3 and Lemma~16]{M} shows that an affine
Voronoi realization of $P$ gives one for $P+I$ and then for $Q$.
Theorem~\ref{Free_Directions:main} goes from $Q$ to $P$.

Grishukhin and Danilov \cite[Theorem~3]{GD} characterize the
free direction in terms of lifts from $Q$. Their second construction
describes the common boundary of successive layers by a periodic
function. If no representative of the displacement modulo the
translation lattice of $Q$ is parallel to a facet of $Q$, they
prove that both $Q$ and its lift are affinely Voronoi
\cite[Definition~1 and Theorem~2]{GD}. Here we assume a Voronoi
metric on $Q$ and allow arbitrary displacement. The point of
Lemma~\ref{Free_Directions:separate} is to handle jumps when some
of the projected walls coincide. We also use Magazinov's theorems
on facet vectors lying in two hyperplanes \cite[Theorems~4--5]{M}.

Under our projection hypothesis Garber \cite[Definition~5.1 and
Theorem~5.2]{G} obtains a combinatorial equivalence of the tiling
by $P+I$ with a Voronoi tiling that respects the action of the
translation lattices. In dimension five the classification of
$110\,244$ types by Dutour Sikiri\'c, Garber, Sch\"urmann and
Waldmann \cite[Theorem~3.5]{DGSW} underlies the passage from this
equivalence to an affine realization \cite[Theorem~1.3]{V}.
Contraction then gives the assertion for $P$
\cite[Lemma~2.15]{G}, \cite[Theorem~4.5]{Vegh}.
The six-dimensional enumeration of Dutour Sikiri\'c and van Woerden
\cite{DW} concerns generic iso-edge domains. It records the Delaunay
edges and does not supply the full incidence data used in the
five-dimensional argument. Our proof uses the five-dimensional
theorem as an input and requires no enumeration in dimension six.

\subsection{The two layers}\label{Free_Directions:layers}\label{Free_Directions:ss1}
Center $P$ at the origin. Use the canonical face-to-face lattice tiling for every parallelohedron below, supplied by Venkov and McMullen \cite[\S2]{G}. A facet vector points from the center of a tile to the center of its neighbor. It is twice the facet center in coordinates based at the first center. Facet vectors generate the translation lattice, by walking between tile interiors and crossing one wall at a time.

Write $n=d-1$, put $P_l=P+[-l/2,l/2]e$, and denote its projection by $Q$. For $l>0$, the facets parallel to $e$ project onto the facets of $Q$. Indeed the exposed face for a supporting covector annihilating $e$ gains the vertical segment, so its dimension is one plus the dimension of the projection. The corresponding facet vectors are fixed as $l$ varies. To see this, the vertical face is the sum of a fixed exposed face and a centered segment. Central symmetry of this sum implies central symmetry of the exposed face about the same center, by cancellation of support functions. Its projected vector is twice the center of the projected facet. Every upper facet (one with outward normal positive on $e$) has vector $t_i+le$, where $t_i$ is its vector for $P$.

We give the lattice argument explicitly, following
\cite[Lemmas~19--20]{M}. The vertical vectors and all $t_i-t_j$ generate a fixed group $L$ contained in the lattice for every $l>0$. Their span has dimension at most $n$. Otherwise a fixed full-rank sublattice would bound $\vol(P_l)$ from above. The projected vertical vectors span the quotient since $Q$ is centrally symmetric and all its facet centers together span it. For the latter assertion one can integrate $x\nu^T$ over $\partial Q$, with $\nu$ the outer unit normal, to obtain $\vol_n(Q)I_n$ by the divergence theorem. Thus the span of $L$ is a hyperplane $H$ complementary to $e$. Use coordinates $H\times\R$ with $e=(0,1)$. The full lattice of $P_l$ is
\[
 L+\Z(b,h+l),\qquad t_i=(b_i,h),\qquad b_i\in b+L.
\]
For large $l$, comparison of covolumes with
$\vol(P_l)=\vol(P)+l\vol_n(Q)$ gives
$\det L=\vol_n(Q)$ and $h=\vol(P)/\vol_n(Q)>0$.
For these $l$, the layer at height zero cuts $H$ in the cells $Q+x$, $x\in L$. Every fiber of $P_l$ contains height zero in its relative interior and all other layers miss $H$. The intersections in this section are face-to-face since the section cuts the tile interiors and the intersections of tiles are faces. Hence $L$ is the canonical lattice of $Q$. By hypothesis we may choose linear coordinates on $H$ in which $Q=\Vor(L)$, using uniqueness of the centered face-to-face tiling.

Let $f_l$ be the height of the interface between layer zero and layer one for such large $l$. Over the interior of $Q+x$, it is the upper height of $P_l+(x,0)$. Over the interior of $Q+y$, $y\in b+L$, it is the lower height of $P_l+(y,h+l)$. These agree where both are defined since each vertical fiber is tiled by successive intervals, and for large $l$ only these two layers reach this height. They extend continuously across walls. In detail, an interval in a vertical facet shared by two tiles of one layer is exactly the same in both tiles by face-to-face incidence. This gives matching endpoint functions, also at smaller faces by continuity. Consequently $f_l$ is $L$-periodic, concave on each lower cell and convex on each upper cell, and
\[
 f_l(b-z)=h+l-f_l(z).
\]
Hereafter a lower or upper cell means its projection to $H$. On any full-dimensional overlap of two cells the interface is affine. Such an overlap projects a facet between the two tiles since their intersection has dimension $n$. Inside a single upper cell the two affine pieces at an unshared lower wall have different gradients. If they agreed, one supporting facet of the upper tile would have two different neighbors across it. The same reasoning holds with the roles reversed.

\subsection{Separating the jumps of the interface}\label{Free_Directions:jump}\label{Free_Directions:ss2}
For $a\in H$, let $R_a(z)$ denote a nearest point to $z$ in $a+L$ at points of uniqueness. Write $R=R_0$, $S=R_b$ and $W=R-S$. The open chambers of the common subdivision are the full-dimensional intersections of the interiors of the two diagrams. Set $G=\nabla f_l$ there. The value of $G$ depends only on $W$. Indeed two site pairs giving the same difference differ by a common lattice translation, and a fixed pair has convex overlap.

Across a wall of the subdivision, use $\Delta$ for the value after crossing minus the value before. If only the lower site changes, $\Delta R=u$ is a Voronoi facet vector normal to the wall. Convexity of $f_l$ on the upper cell and the strict change of gradient give $\Delta G=\alpha u$ for some $\alpha>0$. For an upper wall alone, concavity gives $\Delta G=-\alpha\Delta S$. At a coincident wall both sites change by the same vector, since parallel Voronoi facet vectors of a given lattice agree up to sign. Thus $\Delta W=\Delta G=0$ there. Call a wall with $\Delta W\ne0$ active. On each active wall
\begin{equation}\label{jumpid}
                  \Delta G=\alpha\,\Delta W,\quad \alpha>0. 
\end{equation}
The finite number of values of $\alpha$ follows from periodicity.

\begin{lem}\label{Free_Directions:num3}\label{Free_Directions:separate}
Select any subset of these values. On active walls with selected values prescribe the vector jump $\Delta W$, and prescribe zero on all other walls. There is an $L$-periodic field $U$ constant on open chambers, of mean zero, with exactly these jumps.
\end{lem}
\begin{proof}
First check that the prescribed jumps sum to zero around each codimension-two face of the subdivision. If $n=1$ there is nothing to check. Otherwise cut normally at a relative interior point. The normal plane $N$ is spanned by lattice differences, so $D=L\cap N$ is a planar lattice. For each diagram all tied sites belong to one translate of $D$. Orthogonal projection onto that affine plane preserves distance comparisons within it. Hence the tied sites are exactly the nearest sites in that copy of $D$ and the local fan in $N$ is the corresponding planar Voronoi fan.

For clarity, a planar lattice Voronoi polygon is either a rectangle or a centrally symmetric hexagon. For $m$ sides, the torus quotient has one face, $m/2$ edges and $m/2-1$ vertices of degrees at least three, so $m=4$ or $6$. A parallelogram must be rectangular since its facet vectors are normal to the corresponding sides. The hexagon gives two degree-three vertex classes interchanged by inversion. A fixed class would give three nearest sites symmetric about the vertex, forcing the vertex itself to be a site. Thus the three-ray fans are the same up to inversion, and their three distinct unoriented wall directions are all the wall directions. A fan at an ordinary edge is a full line in one such direction.

We now check the fan pairs, including shared rays. At every stage the sums of the jumps of $W$ and $G$ separately are zero.
\begin{itemize}
\item With only full lines (including a rectangular fan of two lines), matched lines cancel. On each remaining line the two opposite rays give opposite jumps of $W$. Independence for two distinct lines forces equality of the corresponding $\alpha$'s on opposite rays.
\item One three-ray fan against an empty fan gives three nonparallel jumps. Against a full line it shares one ray, which cancels, and the other half of the line replaces that ray. The three active jumps have a unique dependence up to scale, so all three $\alpha$'s agree.
\item Two identical three-ray fans cancel. For opposite fans the lower sites are $a_1,a_2,a_3$ and the upper sites are $c-a_1,c-a_2,c-a_3$ for a common $c$, by the planar classification. In a regular displacement direction $v$ we maximize $\langle v,a_i\rangle$ and minimize $\langle v,a_j\rangle$ to obtain $W=a_i+a_j-c$. Opposite sectors swap $i,j$, so $W$ and $G$ repeat after a half-turn. Over a half-turn the three successive jumps of $W$ form the three sides of a nondegenerate triangle. Their sum and the sum of the corresponding jumps of $G$ are zero. All three coefficients therefore agree, and so do those on the opposite half-turn.
\end{itemize}
In each case selecting the jumps by coefficient preserves the zero sum.

Integrate the prescribed jumps along generic polygonal paths in $H$ to obtain a field $U$ up to an additive constant. Path independence follows by filling a closed path with a piecewise linear disk in general position. The disk avoids codimension at least three, and the interior crossings cancel except for small circuits about codimension-two faces. Equivalently one may use the dual cell decomposition. The field difference $U(z+\lambda)-U(z)$ is a constant for each $\lambda\in L$ by periodicity of the jumps. The map $z\mapsto b-z$ preserves the values of $W$ and $G$ on corresponding chambers, so it preserves the prescribed directed jumps. Consequently $U(b-z)=U(z)+c_0$ for a constant $c_0$, which vanishes by applying the reflection twice. Since the reflection conjugates each translation to its inverse, every period increment is zero. Subtract the mean of $U$.
\end{proof}

\subsection{The nearest-point identity}\label{Free_Directions:ss3}
\begin{lem}\label{Free_Directions:num4}\label{Free_Directions:near}
For $U$ as in Lemma~\ref{Free_Directions:separate} there exist $s,q\in H$ such that
\begin{equation}\label{nearestid}
 U=R-R_s,\qquad W-U=R-R_q,\qquad R+R_b=R_s+R_q 
\end{equation}
off the walls of the diagrams involved.
\end{lem}
\begin{proof}
Set $Z=R-U$. Every jump is either $\Delta R$ or $\Delta S$. Thus each nonzero jump is a positive multiple of the unit normal pointing into the new chamber. The field $Z$ is the gradient of a continuous convex piecewise affine function $\psi$. Indeed the tangential traces of $Z$ agree across every wall, so its circulation around any polygonal loop vanishes by subdividing a filling disk into pieces lying in individual chambers. One may perturb the disk and loop to be transverse to the walls and take limits of the potential from chamber interiors. The resulting continuous potential is convex by nondecreasing slopes on generic lines, then on all lines by continuity.

Now $Z(z)-z$ is $L$-periodic and has zero mean, since $R(z)-z$ does by the central symmetry of $Q$. Hence $\psi(z)-|z|^2/2$ is periodic. In fact its increment under $\lambda\in L$ is constant and equals the average of the integral of $(Z(z+t\lambda)-z-t\lambda)\cdot\lambda$ for $0\le t\le1$, which is zero. All slopes of $\psi$ lie in a single coset $s+L$ because every jump belongs to $L$, and every member occurs by translation equivariance. For a slope $p$ the intercept is unique by convexity. Periodicity of the quadratic difference gives intercept $C-|p|^2/2$ with the same $C$ throughout the coset. Taking the maximum of these supporting affine functions yields
\[
 \psi(z)=C+\max_{p\in s+L}\{\langle p,z\rangle-|p|^2/2\}.
\]
It follows that $Z=R_s$. The complementary selection gives the second formula, since $W$ has mean zero. Addition gives the last formula.
\end{proof}

\begin{lem}\label{Free_Directions:num5}\label{Free_Directions:cross}
Let $Q$ be an irreducible Euclidean lattice Voronoi cell. If $R+R_b=R_s+R_q$ almost everywhere, then $s\in L$ or $q\in L$.
\end{lem}
\begin{proof}
Let $u$ be any facet vector of $Q$ and $F_u=Q\cap(Q+u)$. At a generic point of its relative interior the left hand side jumps by $u$ or $2u$. Indeed any wall of the shifted diagram present on a relatively open patch must have the same normal and oriented jump. Therefore at least one of the right hand diagrams has a wall with the same jump direction there. Local finiteness and closure give
\[
                 u/2\in F_u+p \quad\text{for some } p\in(s+L)\cup(q+L).
\]
Since $Q=-Q$, we have $p+u/2,p-u/2\in Q$. This implies $p\in Q$ and $p\cdot u=0$ by the two supporting inequalities for $\pm u$. In particular $p$ is a shortest member of its coset. For any tied shortest member $p'=p+\lambda$ of that coset we have
\[
           |p'\pm u/2|^2\ \ge\ |p\pm u/2|^2,
\]
so $p'\cdot u=0$ as well.

Fix shortest representatives $s_0,q_0$ once and for all. If both are nonzero, every facet vector lies in $s_0^\perp\cup q_0^\perp$. These hyperplanes cannot coincide because the facet vectors span $H$. This contradicts Magazinov's cross theorem \cite[Thm.~4]{M}, which forces a Voronoi cell with this property to be reducible. In dimension one the spanning observation alone suffices.
\end{proof}

\subsection{Recovery of the metric}\label{Free_Directions:ss4}
\begin{proof}[Proof of Theorem~\ref{Free_Directions:main}]
Decompose $Q$ into irreducible direct factors. This is an orthogonal product for the present Euclidean metric. Indeed, every facet vector of one factor lies in its span and is normal to all other factors. Such vectors generate the lattice, so $L$ splits accordingly. Consequently the nearest-point maps in \eqref{nearestid} split factorwise as well.

For each single coefficient value $\alpha$ let $U_\alpha$ be the mean-zero field from Lemma~\ref{Free_Directions:separate}. On every irreducible factor, Lemmas~\ref{Free_Directions:near} and~\ref{Free_Directions:cross} show that the component of $U_\alpha$ is either zero or the full component of $W$. On a factor with nonzero $W$ precisely one value gives the latter, since $\sum_\alpha U_\alpha=W$. Define $B$ to be that positive scalar on the factor, and the identity on factors where $W$ vanishes. Thus $B$ is symmetric positive definite. The field $G-\sum_\alpha\alpha U_\alpha$ has zero jumps and zero mean by periodicity of $f_l$. It follows that
\[
                \nabla f_l=B(R-S).
\]
For $a\in H$ write $d_B(z,a+L)^2=\min_{x\in a+L}(z-x)^TB(z-x)$. The minimizers are unchanged since $B$ is scalar on each orthogonal factor. The reflection identity and continuity now give
\begin{equation}\label{heightid}
 f_l(z)=\frac{h+l}{2}
       +\frac{d_B(z,b+L)^2-d_B(z,L)^2}{2}. 
\end{equation}
In particular the upper height of $P$ over $Q$ is \eqref{heightid} minus $l/2$.

We spell out why this describes the original tile, including any facets that disappear under contraction. Let $\Gamma=L+\Z(b,h)$ and use the metric
\[
                        M=\operatorname{diag}(B,1/h).
\]
For $(z,r)\in\Vor_M(\Gamma)$ the inequalities from $(\lambda,0)$ imply $z\in Q$. The inequalities from $(y,h)$ for all $y\in b+L$ give
\[
 r\le h/2+\tfrac12\left(d_B(z,b+L)^2-z^TBz\right).
\]
This is exactly the upper height just obtained. Symmetry gives the lower height. Therefore $\Vor_M(\Gamma)\subseteq P$. Both bodies have volume $h\det L$, so they agree. The linear map $M^{1/2}$ in the chosen coordinates gives the required Euclidean realization with lattice $M^{1/2}\Gamma$.
\end{proof}

\noindent The argument uses the Euclidean Voronoi property of the projection in the planar fan analysis, in recovering nearest-point maps and in applying the cross theorem. It never identifies an arbitrary higher dual cell with a Delaunay polytope. 
\par\endgroup

\section{A cubical dual cell in dimension six}\label{sec:Cubical_Dual_Cells}
\begingroup
\newcommand{\A}{\mathcal A}
\noindent We treat the case in which a three-dimensional face of a six-dimensional translative tile has a cube as its dual cell. We use sections of the actual tiling. All references to a dual cell of dimension greater than three describe incidences or finite sets of centers. We assume no Delaunay realization or affine dimension for these cells.

\begin{thm}\label{Cubical_Dual_Cells:num1}\label{Cubical_Dual_Cells:main}
Let $P$ be a six-dimensional parallelohedron. If the canonical face-to-face tiling of $P$ has a cubical dual $3$-cell, then $P$ is affinely Voronoi.
\end{thm}
We use the free-direction implication proved in Section~\ref{sec:Free_Directions} together with Garber's five-dimensional theorem. These give the conclusion whenever $P$ has a free direction. We prove the remaining cubical case here. In dimension five Garber's Lemma~6.1 forces a free direction from a cubical cell by constructing a four-dimensional binary subspace. In dimension six the corresponding test requires a five-dimensional subspace. We obtain a different reduction, using a three-dimensional family of three-dimensional sections. The case with triangular-prism dual cells but no cubes is outside the scope of this theorem.

\subsection{Conventions and preliminary facts}\label{Cubical_Dual_Cells:ss1}
Center $P$ at zero and use its canonical face-to-face tiling by a lattice $\Lambda$, available by the Venkov--McMullen theorem \cite[\S2]{G}. The facet shared with $P+t$ has center $t/2$ and outward normal covector $n_t$, with $n_t(t)>0$. We take $n_{-t}=-n_t$. The dual cell $\D(J)$ consists of the centers of the tiles containing a face $J$. Its dimension means $\operatorname{codim}J$. We use the following facts from \cite[\S\S2--3]{G}.
\begin{itemize}
\item Dual $2$-cells are triangles and parallelograms. Dual $3$-cells are tetrahedra, octahedra, pyramids on parallelograms, triangular prisms and parallelepipeds. The octahedra are centrally symmetric and the triangular bases of a prism are translates. In particular a graph triangle in any one of these five cells is a face.
\item For incident centers $x,y$, their midpoint represents a contact face $(P+x)\cap(P+y)$. The label of the midpoint is $x+y$ modulo $2\Lambda$. If two such labels agree, the contact faces and their dual cells are translates by the difference of the midpoints. Indeed the midpoint lies in the relative interior of the intersection by central symmetry, and its translate determines the same unique relative interior. Thus if a label occurs among pairs in $\D(J)$, the corresponding contact dual occurs there up to translation. Distinct centers of $\D(J)$ have distinct parities.
\item A vector parallel to at least one of the three facets at every triangular dual $2$-cell is free \cite[Lemma~2.14]{G}. In particular it suffices that all facet vectors whose parities lie in a fixed binary hyperplane have normals annihilating that vector. The three labels around a triangle sum to zero and therefore cannot all be outside the hyperplane.
\end{itemize}
At a triangular dual cell with centers $0,u,v$, the oriented normals have unique positive relative scales making $N_v-N_u=N_{v-u}$. These scales satisfy
\begin{equation}\label{Cubical_Dual_Cells:sym}
                       N_u(v)=N_v(u)>0.
\end{equation}
Indeed evaluate the normal relation on a common point of the three facets, using their midpoints, to get equality. For positivity, $(u-v)/2$ is in the relative interior of a different facet of $P$, so $N_u(v)=N_u(u)-N_u(u-v)>0$.

A symmetric linear map $Q:\R^6\to(\R^6)^*$ \emph{matches} a facet vector $t$ if $Qt$ is a positive multiple of $n_t$. Matching two sides of a dual triangle implies matching the third. Indeed base the two sides at the same vertex, with steps $u,v$. Symmetry gives $(Qu)(v)=(Qv)(u)$. The positive dependence of the three normals gives the same equality for its first two terms, with nonzero evaluations by the preceding calculation. Thus $Qu,Qv$ are in exactly the prescribed ratio. Subtracting them now gives the required positive multiple for $u-v$.

We assume henceforth in this section that $P$ has no free direction.

\subsection{Sections through a cubical cell}\label{Cubical_Dual_Cells:ss2}
Let $F$ be a three-face whose dual cube has vertices $\sum_{i=1}^3\varepsilon_i u_i$, $\varepsilon_i\in\{0,1\}$. Write $E=\lin\{u_1,u_2,u_3\}$ and $M=\lin(F-F)$. Normalize the normals of the facets at $u_i$ to take value $1$ on $u_i$. They annihilate $M$ and the other $u_j$, since the opposite edges in each dual square give translated facets containing $F$. Consequently $E\oplus M=\R^6$, and these covectors give the coordinates on $E$ in the basis $u_i$. Put
\[
 C=[-1/2,1/2]^3,\quad c=(1/2,1/2,1/2),\quad
 F_0=\{y\in M:(c,y)\in F\}.
\]
The center of $F$ is $(c,0)$, by the opposite pair in its dual cube. In these coordinates
\[
                C\times F_0\ \subseteq\ P\ \subseteq\ C\times M.
\]
The first inclusion follows from the eight copies of $F_0$ over the corners. Each corner fiber is exactly $F_0$, since it is a face of dimension at most three containing the indicated translate of $F$. The opposite boundary fibers of $P$ in each coordinate of $C$ agree by facet pairing.

The lattice in $E$ is exactly $L_0=\sum\Z u_i$. An additional vector reduced modulo $L_0$ into $C$ would contradict interior packing of $C\times F_0$. The projection $L$ of $\Lambda$ to $M$ is a rank-three lattice, since $L_0$ is saturated and its basis extends to one of $\Lambda$. Write $\phi:L\to E/L_0$ for the horizontal shift of a lift. For $z\in C$ define $S(z)=\{y:(z,y)\in P\}$ and extend it periodically. These full-dimensional sections vary continuously in the Hausdorff metric. Upper semicontinuity follows by compactness. For the reverse inclusion one interpolates from a fixed fiber to points of the common inner body $F_0$ along rays in $C$ from its base point. For a fixed base point the lengths of feasible rays up to the boundary in nonzero feasible directions are uniformly bounded below, by the finite inequalities of $C$.

For each $z$, the sets
\begin{equation}\label{Cubical_Dual_Cells:sections}
                    m+S(z-\phi(m)),\qquad m\in L,
\end{equation}
tile $M$ face-to-face. They cover it by the original tiling. Overlapping section interiors would persist for nearby generic $z$ by continuity and convexity, contradicting packing. Each intersection is a face of both cells by restriction of supporting planes. At a box boundary one can choose any available lift of a site because the opposite fibers agree. In particular all corner sections give the same tiling, with the same sites.

Put $U=L_0/2L_0\subset\Lambda/2\Lambda$ and $W=(\Lambda/2\Lambda)/U=L/2L\cong\F_2^3$. We use \emph{label} for the image in $W$, specifying full parity when needed. Each full parity in $U$ is obtained from a pair of cube vertices. Its contact dual is a coordinate subcube, namely the smallest dual face containing the pair. By the midpoint rule two incident centers of the same label therefore have identical projections to $M$. In a section, all sites incident at one point have distinct labels.

\subsection{The neighbors of the corner section}\label{Cubical_Dual_Cells:neighbors}\label{Cubical_Dual_Cells:ss3}
Each facet $G$ of $F_0$ has exactly one neighboring site $p_G$ across it in the corner tiling. In the dual cell of $\{c\}\times G$, the centers beyond the original cube are precisely the lifts of $p_G$ with horizontal coordinates in $c+C$. Every such lift occurs by the boundary identities. They form a translated coordinate subcube, so in this instance the affine dimension of the dual cell is four.

Let $a=[p_G]\in W$. Pairing any one of the extra centers with the eight cube vertices realizes every full parity above $a$. All contact duals obtained are contained in this dual cell, whose only projected sites are $0,p_G$. It follows that for \emph{any} incident centers of difference label $a$ the projected difference is $\pm p_G$. Also their contact face lies in a facet whose normal restricted to $M$ is a nonzero multiple of a normal to $G$. To see this, first take the contact between an extra tile and a cube tile. It contains the indicated copy of $G$ but does not contain $F$. Some facet of the cube tile containing that contact must exclude $F$. Its restriction cuts the corner fiber precisely at $G$. Transfer by the midpoint rule. In particular if the pair is itself a facet pair, its oriented normal restricts to a positive multiple of the outward normal of $G$ when the difference projects to $p_G$. In a dual cell without repeated projected sites every pair differing by $a$ must be an edge, since its contact dual has only two projected sites.

Thus nonparallel facets of $F_0$ have different labels. Opposite facets have opposite sites and equal labels by central symmetry in the corner section. Write $\A$ for the used labels. If two facets with labels $a,b$ meet in an edge $e$, all full parities above $0,a,b$ occur as midpoints over $e$. If $a+b$ were used, the two extra sites give a midpoint above $a+b$ and the preceding restriction result shows the normal for that label annihilates $e$. Thus all facet normals with labels in $\{0,a,b,a+b\}$ annihilate the direction of $e$. The preimage is a binary hyperplane, contradicting the absence of free directions. The same contradiction holds if a site of label $a+b$ is incident at $e$, since it pairs with the cube to give every full parity above $a+b$.

Every label needs at least two distinct neighboring labels since a polygon has at least two nonparallel sides, and parallel neighboring panels cut parallel lines in it. Six or more labels would leave at most one unused nonzero sum. For five labels, the sum of the two missing labels is used and has no possible neighbor. With at most four labels a binary line among them would leave each member of it at most one neighbor. There are at least three labels by boundedness. Hence for a basis $a,b,c'$ of $W$ the only options are
\[
       \A=\{a,b,c'\}\quad\text{or}\quad
       \A=\{a,b,c',g\},\qquad g=a+b+c'.
\]
We call these four possible labels odd and all others even. Each three of the four form a basis, so their projected site vectors are independent over $\R$ by reduction modulo two. In the three-label case $F_0$ is a parallelepiped.

\subsection{Determining a form on the first set of facets}\label{Cubical_Dual_Cells:det}\label{Cubical_Dual_Cells:ss4}
For each used label $i$ choose a signed site $p_i$ and the corresponding outward covector $\mu_i$ of $F_0$. Reversing the sign reverses both. The same subscript will indicate either choice as specified by the corner incidence. We call a horizontal coordinate $j$ active for $i$ if $\phi(p_i)_j\ne0$ modulo one.

\subsubsection{Lifting the walls}\label{Cubical_Dual_Cells:det1}
For every lift $T_i=(r_i,p_i)$ with $|r_{ij}|<1$ in all three coordinates, there is a facet at $T_i$. To see this choose a corner $z$ of $C$ with $z-r_i\in C$. Just inside this corner the displayed lifts give the two cells near a relative interior point of the corresponding panel of $F_0$. No other projected site can reach a sufficiently small neighborhood by local finiteness and continuity. The two cells keep interior points on opposite sides there. Their projected interface therefore persists for nearby interior base points and gives an ambient facet. Conversely a facet with projected site $p_i$ must satisfy these strict bounds, since equality in a coordinate would put the whole facet in a coordinate wall.

Normalize its covector to restrict to $\mu_i$. There exist positive numbers $w_{ij}$ on the active coordinates such that the normalized covector is
\begin{equation}\label{Cubical_Dual_Cells:lift}
              N_i(r_i)=\big((w_{ij}r_{ij})_{j=1}^3,\ \mu_i\big),
\end{equation}
with inactive entries understood to be zero. Here is a local proof. Hold all other horizontal coordinates generic and close to the selected corner. When an active coordinate crosses $1/2$, the lower site changes by $u_j$ and the other site stays fixed. Their common panel still has relative dimension two in $M$. This holds on an open set of the other two coordinates, hence gives a true triangular ridge with centers $0,u_j,T_i$, for the choice $0<r_{ij}<1$. Equation \eqref{Cubical_Dual_Cells:sym} and the normal relation give
\[
 N_i(r_i)-N_i(r_i-u_j)=w_{ij}u_j^*,\qquad
 N_i(r_i)(u_j)=w_{ij}r_{ij},\quad w_{ij}>0,
\]
where $u_j^*$ is the horizontal coordinate covector. Varying any other active coordinate leaves the $j$ entry unchanged, proving independence of the choices. At an inactive coordinate the two sites change together and give a parallelogram. Opposite parallel facets there show $N_i(r_i)(u_j)=0$. For example translating the $T_i$-facet by $u_j$ gives a parallel facet through the same ridge. This proves \eqref{Cubical_Dual_Cells:lift}, with $w_{ij}$ unchanged by reversing the signed site.

\subsubsection{Equations along an edge}\label{Cubical_Dual_Cells:det2}
Call an edge of $F_0$ regular here if the only projected sites there are $0,p_i,p_k$, with $i,k$ the two incident labels. At an interior point of such an edge the three pairwise walls persist in a sufficiently close generic slice inside \emph{any} corner. Indeed three planar sectors in a transverse plane have positive angles strictly less than $\pi$, since all three regions have an edge there. Each interface away from the junction persists by a short transverse segment. The junction persists as well, by taking a small circle meeting the three sectors in order, or intersecting the two independent moving walls of the zero cell. Hence we have an actual triangular dual face $0,T_i,T_k$ for all the corresponding lift choices.

Let $\sigma_i,\sigma_k$ denote the positive factors on the two normalized covectors required by this triangle, up to common scale. The ratio $\sigma_k/\sigma_i$ is independent of the corner and of the signs defining the regular edge for this pair of labels. More precisely the requirements are
\begin{align}
 \sigma_i w_{ij}&=\sigma_k w_{kj}
                        &&\text{for every common active coordinate }j, \label{Cubical_Dual_Cells:weights}\\
 \sigma_i\mu_i(p_k)&=\sigma_k\mu_k(p_i). \label{Cubical_Dual_Cells:bilinear}
\end{align}
To prove the first, flip only the corner sign in coordinate $j$ where both sites are active. Both lifts change by the same unit vector. Their difference is unchanged, and the restriction of its facet normal to $M$ determines the ratio uniquely since $\mu_i,\mu_k$ are independent. Subtract the two normal relations, normalized with the same $\sigma_i,\sigma_k$. The scaled normal of the difference is the same since its nonzero restriction is the same. This gives \eqref{Cubical_Dual_Cells:weights}. Now \eqref{Cubical_Dual_Cells:sym} gives \eqref{Cubical_Dual_Cells:bilinear} by cancellation of the horizontal terms. If there is no common active coordinate, both evaluations in \eqref{Cubical_Dual_Cells:bilinear} are nonzero by \eqref{Cubical_Dual_Cells:sym}. Thus at least one of the equations fixes the ratio in every case, independently of signs as claimed.

\subsubsection{Which projected sites can occur?}\label{Cubical_Dual_Cells:det3}
At an edge of $F_0$ with labels $i,k$ there is no extra even site when there are three labels. The sum $i+k$ is already excluded. A site of label $i+j$ with $j$ the third used label, when paired with the $i$-site, would make $\mu_j$ vanish on that edge, contrary to independence. The same applies to $k+j$. In the four-label case an extra even site of label $i+j$ would similarly force both of the other normals to vanish on the edge, impossible since the four span $M^*$. No further used site can occur, since it would have to have a whole facet of $F_0$ through this edge by Section~\ref{Cubical_Dual_Cells:neighbors}. Thus in the four-label case \emph{every} edge is regular.

Here is a useful exclusion at a vertex $v$. Suppose adjacent incident facets $i,k$ have a regular common edge and a further site $m$ of label $i+k$ occurs at $v$. Then
$m-p_i=\pm p_k$ and $m-p_k=\pm p_i$, forcing $m=p_i+p_k$ by independence. The contact of the cells at $p_i,m$ gives a supporting plane at $v$ of the $p_i$ cell parallel to the $k$ panel. Its side is fixed since the $p_i$ cell contains the $i$ panel. It lies on the same side of this plane as $F_0$. Interchanging $i,k$, and using the separating planes of each of these two cells from $F_0$, confines their intersection to the two panel planes simultaneously. This contradicts the fact that the two cells share a full two-dimensional wall along the regular edge.

\subsubsection{Three used labels}\label{Cubical_Dual_Cells:det4}
There is a vertex of $F_0$ incident only to $0$ and the three specified neighbors. To prove this, first suppose the missing odd label $g$ occurs at an edge. At that edge the only projected labels are $0,i,k,g$. Among these only $0,g$ differ by $g$. The occurrence paired with the cube represents every full parity above $g$, so by the contact rule every incident site difference with this label has the same projected displacement up to sign. If $g$ occurs at no edge, the preceding vertex exclusion removes every possible extra even site at every vertex. Thus if $g$ occurs at any vertex the same reasoning works with the labels $0,a,b,c',g$ there. In either case at most two opposite sites of label $g$ can touch $F_0$. Each meets it in at most an edge, hence they cover at most four of its eight vertices. At any remaining vertex all incident edges are regular, and the vertex exclusion finishes the claim.

Choose this vertex and take generic sections close to a corner. Maximize on $S(z)$ a functional exposing just the chosen vertex on $F_0$, taking a maximizing vertex in case of a tie. The maximizing vertices converge to that vertex. Only the four indicated sites can occur. A vertex of a three-dimensional face-to-face tiling needs at least four cells, so the dual here is a tetrahedron. For generic $z$ a section vertex comes from an ambient codimension-three face, since we can avoid the projections of all smaller-dimensional faces and all nontransverse projections. The local normal scales on a tetrahedron are consistent \cite[Lemma~3.6]{GGM}. The three edges of the corner section at the chosen vertex are regular, one for each unordered pair. Thus the tetrahedral scales choose the three factors $\sigma_i$ solving \eqref{Cubical_Dual_Cells:weights} and \eqref{Cubical_Dual_Cells:bilinear} simultaneously.

\subsubsection{Four used labels}\label{Cubical_Dual_Cells:det5}
Every two label pairs are adjacent for suitable signs. Indeed normalize the four panel inequalities as $|x_i|\le1$ on $M$, orienting the coordinates so that their unique relation is $\sum\lambda_i x_i=0$ with $\lambda_i\ge0$. Each positive $\lambda_i$ is strictly less than the sum of the others, since the corresponding panel has interior in its plane and there are no parallel directions among the four. Fixing $x_i=1,x_k=-1$ therefore allows the other two coordinates to lie strictly inside their intervals for some solution, giving an edge.

It suffices to prove that the ratios around the incident panels of each vertex multiply to one. Indeed the dual boundary of the three-polytope $F_0$ is a sphere, so these cycles generate all cycles of the panel adjacency graph. The factors obtained by integration agree on opposite panels. Inversion preserves the ratios and its square is the identity, so any common positive multiplier from inversion is one.

If one horizontal coordinate is active for all four labels, \eqref{Cubical_Dual_Cells:weights} already gives compatible factors by taking the reciprocals of its four coefficients. Suppose otherwise. At a vertex $v$ there are three or four incident panels. Any further site must have nonzero even label. The vertex exclusion rules out every pair of adjacent labels as its sum. At a simple vertex the three pair sums exhaust the nonzero even labels. At a four-panel vertex in cyclic order $A,C',B,D$, the only possible extra label is the common sum of the two opposite pairs. Denote its possible site by $m$. The displacement argument above gives
\[
                 m=p_A+p_B=p_{C'}+p_D
\]
with signs of the actual incident panels.

Choose a corner of $C$ and generic sections just inside it. We can choose the corner so that no parallelogram ridge through site zero occurs on the part of the boundary near $v$. To see this, only the sites just listed can occur near $v$ by local finiteness. In a parallelogram with zero, the diagonal cannot be odd, because every such difference forces an edge in a generic section. Thus the diagonal must be $m$, and the other sites must be an opposite pair in the displayed cyclic order by parity. Consider $A,B$. If they have disjoint active coordinates, their two normalized normals and vectors have nonzero cross evaluations by \eqref{Cubical_Dual_Cells:bilinear} and regular adjacency for some signs. But a parallelogram would force zero cross evaluations. Otherwise choose a common active coordinate. At one corner sign the two entries of the lifts are $r,s\in(0,1)$, and at the other they are $r-1,s-1$. Choose the sign with the absolute value of their sum at least one. A lift equal to their sum cannot occur in a slice strictly inside $C$, since its box would miss the slice in that coordinate. This rules out the required parallelogram. Do the same for $C',D$ when needed. The two chosen coordinates can be distinct, since no coordinate is active for all four. This argument treats each vertex separately.

For precision, the indicated neighborhood in the boundary may be taken as a disk. Project along a strictly inward vector at $v$ onto a transverse two-plane. On a small disk the boundary near $v$ is the graph of a piecewise affine function, also for sufficiently close sections. This follows by using the finitely many defining inequalities active at $v$, all strictly inward along that vector after restriction to $M$. Inequalities restricting identically in $M$ only specify the horizontal box. The other inequalities stay slack after shrinking the disk and taking sufficiently close sections. A generic small boundary curve of this disk crosses the original regular edges once each in cyclic order, and this persists by the three-site description along the edges. Inside the disk all ridges through the zero site are now triangular. At each interior vertex their local gain product is one by \cite[Lemma~3.6]{GGM}, applied to the actual ambient codimension-three face. Multiplying, or integrating across the subdivided disk, cancels all internal crossings. The resulting boundary product is precisely the required product of ratios. This proves simultaneous consistency also for four labels.

\subsubsection{The symmetric map}\label{Cubical_Dual_Cells:det6}
For each horizontal coordinate $j$, put $b_j=\sigma_iw_{ij}$ for any incident active label, or choose $b_j=1$ if none. Equation \eqref{Cubical_Dual_Cells:weights} makes this well defined. On $M$ prescribe $B p_i=\sigma_i\mu_i$ for the chosen signs. Three sites form a basis, and \eqref{Cubical_Dual_Cells:bilinear} makes this map symmetric on that basis. In the four-label case its value on the last site agrees by testing on each basis vector. Thus
\[
                 Q=\operatorname{diag}(b_1,b_2,b_3)\oplus B
\]
is a nonzero symmetric map matching every facet of label zero or in $\A$. For label zero this uses the coordinate subcubes, whose only edges are the coordinate directions. Positive definiteness will follow after extending the matching property.

\subsection{Extending the form to the remaining facets}\label{Cubical_Dual_Cells:ss5}
Fix a facet with vector $T=(r,m)$ of nonzero label. Its horizontal projection $\Omega$ is full-dimensional inside $C\cap(r+C)$, since its normal has nonzero restriction to $M$. Write $K(z)$ for its fiber over $z$. In the interior of $\Omega$ this is a two-dimensional convex polygon, with fixed direction plane in $M$, varying continuously by convex interpolation. We call $z$ generic if all site boxes under consideration are off their boundaries and faces of the tiling meeting the section are cut transversely. Locally this excludes only finitely many proper affine subspaces, by avoiding all rank-deficient projections. Each side of $K(z)$ then comes from a dual $2$-cell and each vertex from a dual $3$-cell. All sites at a given point have distinct projected labels. In particular every pair in such a dual cell whose difference is a used label is joined by an edge.

\subsubsection{The fourth odd label}
Only the case $|\A|=3$ needs discussion. Suppose $T$ has label $g$ and is unmatched. At any side of its generic polygon, a third site has label $i$ or $g+i$, with $i\in\A$. Call the first kind red of index $i$, the second blue of index $i$, referring only to this polygon. A red site is joined to $0$ and a blue site to $T$. The respective wall normal on the polygon plane is the restriction of a signed positive multiple of $\mu_i$, by the corner description. It is nonzero there since the two walls at a ridge are independent in the generic section. Adjacent polygon sides have different indices, since two sides meeting at a vertex cannot be parallel.

We show that a red site of index $i$ and a blue site of different index $j$ cannot occur on two adjacent sides. The following check uses just the five dual $3$-cells. Denote the remaining index by $k=g+i+j$.
\begin{itemize}
\item In a tetrahedron the two sites are joined by an edge of used label $k$. Two applications of the triangle rule match $T$.
\item In an octahedron the third sites on the two triangles at the given edge are opposite, contradicting their used difference $k$. The same applies to a lateral edge of a pyramid.
\item At a base edge of a pyramid the base labels are $0,g,i,g+i$ for some $i$, since the two other side edges have to be used (otherwise a diagonal is used). If the apex has label $j\ne i$ in $\A$, its edge to $g+i$ has used label $k$. Via the triangular side containing the edge from $g$ to $g+i$, the apex edge to $g$ is matched. The apex edge to zero is already matched, so the triangle at $T$ finishes. An apex of label $g+j$ follows by interchanging the endpoints.
\item In a prism with $T$ vertical, the other two vertices in the base containing zero must have distinct used labels $i,j$ because the diagonals of the squares cannot be used. But the remaining square has a diagonal of used label $g+i+j$. If $T$ is a base edge, the vertical edge has a used label $i$ by the same diagonal test. With third base label $j$ or $g+j$, the square over the base edge of label $g+j$ again has a diagonal of used label $g+i+j$.
\item In a cube the other two directions have distinct used labels $i,j$ by the square test. The body diagonal would have used label $g+i+j$.
\end{itemize}
A square at a polygon side would supply both colors of a single index, impossible by comparing with a neighboring side. The entire generic polygon must therefore have just one color.

Take generic $z$ tending to $z_0=r/2$, passing to a subsequence with fixed color and fixed list of supporting sites. By reflection in $T/2$ we may take the color to be red. The central polygon $K(z_0)$ is centrally symmetric and full-dimensional in its plane since $T/2$ lies in the relative interior of the facet. Each of its sides has an incident red site from the limiting polygons. Indeed a noncollapsed subsegment survives from the finite list, and its supporting plane contains the whole side, hence both endpoints. The plane is an actual facet plane, so this gives incidence everywhere on that side. For fixed signed displacement its normal has the same direction regardless of the lift.

The central reflection also supplies blue sites at every side. At any vertex the two incident blue indices are distinct, by the restriction of the normals. For each red side of index $i$ choose at one endpoint a blue site of index $j\ne i$. Their projected difference has used label $k$. Consequently
\[
                    m=\varepsilon_i p_i+\varepsilon_j p_j+\varepsilon_k p_k,
         \qquad \varepsilon_i,\varepsilon_j,\varepsilon_k\in\{1,-1\},
\]
where $\varepsilon_i$ is exactly the sign of the projected red displacement from zero. This uses the all-contact displacement statement, valid also in a nongeneric section. Independence fixes all three signs from $m$. The central polygon thus has at most three outward normal directions, impossible for a centrally symmetric polygon. Every odd facet is matched.

\subsubsection{Even labels}
Suppose $T$ is unmatched with nonzero even label. At a generic vertex of its polygon \emph{all sites are even}. Indeed every odd edge is now matched, and only the single label $g$, if unused, can give an odd difference for a nonedge. We give the verification.
\begin{itemize}
\item In a tetrahedron an odd site would match the given edge by the triangle rule.
\item In a pyramid with both parities, if the base is monochromatic the apex is of the other parity, giving the base edges by triangles. Otherwise every base vertex has a neighbor of opposite parity on the base, by the parallelogram label rule. For an apex edge joining like parities, the triangle with this neighbor matches the edge. All base edges then follow.
\item In an octahedron the third sites of the two triangles at $T$ must be even. They are opposite sites, so the common sum of the labels of each antipodal pair is even. The remaining two sites are therefore even.
\item In a prism with a mixed triangular base its edges all match by the triangle rule, and likewise on the other base. If the vertical direction is even, adding its label to the two distinct odd base edge labels gives two distinct odd square diagonals, impossible. Monochromatic bases of opposite parities give three distinct odd square diagonal labels, also impossible.
\item In a cube with both parities and an even edge, mixing an even and an odd direction yields at least two distinct odd face diagonal labels, impossible.
\end{itemize}
There are just four even labels. Each generic vertex thus has a tetrahedral dual, and every polygon side has a single third site, which is even. Distinct sides have distinct third sites, because the intersection with any given third cell is a single face of the polygon.

A limit of such polygons cannot collapse to a point or segment. Work along a subsequence with fixed cyclic list of side sites, using local finiteness, and with all vertices convergent. At a point collapse at least three distinct additional even sites would survive by closedness, along with $0,m$. This exceeds four. For a segment collapse choose a linear coordinate increasing along the segment and, after taking a subsequence, fixed extreme vertex indices in the polygons. The two boundary chains between those extremes are monotone in this coordinate. If some limiting vertex lies inside the segment, both its incident side sites and a third from the opposite chain meet it. If all limiting vertices are endpoints, one endpoint receives at least two consecutive vertices and hence at least three side sites. In either case the same parity bound is violated.

It follows that $\Omega=C\cap(r+C)$. Otherwise a boundary point of $\Omega$ inside the open box intersection admits a limiting polygon of dimension two. At a relative interior point of this polygon only the two full-dimensional section cells $0,m$ are incident, since they share a face of dimension two in the three-dimensional tiling. Join points of their interiors by a short segment in a neighborhood meeting no other cells. By continuity and local finiteness, for all sufficiently close base points the same endpoints stay in their respective interiors and the segment still meets no other cell. The two cells therefore meet, with the same lifts $0,T$ since the base point is inside both boxes. This contradicts being on the boundary of $\Omega$.

Finally the box intersection contains a corner of $C$, choosing signs according to $r$. There too the limiting polygon is two-dimensional. Thus $m$ is a neighbor across a facet of $F_0$, although all its neighbors are odd. This last contradiction proves that every facet is matched.

\subsection{The affine realization}\label{Cubical_Dual_Cells:ss6}
Thus $Qt=s_t n_t$ with $s_t>0$ for every facet vector $t$, using unit normals. From the divergence theorem and the facet centroids $t/2$,
\[
 \vol(P)I=\sum_{\{\pm t\}} |F_t|\,t n_t^T,\qquad
 Q=\frac1{\vol(P)}\sum_{\{\pm t\}} |F_t|\,s_t n_tn_t^T,
\]
where each sum uses one representative per pair, normals are written as columns and $|F_t|$ denotes facet area. The normals span, so $Q$ is positive definite. Every facet half-space is the corresponding $Q$-bisector inequality. Hence $\Vor_Q(\Lambda)\subseteq P$ and equality follows from equal volume. Centering and applying $Q^{1/2}$ gives the required affine map to the cell of $Q^{1/2}\Lambda$. This proves Theorem~\ref{Cubical_Dual_Cells:main}.
\par\endgroup

\section{Cubes and triangular prisms}\label{sec:Product_Cells}
\begingroup
\newcommand{\A}{\mathcal A}
\noindent The first result extends the preceding argument to arbitrarily high dimensions. The second establishes the affine dimension and a local scaling for dual $4$-cells containing a triangular prism. We make no global Delaunay assumption. Numbering and references to Section~\ref{Product_Cells:cube} below distinguish these results from the inputs in Garber \cite{G}.

\subsection{A three-face with a cubical dual}\label{Product_Cells:cube}\label{Product_Cells:ss1}
\begin{thm}\label{Product_Cells:num1}
Suppose a $d$-dimensional parallelohedron has a three-face whose dual cell in its canonical tiling is combinatorially a $(d-3)$-cube, $d\ge4$. Then it is affinely Voronoi. It suffices here to assume the incidence poset of a cube.
\end{thm}
\begin{proof}
Use Section~\ref{sec:Cubical_Dual_Cells} with $r=d-3$ in place of the dimension of the horizontal space $E$, keeping the remaining space $M$ three-dimensional. We give the details of the changes and of the induction needed when a free direction occurs.

Every square of the dual is a parallelogram. Traversing the cube from one vertex shows that each coordinate edge vector is constant on its parallel class, so the centers are the subset sums of $u_1,\ldots,u_r$ after translating the origin. The covector of the facet at $u_i$, normalized to take value one on $u_i$, annihilates each $u_j$, $j\ne i$, because the facet and its translate by $u_j$ contain the same three-face. These covectors also annihilate the direction space $M$ of that face. Thus the generators are independent, $E\oplus M=\R^d$, and the construction of \S\ref{Cubical_Dual_Cells:ss2} gives
\[
 C\times F_0\subset P\subset C\times M,\qquad
 C=[-1/2,1/2]^r.
\]
In particular each of the $2^r$ corners has fiber $F_0$, the coordinate facets are paired by the corresponding $u_i$, and the cube lattice in $E$ is saturated.

Suppose first that there is no free direction in $M$. The quotient of the parity space by the coordinate subspace $U$ is still binary three-space. A single extra site at a facet of $F_0$, paired with the $2^r$ cube vertices, accounts for every parity above its label. In \S\ref{Cubical_Dual_Cells:ss3} the preimage of a binary plane of the quotient has dimension $r+2=d-1$, precisely the hyperplane required for the free-direction test. Every direction produced by that test there is an edge direction in $M$. Hence the same three- or four-label alternatives follow.

For clarity, the rest of the argument uses the horizontal dimension only as follows.
\begin{itemize}
\item Every lift strictly inside the difference box can be tested at a corner, choosing its signs independently. Varying one coordinate gives the equations of \S\S\ref{Cubical_Dual_Cells:det1}--\ref{Cubical_Dual_Cells:det2}. The translated corner wall now has dimension two over $r-1$ open coordinates, which gives the required ambient ridge of dimension $r+1=d-2$.
\item The regular edges, the clean vertex and the boundary disk of \S\S\ref{Cubical_Dual_Cells:det3}--\ref{Cubical_Dual_Cells:det5} all lie in $M$. The test for the two possible opposite pairs at a four-panel vertex needs only independent corner signs for two distinct coordinates, or the single coefficient already common to all labels. With one coordinate the latter alternative applies if both opposite pairs require that coordinate.
\item The map is $\operatorname{diag}(b_1,\ldots,b_r)\oplus B$. Generic sections still have dimension three, so their edges and vertices come from dual cells of dimensions two and three. Every polygon, color and limiting argument in \S\ref{Cubical_Dual_Cells:ss5} is unchanged. A difference of two horizontal boxes still has the property that any overlapping translate contains some corner of the first box.
\end{itemize}
We need no hypothesis on reducibility in high dimension. Require matching throughout \S\ref{Cubical_Dual_Cells:ss5} to mean that $Qt$ is a \emph{positive} multiple of the outward normal at $t$. This holds for the initial set by the construction in \S\ref{Cubical_Dual_Cells:det6}. The triangle rule preserves strict matching. The two known images are independent, so their difference is nonzero, and the unique positive dependence for the cyclic orientations forces the sign on the third edge. The arguments in \S\ref{Cubical_Dual_Cells:ss5} use only this triangle rule to infer matching. The centroid identity of \S\ref{Cubical_Dual_Cells:ss6} therefore gives positive definiteness and the affine realization.

Suppose next there is a free direction in $M$. Project along it. The projection is a parallelohedron, and the same inclusions hold with $F_0$ and $M$ projected, now of dimension two. The coordinate facets retain their dimension relative to the new ambient space and are still paired by $u_i$, since the entire paired faces project to paired faces. At a relative interior point of the new corner fiber the $2^r$ coordinate translates fill a neighborhood by the product inclusion. They are translates in the canonical tiling by the facet pairing. No further tile is incident there. The dual of the corner fiber is therefore again the cube.

When $\dim M=2$, select an edge of the corner polygon. The neighboring site at that edge, paired with all cube sites, fills the preimage of a line of $M$-parities, together with $U$. This is a parity hyperplane. All its facet normals annihilate the direction of the edge by the midpoint rule of \S\ref{Cubical_Dual_Cells:ss3}, making it free. Project again. When $\dim M=1$, $U$ itself is a hyperplane, so the line $M$ is free. The final projection is the box $C$. Lift the Voronoi property successively by the free-direction theorem Section~\ref{sec:Free_Directions}. This proves the result.
\end{proof}

\subsection{A dual four-cell containing a prism}\label{Product_Cells:prism}\label{Product_Cells:ss2}
For a face $J$ of the tiling, $\D(J)$ denotes the centers of tiles containing $J$, with their dual incidences. A \emph{local scaling} assigns to the oriented dual edges $xy$ in the cell covectors $q_{xy}$, positive multiples of the facet normals pointing from $x$ to $y$, such that $q_{yx}=-q_{xy}$ and the sum on every dual $2$-face is zero.
\begin{thm}\label{Product_Cells:num2}\label{Product_Cells:local}
Let $J$ be a codimension-four face of a parallelohedral tiling in dimension $d\ge4$, and suppose $\D(J)$ contains a triangular-prism dual $3$-cell. Then $\dim\operatorname{aff}\D(J)=4$ and $\D(J)$ has a local scaling. In fact there is a single linear map on the span of the edge vectors taking them to the indicated covectors.
\end{thm}
\noindent This result addresses a restricted part of the dimension question formulated in \cite[\S12]{G}. It applies to the canonical face-to-face lattice tiling, which we use throughout.

\subsubsection{The base and its sections}
Write the prism over a codimension-three face $F\supset J$ as
\[
             \{0,u,v\}+\{0,w\}.
\]
Let $M=\lin(F-F)$. The normals at $u,v,w$ annihilate $M$. By the rectangular dual faces the first two annihilate $w$ and the third annihilates $u,v$. On the triangle $0,u,v$ scale the three normals so they add to zero cyclically. Call the first two $N_u,N_v$. The midpoint computation of \S\ref{Cubical_Dual_Cells:ss1} gives
\[
 0<N_u(v)=N_v(u)<\min\{N_u(u),N_v(v)\}.
\]
The upper bounds follow by testing the relative interior facet midpoints $u/2,v/2$. The resulting two by two matrix is symmetric positive definite, so $T=\lin(u,v)$ is a plane and
$E=T\oplus\R w$ is complementary to $M$. Choose coordinates on $T$ making the displayed positive form Euclidean, and take $w$ as a perpendicular unit vector in $E$.

Projection along $M$ maps $P$ onto $C=H\times I$ with $I=[-1/2,1/2]$ and $H$ the Voronoi hexagon of $\Gamma=\Z u+\Z v$ in $T$. In detail, the six inequalities for $\pm u,\pm v,\pm(u-v)$ give the corresponding bisector hexagon. If $h$ is the point with $2h\cdot u=|u|^2$ and $2h\cdot v=|v|^2$, its corners are $h,h-u,h-v$ and their negatives, by the strict inequalities above. This hexagon has opposite sides paired by $u,v,u-v$, hence tiles the plane by $\Gamma$ and equals its Voronoi cell by covolume. The prism centers give all three corners $h,h-u,h-v$ at both endpoints of $I$, by translating $F$ into $P$ in the six ways. Inversion gives the other corners. The supporting planes give the reverse inclusion, proving the claim.

All corner fibers are full-dimensional in $M$, of two possible shapes $F_+$ and $-F_+$. Indeed the first three at either endpoint of $I$ are copies of $F$ in the given coordinates and the other three are their negatives. The corner fiber cannot be larger than $F$ because it is an exposed face of the same dimension containing $F$. The boundary fibers of $C$ agree under translation across each paired facet by the corresponding vector of $\Gamma+\Z w$.

In fact $\Lambda\cap E=L_0=\Gamma+\Z w$. Taking differences of the first three corner fibers at both levels shows that $P-P$ contains
\[
 \operatorname{conv}\{\pm u,\pm v,\pm(u-v)\}\times[-1,1]\times(F_+-F_+).
\]
Every coset of $L_0$ in $E$ has a representative in the interior of this product. Round the coefficients of $u,v$ to $[-1/2,1/2]$, choosing opposite signs if both are tied, so that the absolute value of the sum is strictly less than one. Round the $w$ coefficient too. Since $\inter(P-P)$ contains no nonzero point of $\Lambda$, the claim follows.

Let $L$ be the projected lattice in $M$ and let $\phi(m)$ be the base shift modulo $L_0$ for $m\in L$. The sections $S(z)=\{y:(z,y)\in P\}$ over $C$ extend periodically, are full-dimensional and vary continuously. Full dimension follows by convex interpolation of corner fibers. Continuity follows by the same interpolation argument as for a box in \S\ref{Cubical_Dual_Cells:ss2}, using boundedness of all fibers. At any base point $z$, the cells $m+S(z-\phi(m))$ tile $M$ face-to-face, by the restriction and packing proof there. These assertions do not require central symmetry of $F_+$.

The set $J$ is a facet of $F$. At $z_0=(h,1/2)$ its fiber is the common panel of site zero and exactly one further projected site $p$. Every center of $\D(J)$ projects to $0$ or $p$, and all lifts of these two sites whose boxes contain $z_0$ occur by the fiber pairings. The first group spans $E$ and the second lies in $p+E$, proving the dimension assertion.

\subsubsection{The local normal equations}
Near a relative interior point of the common panel only these two projected sites occur. For a nearby generic $z$, write $X\in L_0$ and $Y\in\phi(p)+L_0$ for the unique nearest centers in the base, so the actual sites are $(X,0),(Y,p)$. The panel persists by a short transverse segment with endpoints in the two cell interiors. Normalize the separating covector as
\[
                  N_{XY}=(b_{XY},\mu),
\]
where $\mu$ is a fixed outward covector in $M$ of the original panel at site zero. Indeed all these cross facets contain $J$ and their restrictions point to the other side. Conversely every cross facet in $\D(J)$ occurs in this way. Its restriction to $M$ is nonzero since facets whose normals annihilate $M$ are precisely the lifts of the facets of $C$, all within one group. Thus its relative interior projects onto open sets arbitrarily close to $z_0$.

Cross a single wall of the overlay of the two nearest-site diagrams at $z_0$. Write $r=Y-X$. When only one site changes, the three tiles meet at a true triangular ridge. This follows from the open wall patch in $E$ of dimension two with an interface of dimension $d-4$ in each fiber. Since the within-group facet has normal proportional to its base displacement, the positive cyclic dependence, with the $M$ part fixed, gives
\[
                          \Delta b=\kappa\,\Delta r,\qquad \kappa>0.
\]
If coincident walls are crossed the two sites change by the same vector. The facet is translated and both jumps vanish.

The two horizontal planar fans are the three-ray fan at $h$ and either an empty fan, a line, the same fan or its inverse. On the interval factor there is a wall of the first diagram, possibly shared. As in Lemma~\ref{Free_Directions:num3}, in each planar section all nonzero horizontal jumps have the same coefficient. Against a line one ray cancels and three active rays remain. Against an empty fan all three remain. In either case the unique dependence between the three jumps fixes the coefficient. Against the same fan all cancel. In the inverse case the three upper planar sites are $c_0-a_i$ for the three lower sites $a_i$, and the pairs are selected by maximizing and minimizing the displacement functional on the $a_i$. Thus the relative vector and the normalized covector repeat after half a turn. The three jumps over that half-turn form a nondegenerate triangle and again the coefficients agree.

Vertical switches do not change the horizontal part of $b$, and horizontal switches do not change the vertical part. Consequently there are $\alpha,\beta>0$ and $q\in E^*$ such that on all the sectors
\[
           b_{XY}=B(Y-X)+q,\qquad B=\alpha I_T\oplus\beta I_{\R w}.
\]
A coefficient on a block without jumps can be chosen arbitrarily positive. We identify vectors and covectors on $E$ in the chosen Euclidean coordinates.

To eliminate $q$, take $(z_0,y)$ in $J$ and evaluate each facet equation at that point. The midpoint formula gives
\[
    \big(B(Y-X)+q\big)\cdot(2z_0-X-Y)+\mu(2y-p)=0.
\]
The term involving $B$ equals $|z_0-X|_B^2-|z_0-Y|_B^2$, constant because the choices are products of ties in the two factors. Thus $q$ annihilates the variations of $X+Y$. These span $E$. A vertical switch contributes once or twice the vertical vector. Each of the three rays of the first horizontal fan contributes once or twice its corresponding jump vector, and two of these are independent. Hence $q=0$.

Define a linear map on $E\oplus\R p$ by $x\mapsto (Bx,0)$ on $E$ and $p\mapsto (0,\mu)$. Its images on all cross edges are exactly the normalized covectors just obtained. For edges within one group, the projected boxes have a common facet since an ambient facet projects to dimension at least two. They are neighbors in the same base diagram, with actual normals the corresponding horizontal or vertical base normals. The linear map gives positive multiples of those as well. All oriented sums telescope, completing the proof of Theorem~\ref{Product_Cells:local}. \hfill$\square$

\subsection{Scope of the local result}\label{Product_Cells:ss3}
For a prism the triangular base fixes the relative scales on its horizontal edges. Its vertical scale can be chosen independently when one considers the prism alone. A larger cell can impose a ratio between these two scales. Theorem~\ref{Product_Cells:local} shows consistency within each separate dual $4$-cell containing the prism. It does not identify the ratios imposed by different $4$-cells. An analogous local argument for a cubical $3$-cell uses three interval factors, with the same two-group calculation and no planar fan case.
\par\endgroup

\section{Coherence in dual four-cells}\label{sec:Four_Cell_Coherence}
\begingroup

\noindent Ordine \cite[Theorems~7--8]{O} proves coherence in a
$3$-irreducible tiling. See also Grishukhin
\cite[Theorem~3 and Proposition~2]{GrO}. Here the exclusion of
cubes and triangular prisms is imposed only on the three-faces
of the four-cell under consideration. We retain the separation argument from that work. For the case of pairwise complementary squares we use a signed linear dependence, a five-cycle, and projections of a cube with one vertex omitted. This avoids the polytope computation in \cite[\S7.6]{O} and applies in arbitrary ambient dimension.

\begin{thm}\label{Four_Cell_Coherence:num1}\label{Four_Cell_Coherence:main}
Let $D=\D(J)$ be a dual $4$-cell of a canonical parallelohedral tiling. Suppose none of its dual $3$-faces is a cube or a triangular prism. Then any square in $D$ has the same ratio of normal scales from the two pyramids incident with it in $D$. In particular $D$ has a local scaling.
\end{thm}

\subsection{Conventions and geometric facts}\label{Four_Cell_Coherence:ss1}
We use the dual incidence complex of the tiling. The boundary of $D$ is a three-sphere. We identify its vertices with centers of tiles $P+x$ containing $J$, with $P$ centered at zero. A square means an actual parallelogram dual $2$-cell. The other $2$-cells are triangles. A local scaling multiplies oriented unit facet normals by positive numbers, the same under reversal, whose scaled normals sum to zero around triangles. It gives opposite sides of a square equal scales. The dual $3$-cells here are tetrahedra, octahedra or square pyramids. They have local scalings unique up to a common factor \cite[Lemma 3]{O}. For a pyramid every base edge is incident with a triangular side and the four triangles synchronize around the apex. The four scaled base vectors sum to zero, so opposite sides have the same scale.

Use the quotient by $\lin(J-J)$, a real four-space. Sites project distinctly. For any two sites $p,q$ a functional on this quotient takes its minimum at $p$ and maximum at $q$, with distinct values. It may be chosen so that every minimizing site $r$ has $r+q-p$ also in $D$. Indeed the contact
\[
                  C=(P+p)\cap(P+q)
\]
is a face containing $J$. Choose a sum with positive coefficients of the outward normals of the facets cutting out $C$ in $P+p$. At $z\in\relint J$ this functional on $z-P$ is minimal at $p$ and maximal at $q$, by central symmetry. Equality at $r$ means $z-r\in C-p$, so $z\in P+r+q-p$. These facts are also part of \cite[Lemma 4]{O}.

The contact $C$ is centrally symmetric with center $(p+q)/2$. Its incident sites form a centrally symmetric dual subcell, with $p,q$ opposite. A second pair with the same midpoint determines exactly the same contact since the midpoint is in its relative interior. In particular, the four vertices of a parallelogram in the site set are in a common centrally symmetric subcell. Unless that subcell is all of $D$, it is either the square itself or an octahedron containing it as an equator. We also use Ordine's Corollary~6 \cite[pp.~37--38]{O}. Two distinct squares either have a common edge direction, or meet at just one vertex and have complementary direction planes, still complementary after the above projection.

Here is a direct proof of the part of Corollary~6 we need. For a square with sides $a,b$, normalize the facet covectors by $n_a(a)=n_b(b)=1$. They annihilate the other direction and $\lin(J-J)$, by the translated facet equalities. For any other facet label $s$,
\[
                 |n_s(a)|+|n_s(b)|<1.
\]
In fact all four $(\pm a\pm b)/2$ are relative interior points of square-dual ridges of $P$. Only the two indicated facet inequalities are tight there. Now take a second square with neither direction in common. If a vector in the quotient lies in both direction planes, the largest absolute coefficient in either expression is strictly smaller than the largest in the other, by applying these covectors, unless the vector is zero. Hence the two planes are complementary.

The four tiles of the first square contain in their union
\[
                        B+[-1,1]a+[-1,1]b,
\]
where $B$ is the primal ridge dual to that square. Each of its four orthants follows by taking convex combinations of the copies of $B$ in one tile. At a point $z\in\relint J$, the projection of $B$ along $a,b$ to the quotient by their span has full dimension there, with interior directions from $z$. This remains true on first taking the quotient by $\lin(J-J)$, since this space lies in $\lin(B-B)$. Thus locally in the transverse four-space the four tiles cover all small displacements whose image modulo the first direction plane lies in that open cone of interior directions. More explicitly the tangent cone of $B$ contains $\lin(J-J)$ as lineality, and the prism inclusion gives the sum of that cone and the first direction plane. The same holds for the second square. Complementarity lets us prescribe both transverse images independently, so these two unions overlap on an open set. Their tile lists must have a common member. There is just one since any two common vertices would give a nonzero common direction in the quotient.

\subsection{The signed equations}\label{Four_Cell_Coherence:ss2}
Choose an orientation of the three-sphere. For each square $S$ select a cyclic list of vertices and take the two incident pyramids in a fixed order. Compare their logarithmic ratios for the two edge directions of $S$. Denote the difference, with the sign specified below, by $c_S$. Call $S$ defective if $c_S\ne0$. There is an equation at each site $x$,
\begin{equation}\label{Four_Cell_Coherence:eq}
                 \sum_{S\ni x}\sigma_{S,x}c_S=0,
       \qquad (\sigma_{S,x})_{x\in S}=(+1,-1,+1,-1)
\end{equation}
in the selected orders.

Indeed orient the two-sphere link at the vertex $x$ by taking the radial direction first. Its vertices are the edges leaving $x$, its arcs are the incident $2$-cells and its regions are the incident $3$-cells. Around each region sum the successive differences of its log scales on those edges, following boundary orientation. The sum is zero. At each arc the two contributions cancel if its $2$-cell is triangular. At a square they give a signed difference of the two ratios. To check the sign, orient that square as a boundary face of the first pyramid. At every corner the boundary traversal in its link compares the incoming and outgoing edges in the same order, up to a global reversal of the convention. The two directions exchange places at successive corners. Opposite sides have identical scales in both pyramids, so the contributions alternate. Choose $c_S$ to be the contribution at the first listed vertex. This gives \eqref{Four_Cell_Coherence:eq}. In particular no defective square has a private vertex in the defective family.

\subsection{Pairs with a common direction}\label{Four_Cell_Coherence:ss3}
We include the reduction based on \cite[Lemma~19 and \S\S7.4--7.5]{O} to specify its local hypotheses. In the following separation arguments the boundary of a prism or parallelepiped is embedded in the dual three-sphere using actual faces, except that certain squares may be equators of octahedra. Subdivide each such octahedron into two pyramids along that equator. The octahedra are distinct because the square centers are distinct. In each case the embedded two-sphere separates the three-sphere into two sides. Let $n_1,n_2$ count the sites off the sphere on the two sides. A site on one side and a site on the other have opposite positions in their centrally symmetric contact subcell. Unless they are opposite in $D$, this subcell is proper and must have been cut. Indeed no single cell after subdivision can meet both open sides at vertices. Thus the two sites are opposite apices of one of the split octahedra. Conversely every split yields one such pair. Its two apices are off the sphere, as checked below, and are on opposite sides by the two pyramids. Hence the number of splits is exactly $n_1n_2$ minus the number of opposite pairs in $D$ across the two sides.

\paragraph{Centrally symmetric $D$.}
Suppose first that $D$ is the dual of a contact of opposite sites. Inversion in that midpoint takes any square to a distinct translate, since the centers of different contacts differ. The two squares give the eight vertices of a parallelepiped. The shift is independent of the square directions even after projection, since it is annihilated by the two side normals and the projected vertices are distinct. Each of the four further faces is a square or an octahedral equator, since its center differs from that of $D$. In either case its edges are true edges. Neither apex of a split octahedron is one of the eight, since each of the four vertices outside the equator is diagonally opposite an equator corner in another parallelogram of sites. The two diagonals have the same midpoint, excluding the required facet contact with that corner.

The central involution swaps the two sides. It preserves orientation on the three-sphere (dual to the antipodal action on the primal transverse link) and reverses it on the embedded two-sphere. Thus $n_1=n_2=n$, and $n^2-n\le4$ counts the splits. If $n=0$, every pair of the eight not an edge of the parallelepiped is opposite in a larger contact, so the graph would have no triangle. If $n=2$, there are two splits at opposite faces. The octahedra on these faces are translates, since reflection takes one to the other and each is centrally symmetric. Together they exhaust the twelve sites. All sites then come in pairs on the step $w$ between the two faces. Here $w$ is a facet step from the parallelepiped.

We spell out the elementary product implication in this last situation. The sites of the first octahedron are at the bottom level of the $w$ normal and their translates at the top, by the unit width between paired facets. All such pairs meet in that hyperplane of the tiling through $J$. A facet between different pairs cannot join opposite levels since it would lie in this hyperplane, where the paired facets have disjoint relative interiors. Every facet between two bottom sites is translated to one between their top sites, with both containing $J$, so its normal annihilates $w$. The cones therefore split off the interval direction and the horizontal dual is the octahedron. Its triangular faces times the interval are prisms, a contradiction.

It remains that $n=1$. No octahedron was split. Each of the six square faces has one pyramid on each side, necessarily with the single extra site on that side as apex. No other parallelepiped vertex is adjacent to all four corners of a face. These twelve pyramids exhaust the boundary since they already have two incident cells at every two-face and the adjacency graph is connected. On one side the six pyramid scalings can be matched on all shared triangles. Their transition factors have product one at each parallelepiped vertex by evaluating on the edge to the apex, and the dual of the boundary of the parallelepiped is a two-sphere. After matching, the scales are constant on each of the three edge directions by opposite-side equality. Reflecting these choices to the other side preserves all three scales. This proves coherence.

\paragraph{Asymmetric $D$.}
Suppose two distinct squares have common direction $w$. The bottom sites of the $w$ normal are exactly the sites $p$ of $D$ with $p+w\in D$. Indeed only the extreme levels of the strip can support such a pair, and conversely facet pairing gives the translate. They constitute a proper dual subcell $L$, being precisely the common sites for $J$ and $J-w$, as in \cite[Lemma~4]{O}. It contains two different edges from the two squares. If $L$ contained a square then that square and its translate by $w$ would give eight sites in a proper centrally symmetric contact subcell, impossible under the assumptions. Hence $L$ is a triangle, tetrahedron or octahedron.

Choose a triangle of $L$ on one of the two specified edges. It and its translate give a prism with actual triangular bases. At least one lateral square is genuine, and the others are genuine or octahedral equators by the contact rule. An apex of a split octahedron cannot be in the prism since either of the remaining vertices is diagonally opposite an equator corner in another lateral parallelogram. The two diagonals have the same midpoint, excluding the required facet contact. Each such apex has intermediate height. In fact if both were at the two extreme levels, translating the top site down would give another pair in $L$ with the midpoint of an edge of $L$, which is impossible.

Both sides of the embedded prism boundary have off-sphere sites. Otherwise no split is possible, and some three-cell has all sites in the prism. No diagonal of a rectangular side can be an edge. The prism graph has no four-clique, no vertex of degree four and no octahedron, excluding all possible three-cells. Thus $1\le n_1n_2\le2$ and $n_1+n_2\le3$. If $L$ has dimension three there are at least two further sites in its paired layers together, plus the two intermediate apices of a split, a contradiction. So $L$ is a triangle. Both original squares belong to the prism, leaving only one possible split. Now $n_1=n_2=1$ and only the two original lateral squares are genuine squares of $D$. Indeed a new square cannot contain both intermediate sites since their pair has octahedral contact, and cannot contain just one by the equality of opposite height sums. The six prism vertices alone give no other parallelograms. Each of the two original squares has private vertices, so both are coherent by \eqref{Four_Cell_Coherence:eq}.

\subsection{Complementary squares}\label{Four_Cell_Coherence:ss4}
We are left with a family of defective squares any two of which meet at a vertex and are complementary in the quotient. We show this family is empty.

\begin{lem}\label{Four_Cell_Coherence:num2}
A nonempty such family must consist of exactly five squares, with all sites of the family belonging to exactly two squares. After numbering the squares modulo five, the sites can be denoted by $u_i,v_i$ so that on square $i$ the opposite pairs satisfy
\begin{equation}\label{Four_Cell_Coherence:tour}
                       u_i+v_i=u_{i-1}+v_{i-2}.
\end{equation}
Here $u_i$ belongs to squares $i,i+1$ and $v_i$ to $i,i+2$.
\end{lem}
\begin{proof}
The integral matrix in \eqref{Four_Cell_Coherence:eq} has a nonzero real kernel on this family. Take a nonzero integral solution by elimination and divide by its content. Keep the squares with odd coefficient. At each site of the retained family the number of squares is even, and at most four. For the latter bound, some retained square avoids that site (otherwise a different vertex on one of the squares would be private). It must meet the squares through the given site in distinct vertices.

If $r$ squares remain, a square containing $b$ sites of degree four meets $4+2b=r-1$ others. Thus $b$ is constant, $r$ is odd and $4\mid rb$, giving $b=0$ or $4$. In the latter case $r=13$ and there are thirteen sites. The binary matrix $A$ of incidence of squares versus sites has $AA^T=\mathbf1\mathbf1^T+I$ of rank twelve. Its kernel on site values consists of the constants. But any binary coordinate of site parity in the lattice belongs to this kernel, since a parallelogram has zero parity sum. This contradicts distinct parities of any two incident sites, whose midpoint cannot be a tile center.

Thus $r=5$ and there are ten sites, each on exactly two retained squares. No discarded square can exist since it would meet these five in pairs at its sites, an odd total. Returning to the original real relation, the two contributions at any site have opposite signs. Orient the edge of the complete graph on five squares at that site from the positive contribution to the negative one. Each vertex has two incoming and two outgoing edges, with outgoing sites diagonally opposite. The regular tournament on five vertices is unique up to relabeling. Indeed choose a vertex $0$ and label its two out-neighbors $1,2$ with $1\to2$. Label the in-neighbors $3,4$ with $3\to4$. Vertex 2 must beat 3 and 4, and the remaining degrees force $1\to3$ and $4\to1$. The arcs are exactly $i\to i+1,i+2$. Their sites satisfy \eqref{Four_Cell_Coherence:tour}.
\end{proof}

Use the transverse four-space and the same letters for projected sites. All equations are affine. Equation~\eqref{Four_Cell_Coherence:tour} says $u_i+v_i+v_{i-1}$ is constant, so by shifting the origin we have
\[
                          u_i=-v_i-v_{i-1}.
\]
The five $v_i$ span this space since any two squares are complementary. Write their unique relation up to scale as $\sum x_i v_i=0$, and put $c=\sum x_i/3$, choosing its sign so that $c\ge0$.

\subsubsection{A projection test without enumeration}
Quotient the transverse space further by the direction plane of square $0$, using its image as origin. Every site outside that square must map to a boundary point of the convex hull of the ten images. Here and below boundary includes a point on an edge that is not necessarily a vertex.

To see this, in the transverse four-space consider the full-dimensional convex hull $Q$ of the ten sites. For every two distinct sites $a,b$ the interiors of $Q-a$ and $Q-b$ are disjoint by the separating functional above. If $p$ outside the square mapped to an interior point, some interior point of $Q$ would equal $p+v$ with $v$ parallel to the square. By moving along the segment from $p$ we can make $v$ arbitrarily small, retaining interior. Then $v$ belongs to the square minus one of its vertices $a$ by choosing the appropriate corner. This gives an interior point of $Q-p$ lying in $Q-a$, impossible.

Write $a$ for the common image of $v_0,v_3,u_0,u_4$ under the linear quotient before recentering. The image of $v_4$ is $-2a$. With $r,s,t$ the recentered images of $v_1,v_2,v_4$ we have $t=-3a$. Set $q=t-r-s$. The other three recentered images, those of $u_1,u_2,u_3$, are $s+q,q,r+q$. Hence the seven positions before allowing coincidences are
\[
                    0,\ r,\ s,\ q,\ r+q,\ s+q,\ r+s+q.
\]
This is a linear image of the unit cube with the corner $(1,1,0)$ removed. The map from the three-space to the two-space has kernel generated by
\[
                       (R,S,U)=(x_1+x_4-c,\ x_2+x_4-c,\ x_4-c).
\]
Indeed these coefficients follow by substitution, and this is a nonzero triple. If it were zero then $x_1=x_2=0,\ x_4=c$ and $x_0+x_3=2c$. In the original four-space the relation then reads
\[
               (x_0-c)v_0+(x_3-c)v_3+c(v_0+v_3+v_4)=0.
\]
The first two terms are a multiple of $v_0-v_3$, and $v_0+v_3+v_4=v_3-u_0$ is an independent side at $v_3$. This would give all $x_i=0$.

The four other squares project to two-dimensional parallelograms by complementarity. Their side spans are those of $(r,t)$, $(s,q)$, $(r,q)$ and $(s,t)$. Consequently
\[
                      R,S,R-U,S-U\ne0.
\]
In particular $x_1,x_2$ and, by rotation, all $x_i$ are nonzero.

Suppose $U\ne0$. If the signs of $R,S,U$ differ, one of the two orientations of this kernel vector points strictly into the truncated cube from one of $(0,0,1),(1,0,1),(0,1,1)$. Indeed orient to make the last component negative. At each listed corner all three unit edges remain. An interior point of a full-dimensional convex body maps to an interior point under a surjective linear map, contradicting the boundary test. For equal signs orient all three positively. The negative of this vector points into the interior from $(1,1,1)$ if $U<R+S$, since the extra half-space cutting out the missing corner is $z_1+z_2-z_3\le1$. We conclude that before any change of orientation,
\[
        U=0\quad\text{or}\quad
        R,S,U\ \text{have like signs and }\ |U|\ge |R|+|S|.
\]

\subsubsection{Eliminating the final relation}
Rotating the indices and using $R-U=x_1,\ S-U=x_2$, we obtain for every $i$ with $x_i\ne c$
\[
 \operatorname{sgn} x_{i\pm2}=\operatorname{sgn}(c-x_i),
       \qquad 0<|x_{i\pm2}|<|c-x_i|.
\]
If any $x_i$ is strictly between 0 and $c$, its two neighbors in the step-two cycle are as well. Thus all five are, and adding $x_i+x_{i+2}<c$ over the cycle gives $6c<5c$. If $x_i>c$ then $x_{i+2}<0$ with $|x_{i+2}|<x_i-c$, but applying the same bound at $i+2$ gives $x_i<c+|x_{i+2}|$, impossible.

It follows that $c>0$, and every entry either equals $c$ or is negative. The sum $3c$ forces exactly one negative entry, equal to $-c$. Rotate to make it $x_4$. Then $v_4=v_0+v_1+v_2+v_3$, and since $u_0=-v_0-v_4$ this gives the affine equality in the transverse space
\[
                    2v_4+u_0=v_1+v_2+v_3.
\]
Choose the separating functional of \S\ref{Four_Cell_Coherence:ss1} and normalize it to an affine functional $\ell$ with minimum $0$ at $v_3$ and maximum $1$ at $v_4$. The coefficients on each side sum to $3$, so applying $\ell$ gives
\[
 2+\ell(u_0)=\ell(v_1)+\ell(v_2)\le 2.
\]
Thus $\ell(u_0)=0$. The translation property of the minimum therefore gives, in the \emph{original} site set, the extra site $u_0+v_4-v_3$. But the midpoint of this site and $v_3$ is the midpoint of $u_0,v_4$, a diagonal of square 1. Its entire dual contact is that square. This would put $v_3$ in square 1, a contradiction.

\subsubsection{Conclusion}
No defective square exists. The scalings on the $3$-cells thus agree up to factors across every common $2$-cell. The log transition constants sum to zero about each edge of $D$ by evaluating on that edge. They integrate on the dual of the boundary three-sphere since its first real cohomology is zero. Rescaling the $3$-cells gives the asserted local scaling. \hfill$\square$
\par\endgroup

\section{Scale classes in arbitrary dual cells}\label{sec:Scaling_Classes}
\begingroup
\newcommand{\supp}{\operatorname{supp}}
\noindent The local existence of a canonical scaling is a substantial hypothesis. Given this hypothesis, we describe its possible freedoms. In every dimension any two independent scale classes involving triangles meet on an actual product of two triangles. This statement uses no affine-dimension hypothesis on the set of tile centers.

\subsection{The local statement}\label{Scaling_Classes:ss1}
Use the canonical face-to-face lattice tiling by the centered parallelohedron $P$ in $\R^d$. At a primal face $J$ of codimension $k$ let $D=\D(J)$ be the topological dual cell. Its vertices are the centers of the tiles containing $J$. For background on these conventions and the dual cells of dimensions two and three see \cite[\S2]{G}. A square denotes a dual parallelogram, with no metric implication. A \emph{local scaling} is a positive number on each unoriented edge occurrence in $D$ such that the scaled oriented unit normals sum to zero cyclically on every triangular dual face and opposite sides of squares have equal numbers. Edges directed from $a$ to $b$ use the normal pointing out of $P+a$ into $P+b$.

Partition the edges of $D$ into \emph{classes} by the equivalence relation generated by belonging to a common triangle or being opposite sides of a square. In the presence of one local scaling, all others are obtained by independently multiplying each class by a positive constant. This follows from uniqueness of a positive dependence up to scale at a triangle. A class without a triangle consists of parallel edges with the same displacement up to sign, by translation across squares. Call it an interval class. Write $I$ for a segment and $\Delta^j$ for a $j$-simplex.

\begin{thm}\label{Scaling_Classes:num1}\label{Scaling_Classes:main}
Suppose $D$ has a local scaling.
\begin{enumerate}
\item Each interval class gives a direct interval factor of $D$, both in the fan dual and in the site set. In particular every site occurs in a pair in the specified direction.
\item For any two classes containing triangles there is a dual $4$-face of $D$ that is a product $\Delta^2\times\Delta^2$ with the two edge classes as its factors. This is a product of the actual sites and also of the face incidences.
\item If $k\le6$ and there is more than one class, the entire cell decomposes as a product of its classes, in incidences and in the actual site set.
\end{enumerate}
\end{thm}

The last assertion concerns products inside the ambient space. The argument permits a single factor to have more affine dimensions in the site set than its combinatorial dimension. For arbitrary $k$, parts 1 and 2 imply that agreement of two local scalings up to constants on all products of two triangles fixes their ratio up to a common multiplier on all noninterval classes. In particular it suffices to test one such product connecting each adjacent pair along a spanning tree on the noninterval classes.

\subsection{A convex representation from the local scaling}\label{Scaling_Classes:ss2}
Translate a site to zero. Put $M=\lin(J-J)$, $V=\R^d/M$, and use a bar for projection to $V$. On an oriented edge $a\to b$ write $q_{ab}\in V^*$ for the scaled normal. It annihilates $M$ since the facet contains $J$. The sum of these covectors is zero on squares as well as triangles. Integrating on the topological cell gives a function $f$ on the sites with $f(0)=0$ and $f(b)-f(a)=q_{ab}$.

The polytopality assertion in the next lemma is the local
scaling criterion of \cite[Theorem~3.5]{Fans}. We give the construction
to identify the symmetric map relating the resulting covectors to the
projected sites. This additional relation is used in the product argument.

\begin{lem}\label{Scaling_Classes:num2}\label{Scaling_Classes:convex}
The convex hull $Q$ of the points $f(a)$ has dimension $k$ in $V^*$. Its face incidences are those of $D$. There is a linear symmetric map $S:V^*\to V$ with $Sf(a)=\bar a$. We do not assume $S$ invertible or positive definite.
\end{lem}
\begin{proof}
At $x\in\relint J$ quotient the tangent cones of the incident tiles by $M$. They form a complete fan of pointed cones in $V$. On the cone of tile $a$ use the linear function $z\mapsto f(a)(z)$. The functions agree on shared walls since their differences are the wall normals. They agree on lower faces by connectedness around each such face. The resulting homogeneous function is convex. Its slope strictly increases at each crossing of a wall along a generic line because the difference is a positive normal in the crossing direction. General lines follow by continuity. Hence it is the support function of $Q$, with precisely the given maximal cones of linearity. Indeed each linear piece supports it globally, and any larger region of linearity containing two cone interiors would contain a segment crossing a wall generically, contradicting the strict increase. Its cones are pointed, proving full dimension. Reversing the fan incidences gives the assertion about $D$.

For any distinct sites $a,b$ the contact $(P+a)\cap(P+b)$ contains $J$ and the midpoint $(a+b)/2$. Its dual graph is connected. Integrating within that graph shows that $f(b)-f(a)$ annihilates $(a+b)/2-x$. Apply the same assertion to $0,a$ and $0,b$ and subtract to obtain
\[
                          f(a)(\bar b)=f(b)(\bar a).
\]
Thus if $\sum c_a f(a)=0$, then all $f(b)$ annihilate $\sum c_a\bar a$, which must be zero since the $f(b)$ span. This defines $S$ and proves its symmetry.
\end{proof}

For an oriented edge $e$ write $t_e$ for the site displacement and $q_e$ for its scaled normal. If $e,g$ are in different classes, then
\begin{equation}\label{Scaling_Classes:orth}
                          q_e(\bar t_g)=q_g(\bar t_e)=0.
\end{equation}
Indeed these values are equal by Lemma~\ref{Scaling_Classes:convex}. Multiply the scale of the class of $e$ by two and repeat. The left side doubles and the right side is unchanged.

For class $i$ put $U_i=\lin\{q_e:e\in i\}$ and $W_i=\lin\{\bar t_e:e\in i\}=SU_i$. The spaces $W_i$ are independent, in the sense that their sum is direct. Given $\sum w_i=0$ with $w_i\in W_i$, each $w_i$ is annihilated by $U_j$ for $j\ne i$ by \eqref{Scaling_Classes:orth}, then by $U_i$ by the displayed relation on the $w_i$. The $U_j$ span $V^*$, so $w_i=0$.

\subsection{The projected sites and their products}\label{Scaling_Classes:ss3}
Set $X=SQ=\operatorname{conv}\{\bar a:a\in D\}$. We say a finite set is antipodal if for every two distinct members a linear functional attains its maximum on the first and its minimum on the second, with different extremal values.

\begin{lem}\label{Scaling_Classes:num3}\label{Scaling_Classes:product}
All $\bar a$ are distinct vertices of $X$, and their set is antipodal. Moreover
\[
                              X=\prod_i X_i
                    \quad\text{in }\ \bigoplus_i W_i,
\]
where $X_i$ is the projection to $W_i$. Every face of $X$ lifts by $S$ to a face of $Q$ having precisely the corresponding vertices. In particular an edge of $X$ lifts to an actual edge.
\end{lem}
\begin{proof}
For distinct sites $a,b$ separate the two tiles by a supporting hyperplane through their common contact. Its normal annihilates $M$ since the contact contains $J$. The width of $P$ in that direction is attained by $a-b$ up to sign. Every other difference of sites is in $P-P$, since the tiles have a point in common. This proves distinctness and antipodality in the quotient. If a projected site were a convex combination of others, use the functional maximizing there and minimizing at one with positive coefficient to obtain a contradiction. Thus each projected site is extreme. Composition of an exposing functional with $S$ gives the stated lift and no extra vertices.

Every edge of $X$ therefore lies in the direction space of one $W_i$. To maximize a linear functional on the $i$-coordinate one can walk on strictly increasing edges from any nonmaximizing vertex. This is because the edge rays generate the tangent cone. Such steps preserve every other coordinate. By treating the coordinates successively, with functionals exposing any prescribed vertices in the factors $X_i$, every tuple of those vertices is attained. This proves the product.
\end{proof}

The following observation will be used repeatedly. Whenever $\bar b-\bar a=\bar d-\bar c$ and $a,b$ are actual facet neighbors, then $d-c=b-a$, and $c,d$ are also actual facet neighbors. Indeed their common projected displacement attains the width on the normal of $b-a$. The positions of $a,c$ therefore have the same value on this normal. Thus $x\in J$ lies in the actual facet of that direction on tile $c$, and $c+b-a$ belongs to $D$. Its projection is $\bar d$, so it is $d$ by distinctness.

Any parallelogram face of $X$ lifts to a square face of $Q$. Its sides lift to true edges, so the observation gives equal opposite site displacements. The lift has just four vertices. If it were a tetrahedron, its diagonally opposite pairs would be actual facet neighbors. This is impossible because the two pairs have the same midpoint, which for a facet pair lies in the relative interior of the common facet and hence in just two tiles. The four-vertex lift is therefore two-dimensional. In particular the increments of $f$ along parallel oriented sides agree, by equality of the scales on opposite sides of a square.

For each factor take the layer with all other coordinates zero. This is a face of $X$ since the site zero projects to a vertex. Let $Q_i$ denote its lift in $Q$. For any edge in $X_i$ the corresponding displacements and $f$-increments in all parallel layers are identical. To see this move the other coordinates one edge at a time. At each step use the preceding square argument on the product of those two edges. Thus writing a tuple as $(a_i)_i$, where $a_i$ denotes its actual representative site on the $i$-layer through zero, its actual site and normal potential are
\begin{equation}\label{Scaling_Classes:sum}
                         a=\sum_i a_i,\qquad
                         f(a)=\sum_i f(a_i).
\end{equation}
These formulas follow by walking on the factor edge graphs from zero.

In particular $Q$ is the Minkowski sum of the $Q_i$, since every vertex tuple occurs. Also $\lin Q_i=U_i$. Indeed each edge of $Q$ in class $i$ joins vertices with the same coordinates outside $i$, by the definition and independence of the $W_i$. Formula~\eqref{Scaling_Classes:sum} places its displacement in $\lin Q_i$. Conversely every edge of $Q_i$ projects to a nonzero vector in $W_i$, so is in class $i$. The same assertions hold for the spans of actual site differences in place of the normal spans. When $S$ is injective on $U_i$, the subspace $U_i$ is independent of the sum of all other normal spans, since their images are independent. Then $Q$ is a direct product with factor $Q_i$. If the actual site span of that factor also projects injectively to $W_i$, the same applies to the site spans.

\subsection{Detecting the noninterval classes}\label{Scaling_Classes:ss4}
\begin{lem}\label{Scaling_Classes:num4}\label{Scaling_Classes:triangle}
Every class containing a triangle gives a factor $X_i$ with a triangular two-face.
\end{lem}
\begin{proof}
The vertices of $X_i$ are antipodal, by using the layer through zero in Lemma~\ref{Scaling_Classes:product}. The same holds in each of its two-faces. A convex antipodal polygon has at most four vertices, the planar
case of the theorem of Danzer and Gr\"unbaum \cite{Ant}. The copies of the polygon scaled by $1/2$ toward each vertex have disjoint interiors, by separating the copies for each pair with their extremal functional at midrange. They lie in the polygon, so the bound follows by area. An antipodal quadrilateral is a parallelogram. For a direct check write it cyclically as $0,a,xa+yb,b$ with $x,y>0$ and $x+y>1$. Extremal functionals on $0,a$ and $0,b$ give $x,y\le1$. An affine functional having minimum zero at $a$, maximum one at $xa+yb$, has value there at most $y$ by the sign of $1-x-y$. Hence $y\ge1$, and likewise $x\ge1$.

The dimension of $X_i$ is at least two if class $i$ has a triangle, since its three vertices vary only in the $i$-coordinate and each is extreme. Suppose all two-faces of $X_i$ are parallelograms. We give the elementary argument that any two nonparallel edge directions of $X_i$ occur together in one such face.

For a fixed edge direction $t$ take the hyperplane in $W_i^*$ of functionals vanishing on $t$. Every functional in this hyperplane exposes a face containing a $t$-edge. Indeed the normal cones of $t$-edges have full dimension in this hyperplane. Each of their codimension-one faces there corresponds to a two-face containing the given edge. That two-face is a parallelogram, and its opposite $t$-edge gives the adjacent cone. The interiors of the two cones are disjoint, and they lie on opposite sides of the common facet. A generic polygonal path starting in one cone can therefore never exit their union. Such paths avoid all faces of codimension at least two and meet the facets transversely. Closedness proves the assertion everywhere. For independent directions $t,u$ use a generic functional in the intersection of the two hyperplanes. It exposes a face of dimension at most two, since the cones of faces of larger dimension have smaller dimension than this intersection. Thus it exposes the required parallelogram. In dimension two the whole polygon suffices.

Along the sequence of adjacent normal cones just described all parallel oriented edges have identical projected displacements and identical $f$-increments, by the lifted squares. Write $v_t$ for this projected displacement and $q_t$ for this increment in a chosen orientation. For two distinct unoriented directions $t,u$ their shared square gives $q_t(v_u)=0$, since the two translated $t$-facets through $J$ have the same supporting plane. Also $q_t(v_t)>0$. Thus the $v_t$ are independent. They span $W_i$ and the $q_t$ span $U_i$ by walking on the lifted edge graph of $X_i$ through zero, using \eqref{Scaling_Classes:sum}. Consequently $S$ is injective on $U_i$, and $Q_i$ is linearly isomorphic to $X_i$.

Every triangle of $Q$ from class $i$ lies in a single layer with all other coordinates fixed. This layer is a translate of $Q_i$ by \eqref{Scaling_Classes:sum} and is a face of $Q$ by Lemma~\ref{Scaling_Classes:product}. Hence $Q_i$ has a triangular face, contrary to the conclusion just obtained. This proves Lemma~\ref{Scaling_Classes:triangle}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Scaling_Classes:main}]
For an interval class $i$, all its displacement vectors agree up to sign. Then $X_i$ is a segment and $Q_i$ has just two vertices. Both the normal and the actual site spans of that factor project injectively to $W_i$ under the respective maps. The conclusion of \S\ref{Scaling_Classes:ss3} gives the direct product and the paired sites.

For two classes containing triangles choose triangular faces of their projected factors by Lemma~\ref{Scaling_Classes:triangle}. Their product with fixed vertices in all other factors lifts to a face with exactly nine vertices. The two triangle lifts are two-dimensional since each has three vertices and projects onto a triangle. Their spans of differences project injectively to the two independent projected factor spaces. By \eqref{Scaling_Classes:sum} the nine sites form the direct product of the two triangles, and the same is true of the corresponding $f$-values. This proves the required product with its incidences.

Finally suppose $k\le6$. Any $W_i$ of dimension two necessarily comes from a triangle factor. Indeed it cannot be an interval class, and its only two-face must be triangular by Lemma~\ref{Scaling_Classes:triangle}. The lift is a triangle in the normal and actual site descriptions. Its two spans project injectively and give a direct factor. The same is already true for every interval. Since $\sum_i\dim W_i\le k$, this separates every factor except possibly one, unless there are precisely two factors of projected dimensions three each. In this case $S$ has rank six and is invertible, so both normal factors are direct and three-dimensional. Each is an actual dual three-cell. Such cells have affine dimension three in the site description by the three-dimensional classification \cite[Theorem~2.7]{G}. Consequently the two site spans project injectively to their respective $W_i$ as well.
\end{proof}

\begin{cor}\label{Scaling_Classes:num5}\label{Scaling_Classes:five}
Suppose there are no cubical dual three-cells and $D$ is a dual five-cell with a local scaling. If its rescaling classes are nontrivial in number, it has an interval factor or is the product of a triangle and a tetrahedron or of a triangle and an octahedron.
\end{cor}
\begin{proof}
If there is no interval, each class has projected dimension at least two. With at least two classes and $k=5$ one is a triangle and the remaining factor is an actual dual three-cell. It has no square, for otherwise its product with an edge of the triangle would be a cube. The classification gives a tetrahedron or an octahedron.
\end{proof}

\noindent The map $S$ and the projected products were constructed from a scaling on the entire given dual cell. The argument provides restrictions on the ambiguity of such a scaling. Existence on each of several smaller subcells separately does not supply the required input.
\par\endgroup

\section{Separating sites in a link}\label{sec:Contact_Separation}
\begingroup
\newcommand{\A}{\mathcal A}
\noindent We give a restriction on configurations of dual cells, using the actual translation tiling. In dimension six this rules out four triangular prisms arranged over the boundary of a tetrahedron at an edge, with their rectangular sides glued together and without a common dual four-cell of the appropriate kind. All homology groups below can be taken with rational coefficients.

\subsection{Deleting centers}\label{Contact_Separation:ss1}
Center the parallelohedron $P$ at zero and use the canonical face-to-face tiling by its lattice $\Lambda$ \cite[\S2]{G}. For a face $J$ of codimension $k$, write $D=\D(J)$ for the finite set of centers of tiles containing $J$, with adjacency by shared facets. This is the graph of a topological dual $k$-cell. Our arguments do not assume that its center set has affine dimension $k$.

For distinct $a,b\in D$ let $C(a,b)=(P+a)\cap(P+b)$. It is a face containing $J$. Reflection in $(a+b)/2$ interchanges the two tiles and is a symmetry of the entire tiling. Thus $C(a,b)$ has that point as its center, and $D_{ab}=\D(C(a,b))$ is centrally symmetric with the same center. If $x,y$ are any two opposite centers in $D_{ab}$, then $C(x,y)=C(a,b)$. Indeed the two faces have the same relative interior point, their common center. For $b=a$ we set $D_{aa}=\{a\}$.

\begin{lem}\label{Contact_Separation:num1}\label{Contact_Separation:delete}
Let $S\subseteq D$ have the property that $D_{ab}\subseteq S$ for every $a,b\in S$. Then the graph on $D\setminus S$ is connected when nonempty.
\end{lem}
\begin{proof}
Otherwise choose $x,y$ from distinct components with the codimension of $C(x,y)$ as small as possible. It is at least two. The dual $D_{xy}$ has at least one more vertex, since an intersection of just two incident tiles at a relative interior point is a facet. Every third vertex $z$ lies in $S$. In fact both $C(x,z)$ and $C(y,z)$ contain $C(x,y)$ strictly, since their respective centers differ from $(x+y)/2$. If $z$ survived, one of these two pairs would contradict minimality. Reflection takes $z$ to a distinct third vertex $z'$ because no tile center is on the boundary of that tile. Now $D_{zz'}=D_{xy}$ contains $x$, contrary to the hypothesis on $S$.
\end{proof}

\subsection{A transverse section}\label{Contact_Separation:ss2}
Let $k\ge r+3$, with $r\ge0$. Suppose we have selected, among the dual subcells of $D$, a family of translates of a fixed cubical dual $r$-cell. For $r=0$ these are individual centers. Denote the corresponding primal faces by $B_1,\ldots,B_m$. They are translates of one another, of codimension $r$, and all contain $J$. Their affine hull is a common space $H$. Take the union $S$ of their incident center sets.

Inside $H$, at a point $x$ of $\relint J$, take a small sphere $\Sigma$ centered at $x$ in a complement of $\lin(J-J)$ in the direction space of $H$, translated through $x$. Its dimension is $k-r-1$. Write $K_i=B_i\cap\Sigma$ and $K=\bigcup K_i$. The \emph{nerve} $N$ of this family has vertices $1,\dots,m$, with a simplex on a subfamily precisely when its $K_i$ have nonempty intersection. Equivalently the corresponding $B_i$ intersect in a face strictly containing $J$. The individual $K_i$ and their nonempty intersections are contractible. They are links in pointed polyhedral cones, lying in open hemispheres. We can choose one finite triangulation adapted to them. Thus the nerve theorem for finite subcomplexes gives $H_*(N)\cong H_*(K)$.

\begin{thm}\label{Contact_Separation:num2}\label{Contact_Separation:section}
Under the hypotheses of Lemma~\ref{Contact_Separation:delete} on this $S$, the complement $\Sigma\setminus K$ is connected or empty. Consequently
\[
                         H_{k-r-2}(N)=0.
\]
\end{thm}
\begin{proof}
Use the parallel edge vectors $u_1,\ldots,u_r$ of one selected cube, oriented from one of its vertices. Their subset sums give the cube vertices relative to that vertex, by the parallelogram rule for the square subcells. Their facet covectors vanish on the direction space of $H$ and on the other edge vectors. The latter follows by evaluating on the two translated parallel facets through the same $B_i$. Each covector is nonzero on its own edge vector. Therefore the $u_j$ span a complement $E$ of the direction space of $H$. Write $\pi$ for projection onto $H$ along $E$.

For each $i$ the union of its selected tiles contains
\[
                   B_i+\sum_{j=1}^r[-1,1]u_j.
\]
In fact the tile at each cube vertex contains $B_i$ and the translates obtained by subtracting from $B_i$ the differences of other cube vertices from that vertex. Convexity supplies the full one-sided unit box in the corresponding orthant. This assertion includes $r=0$. It follows that near $x$ the projection of an interior point of any unselected tile lies outside $\bigcup B_i$. Otherwise the point itself would belong to a selected tile, impossible for an interior point of another tile.

The intersections of small neighborhoods of $x$ with the local faces are cones cut off by those neighborhoods, by finiteness of the defining inequalities and local finiteness of the tiling. We can consequently project along $E$, then along $\lin(J-J)$ onto the transverse space, and radially to $\Sigma$. For a nearby interior point in an unselected tile this gives a well-defined point of $\Sigma\setminus K$. The result stays in one component as we move within the interior of that tile near $x$, by convexity and continuity. For adjacent unselected tiles containing $J$, choose a point near $x$ in the relative interior of their common facet. It does not belong to a selected tile, so the same projection avoids $K$ there. Crossing that facet identifies the components associated with the two tiles.

Finally each point of $\Sigma\setminus K$ is reached in this component argument. Points of $H$ in a selected tile are in the corresponding $B_i$, since $H$ is its face's affine hull. Move toward $x$ along the radius, staying outside the union, and take nearby tile interior points. These belong to unselected tiles incident to $J$ if we work sufficiently close to $x$. Their projected directions approach the given point in the open complement and therefore belong to its component. Now apply Lemma~\ref{Contact_Separation:delete}. The homology conclusion follows by Alexander duality in $\Sigma$ and the nerve isomorphism, or directly if $K=\Sigma$.
\end{proof}

\subsection{Consequences at an edge}\label{Contact_Separation:ss3}
\begin{cor}\label{Contact_Separation:num3}\label{Contact_Separation:tet}
Suppose $k=5$ and four distinct translated dual edges $\{a_i,a_i+w\}$ in $D$ have the following property. Every three are the parallel edges of a triangular-prism dual $3$-cell in $D$. Then all four belong to a single dual $4$-cell in $D$.
\end{cor}
\begin{proof}
The eight vertices satisfy the condition of Lemma~\ref{Contact_Separation:delete}. Each pair of the four edges lies in a parallelogram dual $2$-cell. Thus the contact of any two of the eight centers has all its incident centers among these eight. Take $r=1$ in Theorem~\ref{Contact_Separation:section}. Each triple of the four corresponding facets has intersection strictly larger than $J$, since it contains the primal face dual to the indicated prism. If the four together intersected just in $J$, the nerve would be the boundary of a tetrahedron, with $H_2\ne0$. So their intersection is a face strictly containing $J$. Its dual contains the eight vertices and hence the four prisms, by reversed inclusion of the incident faces. It has dimension at most four and at least four since it strictly contains a dual $3$-cell.
\end{proof}
In particular, if every dual $4$-cell containing a prism is a pyramid over a prism, this configuration is impossible. A pyramid over a triangular prism contains only one prismatic facet.

\begin{lem}\label{Contact_Separation:num4}\label{Contact_Separation:sixteen}
For a nonfree edge direction in a $d$-dimensional parallelohedron the set $D$ at that edge injects by parity projection into a binary space of dimension $d-2$. In dimension six there are at most sixteen incident tiles.
\end{lem}
\begin{proof}
The six-belt criterion in its dual form \cite[Lemma~2.14]{G} furnishes a triangular dual $2$-cell whose three facet normals are all nonzero on the given direction. Its three edge parities in $\Lambda/2\Lambda$ are the three nonzero elements of a binary plane $L$. Here we use that distinct incident centers have distinct parities, since a lattice midpoint of two distinct incident centers is impossible. It would lie on their tile intersection and be the interior point of the tile centered there.

If two centers in $D$ differed by one of these three parities, their midpoint and the corresponding facet center would differ by a lattice vector. Their contact faces would be translates because the midpoints are relative interior points. The contact through the given edge would then be a facet with normal nonzero on the edge direction. This contradiction proves injectivity after quotient by $L$.
\end{proof}

The sixteen-point bound here is the direct contrapositive use of the established parity and free-direction criteria. Corollary~\ref{Contact_Separation:tet} uses a further separation argument. It removes one possible arrangement of prismatic cells. It does not force all of the local canonical scales to agree.
\par\endgroup

\section{A potential on a section parallel to a facet}\label{sec:Prism_Periods}
\begingroup

\noindent This section rules out a type of obstruction to matching the scales imposed on a triangular prism by different incident dual $4$-cells. The argument applies in arbitrary ambient dimension to a primal face of codimension five. It uses the local three-sphere in an actual section of the tiling, without a geometric model of the dual $5$-cell.

\subsection{A statement on sections}\label{Prism_Periods:ss1}
Use the canonical face-to-face lattice tiling of a centered parallelohedron $P$, and denote its center lattice by $\Lambda$. As in \cite[\S\S2--3]{G}, let $\D(J)$ denote the tiles, identified with their centers, incident to a face $J$. Their adjacency and higher incidences are those of the topological dual cell.

Fix $J$ of codimension five. Choose a facet vector $w$ with an edge of this direction in $\D(J)$, translated to $\{0,w\}$. Normalize its outward covector $\eta$ by $\eta(w)=1$, and let $H=\{\eta=1/2\}$. All centers of $\D(J)$ have height $\eta$ in $[0,1]$. Those of heights $0,1$ occur in pairs $r,r+w$, since the top facet of one tile is the bottom facet of the other. We call these \emph{paired} sites. The others, of heights strictly between zero and one, are called \emph{intermediate}.

The tiling in $H$ has a single cell for each such pair and a cell for each intermediate center. We consider only the local tiling at $J$. Intersecting with $H$ gives full-dimensional cells there, and a face of one remains a face on restriction. An intermediate cell contains points of the corresponding tile interior. Two paired facets coinciding on a relatively open set coincide completely and are from the same pair. A relative interior point of a paired facet lies in exactly two tiles. Thus the indicated cells tile face-to-face. In a transverse four-space inside $H$ at a point of $\relint J$, the cones of these cells give a subdivision $\Sigma$ of a small three-sphere. Intersections are common faces. We refer to a three-cell of $\Sigma$ by its corresponding pair or intermediate site.

\begin{lem}\label{Prism_Periods:num1}\label{Prism_Periods:pot}
Let $h$ be any real function on the vertices of $\Sigma$ constant on the vertices of each intermediate three-cell. Then all these intermediate constants coincide, with just the following possible exception. The face $J$ is the intersection of opposite tiles $P+p,P+q$ and $p,q$ are the only two intermediate sites. In the exceptional case the constants also coincide if the differences of $h$ on directed edges are invariant under the central inversion in the center of $J$.
\end{lem}
\begin{proof}
Let $B$ be the union of the paired three-cells of $\Sigma$. Each intermediate cell has one constant, and two that meet have equal constants since a nonempty common face has a vertex. This gives a locally constant function on the union of the closed intermediate cells, in particular on the closure of $\Sigma\setminus B$.

Let $F=(P+r)\cap(P+r+w)$ be a paired facet in $H$, with $\eta(r)=0$. Since $F-w\subseteq P+r$ and $F+w\subseteq P+r+w$, convexity gives
\[
 F+[-1,0]w\subseteq P+r,\qquad F+[0,1]w\subseteq P+r+w.
\]
Together the two tiles therefore contain $F+[-1,1]w$. Consequently, near $x\in\relint J$, projection along $w$ of a tile interior point of an intermediate tile cannot lie in a paired facet. Project further along $\lin(J-J)$ and radially onto the sphere. These operations produce a well-defined direction outside $B$. This uses the local product with $\lin(J-J)$ of the cones at $x$, valid by the finite linear inequalities through $x$. The projected direction has the constant of the intermediate site, by continuity and connectedness of the nearby tile interior, which also meets $H$. It follows by taking limits that two intermediate tiles having a common point near $x$ with nonzero projected transverse direction have equal constants.

Suppose $p,q$ have different constants, chosen among such pairs to minimize the codimension of $C=(P+p)\cap(P+q)$. All of $C$ projects to the affine span of $J$ in $H$, by the preceding argument along segments from $x$. Moreover every center of $\D(C)$ other than $p,q$ must be paired. Indeed a third intermediate site $a$ would have a different constant from at least one of them. Its contact with either contains $C$ strictly. Equality is impossible since the center of a contact between two tiles is the midpoint of their centers and those midpoints differ.

If $C$ strictly contains $J$, choose $y\in\relint C$ sufficiently close to $x$. Its projection $z$ along $w$ lies in $J$, since it lies in the affine span of $J$ and $x\in\relint J$. Write $y=z+tw$. We have $t\ne0$ because $J$ is a proper face of $C$. If $t>0$, the second inclusion above puts $y$ in the height-one tile of every pair, since every paired facet contains $J$ and we may take $t<1$. Each such tile contains $C$ by the face-to-face property. No height-zero tile contains $y$, since $\eta(y)>1/2$. If $t<0$, the first inclusion gives the same conclusion with zero and one interchanged. But reflection in $(p+q)/2$ permutes $\D(C)$ and interchanges $p,q$. The remaining centers cannot all have height one, or all have height zero, since $0<\eta(p)+\eta(q)<2$. This contradiction gives $C=J$.

We are now in the stated exceptional case. The reflection interchanges the two intermediate sites and acts on the link by the antipodal map, taking $x$ to be the center of $J$. If directed differences are preserved, $h$ changes by a constant on the connected link graph. Applying the involution twice shows the constant is zero. The two intermediate values therefore agree.
\end{proof}

\subsection{Application to a family of prisms}\label{Prism_Periods:ss2}
A prism of direction $w$ has the six centers
$\{r,s,t\}+\{0,w\}$, with $r,s,t$ at height zero. This uses the true translated triangular bases of a dual prism. All three lateral parallelograms are dual $2$-cells. In $\Sigma$ such a prism corresponds to an edge of the intersection of three paired cells. Its two endpoints correspond to the two dual $4$-cells containing that prism inside $\D(J)$. To see the incidence correspondence, every tiling face contained in a paired facet is already in $H$. Its codimension drops by one on restriction to $H$ and passing to the link of $J$ retains the codimension. Conversely, on a paired facet the section uses its actual faces, since intersection with any other tile is already in $H$.

Suppose both dual $4$-cells at each prism under consideration are pyramids over it. The extra center at each end is intermediate. If it had height zero or one, its partner would be incident to the same face, contradicting the seven-vertex description. A local scaling in such a pyramid fixes the ratio of the scale on $w$ to the scale on a chosen horizontal edge. Here the scales are the positive multipliers of unit facet normals making the oriented sums vanish on all triangular dual faces, with opposite square sides scaled equally. Existence is given in Theorem~\ref{Product_Cells:num2}. Uniqueness up to a common multiple follows by propagation from one apex edge along triangular faces to every base edge and apex edge.

Define $b$ on the oriented link edge of the prism to be the logarithm of the ratio of horizontal scale to $w$ scale at the terminal endpoint minus the corresponding logarithm at the initial endpoint. The same horizontal edge is used at both ends. The result does not depend on which one, since the base triangle already specifies the ratios among all horizontal scales. Inversion, when it preserves $\D(J)$, preserves these increments on corresponding directed edges.

\begin{thm}\label{Prism_Periods:num2}\label{Prism_Periods:van}
Suppose each prism with direction $w$ in $\D(J)$ has two pyramids over it as its incident dual $4$-cells there. Assume that for each lateral square with a $w$-edge, the sum of the directed increments $b$ from these prisms, taken in cyclic order around the square, is zero. Then all the increments $b$ are zero separately.
\end{thm}
\begin{proof}
Extend $b$ by zero to the other edges of $\Sigma$. Its sum on the boundary of any two-cell is zero. Indeed any two-cell with an edge of a prism of direction $w$ is between two of its three paired cells, hence corresponds to a lateral square, and the boundary sum is the assumed sum. All other two-cells contribute zero automatically. As $H^1(S^3;\R)=0$, $b$ is the difference of a potential $h$.

No intermediate three-cell of the link contains a prism edge of this kind, since all six sites at its relative interior are paired. Hence $h$ is constant at the vertices of each intermediate cell, by connectedness of its graph. Lemma~\ref{Prism_Periods:pot} shows that all the constants agree, including in the exceptional case by inversion invariance of $b$. Both endpoints of every prism edge belong to intermediate cells, by the observation about the extra centers. The difference is therefore zero.
\end{proof}

\subsection{The remaining condition}\label{Prism_Periods:ss3}
Around a parallelogram of directions $w,u$ one can compare the logarithmic ratio of the $u$ scale to the $w$ scale prescribed in the successive incident dual $4$-cells. Where these ratios are defined, their successive differences telescope on a full circuit. For instance, suppose each such $4$-cell has a local scaling fixing this ratio, and there are no dual cubes. At a shared pyramid over the parallelogram the ratio does not change, because its own triangular faces determine the ratio uniquely.

If all the nonzero changes around the parallelogram are through prisms of direction $w$, the sum condition in Theorem~\ref{Prism_Periods:van} holds there. In general changes can also come from prisms of direction $u$. The sum condition separates these two contributions and does not follow from telescoping alone. In particular, subject to the stated local scaling and pyramid hypotheses throughout, any obstruction must involve a parallelogram at which both directions contribute nonzero changes. A configuration in which a direction occurs geometrically but contributes only zero changes does not suffice for this obstruction.
\par\endgroup

\section{Comparing prism directions at an edge}\label{sec:Edge_Stars_Revised}
\begingroup
\newcommand{\V}{V_{\mathrm{old}}}
\newcommand{\supp}{\operatorname{supp}}
\noindent This section proves a local compatibility theorem in dimension six. It uses the two endpoints of a primal edge to restrict configurations at an interior point. The proof below uses an elementary incidence argument on the parities of the sites. No enumeration of possible prism families is required.

\subsection{Statement}\label{Edge_Stars_Revised:ss1}
Center a parallelohedron at zero and use its canonical lattice tiling. Put $D=\D(e)$ for the dual $5$-cell of a primal edge $e$ in dimension six. Use actual tiling incidences and identify tiles with their centers. We make no assumption on the affine dimension of $D$. A \emph{square} means a parallelogram dual $2$-cell. A \emph{prism} is a triangular-prism dual $3$-cell, with axis its direction of translation between the triangular bases. Assume there are no cubical dual $3$-cells in $D$.

The label of a dual edge is its unoriented facet vector. For a triangle, the outward unit normals directed around it admit a unique positive dependence up to a scalar. A logarithmic scaling assigns the logarithms of the positive coefficients, up to a constant. In a cell we require such a scaling on every triangle and equality of the scales at opposite sides of each square. In comparing restrictions to a common subcell we disregard a common additive constant.

\begin{thm}\label{Edge_Stars_Revised:num1}\label{Edge_Stars_Revised:main}
Suppose the direction of $e$ is not free. For all dual $4$-cells in $D$ one can choose local logarithmic scalings whose restrictions agree up to constants on every shared dual $3$-cell. In particular they give a consistent ratio at each square of $D$, and these ratios can be realized simultaneously in each of its prisms.
\end{thm}
These choices may depend on $e$. A dual $4$-cell corresponds to a polygon, so this matters if different edges of the polygon give choices for the same $4$-cell.

A $4$-cell containing a prism has a scaling by Theorem~\ref{Product_Cells:num2}. In the remaining case use Theorem~\ref{Four_Cell_Coherence:main}.

\subsection{Two endpoint tests}\label{Edge_Stars_Revised:ss2}
Write $V\subset\Lambda/2\Lambda$ for the parities of the sites in $D$. All parities at a common face are distinct, since the midpoint of two such centers cannot be a lattice center. A pair with parity sum $c$ has \emph{color} $c$. The contact between sites $r,s$ is the face $C(r,s)=(P+r)\cap(P+s)$. It has center $(r+s)/2$, by inversion. Two pairs of the same color have translated contacts and translated sets of incident sites, because their midpoints differ by a lattice vector and lie in the relative interiors. Thus an edge color fixes a displacement up to sign. A square diagonal color forces the translated square, including its two edge colors. We use addition in the binary space for sets of parities and write $[r]$ for the parity of a site.

\begin{lem}\label{Edge_Stars_Revised:num2}\label{Edge_Stars_Revised:endpoint}
Put $K=(\Lambda/2\Lambda)\setminus(V+V+V)$. Every site at either endpoint of $e$ that is not in $D$ has parity in $K$. Each endpoint has at least one such site. Choose new sites $X,Y$ at the two different endpoints, and put $w=[X]+[Y]$. For any $r,s$ of $D$ with $[r]+[s]=w$, the sites $(X-Y+r+s)/2$ and $(Y-X+r+s)/2$ are new at the first and second endpoints, respectively. If $w=0$ or $w$ is an edge color, then
\[
           V\cap(V+w)\quad\text{has a translate contained in }
                            K\cup(K+w).
\]
\end{lem}
\begin{proof}
The intersection of the tiles containing $e$ is exactly $e$. At either endpoint the intersection of all incident tiles reduces to a point, so new sites are required. If $[X]=[r]+[a]+[b]$ for $r,a,b$ in $D$, the direction space of $C(X,r)$ contains the direction of $e$, by comparison with $C(a,b)$. The case $a=b$ is impossible by distinct parities. In the tile at $r$ every supporting facet defining $C(X,r)$ now contains $e$, since it contains one endpoint and is parallel to $e$. Thus $X$ belongs to $D$, a contradiction.

For the second assertion take sites $r,s$ of $D$ with $[r]+[s]=w$, allowing $r=s$ when $w=0$. Translate $C(X,r)$ onto $C(Y,s)$ by
\[
                            h=(Y+s-X-r)/2.
\]
Then $r+h$ is a \emph{new} site at the second endpoint. Otherwise every defining facet of $C(X,r)$ in the tile at $r$ has two opposite inequalities on the direction of $e$. At the first endpoint the tile contains the direction along the edge toward the second, and at the second the translated tile contains its negative. All these inequalities are therefore equalities on the direction. As above this would put $X$ in $D$. This uses no restriction on $w$. Reversing the roles gives the other new site $s-h$.

When $w$ is an edge color orient every pair $r,s$ to have the same vector $s-r$. When $w=0$ use zero. Then $h$ is fixed, so all chosen first members have parities in $K+[h]$, and all second members in $K+[h]+w$. This proves the inclusion. If there are no such pairs the assertion is vacuous.
\end{proof}

\subsection{The binary family}\label{Edge_Stars_Revised:ss3}
At each prism $R$ order its two incident dual $4$-cells in $D$. There are exactly two by duality inside the primal three-face at its edge. Define $b_R$ to be the terminal minus initial value of
\[
              \text{log scale on a base edge}
                 -\text{log scale on the axis}.
\]
The same base edge is used at both ends. The base triangle fixes the differences among all three base labels, so $b_R$ is independent of this choice. Log scales of corresponding edges agree across the three squares.

At a square $S$, order its two directions and go around the cyclic link of $S$ in the boundary of $D$. Compare the log ratio of the two directions in consecutive $4$-cells. It is unchanged across a pyramid, by the unique scale ratios on its triangles. Across a prism the difference is $\pm b_R$, with sign fixed by the ordered directions and the traversal. Telescoping gives
\[
                       B b=0.
\]
Here $B$ has one row per square, one column per prism and entries $0,\pm1$, with a nonzero entry precisely at incidence. In the binary kernel a set of prisms therefore has \emph{even} incidence at every square. Call such a set pure if all its axes are the same unoriented facet vector.

A product of two triangles occurring as a dual $4$-cell has six prism facets. Each square in its boundary occurs in exactly two of these. Its six prisms thus give an even set. Moreover adding one to all the logarithmic scales on edges of its first factor changes $b$ by a vector of $\ker_\R B$ with integral entries $\pm1$ on those six prisms and zero elsewhere.

\begin{lem}\label{Edge_Stars_Revised:num3}\label{Edge_Stars_Revised:binary}
Every binary kernel vector is a sum of pure even sets and six-prism sets of actual products of two triangles in $D$.
\end{lem}
\begin{proof}
Suppose otherwise. Take a vector outside this span of smallest support $M$. It cannot contain a nonempty pure even subset or more than three of the six prisms of such a product, by toggling that set. At a square the numbers of marked prisms on the two possible axes have equal parity, since their sum is even. Call the square odd when both counts are odd. Some square is odd. Otherwise the prisms of any one axis would give a pure even subset. Choose an odd square and one marked prism on each axis. We refer to prisms in $M$ as marked.

By the free-direction test \cite[Lemma~2.14]{G}, a triangle exists with all three normals nonzero on the direction of $e$. Its three edge colors are the nonzero part of a binary plane $L$. None can occur between two members of $D$ by translation of contacts. Thus $V$ injects into the four-dimensional quotient by $L$.

Choose the two mixed prisms just obtained. Write binary vectors as integers, with binary sum given by exclusive-or. We may normalize their projected sites and axes as
\[
       \{0,1,2\}+\{0,4\},\qquad
       \{0,4,8\}+\{0,1\}.
\]
Indeed after an origin choice the first three directions are independent since six distinct sites do not fit in a binary plane. The two remaining positions of their three-space differ by $4$, whereas the second prism's two new positions differ by $1$. Thus the fourth direction is independent. In the full binary space choose the splitting making $0,1,2,4,8$ have high parts zero. The same holds for the other three sites by their squares.

We prove the following incidence assertion in the next section. There are two marked triangular bases $a,b$ meeting in one site $x$, with nine distinct positions
\[
               G=\{i+j+x:i\in a,\ j\in b\}\subset V,
\]
whose affine binary span has dimension four and contains no other site of $V$. For these two triangles form the six standard boundary prisms of the grid. Either all six occur in $M$, or at least four occur and every pair of distinct sites of $V\setminus G$ has an edge color of $a$ or $b$.

We justify the geometric consequence. All steps along rows and columns are actual edges by their colors. Every little rectangle is an actual parallelogram of sites. Indeed four distinct sites $r,s,t,u$ with zero binary sum and two edge colors satisfy $s-r=\pm(u-t)$ and $t-r=\pm(u-s)$. A negative sign in either equality would give equality of sums across a different pairing, inconsistent with the other equality for distinct sites. Equivalently the only possible relation is $r+u=s+t$. Consequently all three colors of a binary rectangle cannot be edge colors. Thus, after translation, the nine actual sites are a sum of the two actual triangular bases, and no diagonal is a facet edge.

Their six edge labels have normals spanning dimension four. Within either triangle the two independent normals have rank two on its direction plane by the positive definite triangle calculation of \S\ref{Product_Cells:ss2}. Each vanishes on the other plane by evaluating on translated facets through $e$. Write $H$ for the common kernel of the two sets of normals. It has dimension two and contains the direction of $e$.

First suppose every pair outside $G$ has one of the six colors. At an interior point of $e$ move a small amount in either direction on a line in $H$ transverse to $e$. If a tile of the grid covers such a point, all nine do. Indeed one can cross each shared facet in the grid, since its supporting inequality is an equality throughout the displacement. The same argument shows that all exterior tiles cover the point if any one does. All nearby sites belong to $D$ by local finiteness. No individual tile of $D$ can cover both opposite displacements, since $e$ is a face and the line is transverse to it. Thus the nine tiles meet in a face strictly containing $e$.

When all six prisms occur, one can instead use Theorem~\ref{Contact_Separation:num2} with $k=5,r=0$. For clarity, the grid is closed under contacts, since every pair is in an edge or a square of these prisms. The theorem says that the nerve of the nine tile links on the transverse four-sphere at $e$ has zero third homology. If their common intersection in the tiling is just $e$, each proper dual face meets the grid in a proper rectangle, since two opposite corners force their full square. Each such rectangle lies in one of the six prisms. The nerve is exactly the union of the six simplices on the six prism vertex sets. Their nonempty intersections are simplices, with the same intersection pattern as the six facets of the ordinary product $\Delta^2\times\Delta^2$. The nerve theorem gives the homology of a three-sphere, a contradiction.

In either case there is a proper dual face containing the nine sites. It contains each marked grid prism by reversed inclusion, so is a $4$-cell. By Theorem~\ref{Product_Cells:num2} its affine dimension is four. It can have no additional site, since such a site would raise the binary affine rank to five and hence the real affine rank to at least five by reduction in lattice coordinates. It is the product of the two triangles. In fact, at each site its normal inequalities in the transverse four-space are exactly the four incident row and column inequalities. The two independent planes of normals give the product of two three-sector fans. These are the local cones of the tiling, so their dual incidences give precisely the asserted product. This contradicts minimality of $M$ and proves the lemma.
\end{proof}

\subsection{Proof of the incidence assertion}\label{Edge_Stars_Revised:ss4}
We use the odd square and the two marked prisms chosen above. In this section we write low coordinates as ordered pairs $(i,j)$, corresponding to $4i+j$ in the preceding notation. As before, $V$ denotes the actual parities in the six-dimensional space, translated at the chosen corner.
    
At each given edge the number of odd squares containing it is even. Indeed, count incidences of squares containing this edge with the marked prisms in which it is an axial edge. Every such prism contributes twice. In particular each of the four edges of our initial odd square must lie on a second odd square.

Choose one marked prism of each axis at this square. The nonfree direction hypothesis gives an injective projection of $V$ to a binary four-space modulo a two-plane, as in the preceding section. Normalize the projected prisms to $T\times\{0,1\}$ and $\{0,1\}\times T$, with
\[
            F=\F_2^2=\{0,1,2,3\},\qquad 1+2=3,\qquad T=\{0,1,2\}.
\]
For this normalization the first three generators are independent since there are six distinct sites in the first prism. The two unused positions of their three-space differ by the first prism axis, whereas the two added sites of the second prism differ by the other axis. This gives the fourth independent generator. Use their actual lifts to split the full binary space into $U=F\times F$ and a two-plane of high parts. The eight sites of the two prisms have high part zero by the square relations. We call the two coordinates in $U$ the row and column indices. A row has fixed first coordinate. A row prism means a prism whose axis changes only the row in an indicated grid, and a column prism one whose axis changes only the column.

We use the following rules.
\begin{itemize}
\item An edge color makes every site pair of that color an edge. A square diagonal color forces a translated square with the same two edge colors at every pair of that color. In particular both translates by the indicated edge colors of either member of the pair are present.
\item A binary parallelogram whose two side colors are edge colors is an actual parallelogram of sites, by equality up to sign of the corresponding displacements. Neither diagonal can then be a facet edge, since its midpoint is shared by another pair. In particular the three nonzero differences among four positions in an affine binary plane cannot all be edge colors.
\item Initially all six nonzero single-coordinate differences in $U$ are edge colors. The differences $(1,t),(t,1)$ for $t\ne0$ are square diagonal colors with the two separate coordinate directions, by the two prisms.
\item For $K$ the complement of $V+V+V$ in the full binary space, there exist $X,Y\in K$ with the following property. If $w=X+Y$ is zero or an edge color then $V\cap(V+w)$ has a translate in $K\cup(K+w)$. This is Lemma~\ref{Edge_Stars_Revised:endpoint}.
\end{itemize}

\subsubsection{Possible positions}

Put $p=(2,2)$ and define
\[
 R_j=(3,j),\qquad C_i=(i,3),\qquad s=(3,3),\qquad i,j\in T.
\]
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.03cm,y=-.79cm,font=\small]
 \fill[black!9] (-.35,-.35) rectangle (2.35,1.35);
 \fill[black!9] (-.35,-.35) rectangle (1.35,2.35);
 \fill[black!25] (-.35,-.35) rectangle (1.35,1.35);
 \draw[thick] (-.35,-.35) rectangle (2.35,1.35);
 \draw[dashed,thick] (-.28,-.26) rectangle (1.28,2.31);
 \foreach \i in {0,1,2,3}{
    \node at (\i,-.72) {$\i$};
    \node at (-.72,\i) {$\i$};
 }
 \node at (1.5,-1.18) {Column $j$};
 \node[rotate=90] at (-1.28,1.5) {Row $i$};
 \foreach \i in {0,1,2}{
   \node at (\i,3) {$R_{\i}$};
   \node at (3,\i) {$C_{\i}$};
 }
 \foreach \i/\j in {0/0,0/1,0/2,1/0,1/1,1/2,2/0,2/1}
   \fill (\j,\i) circle (2.2pt);
 \node at (2,2) {$p$};
 \node at (3,3) {$s$};
 \draw[thick] (4.08,.3) -- (4.85,.3);
 \node[right] at (4.97,.3) {$\{0,1\}\times T$};
 \draw[dashed,thick] (4.08,1.14) -- (4.85,1.14);
 \node[right] at (4.97,1.14) {$T\times\{0,1\}$};
 \fill[black!25] (4.08,1.8) rectangle (4.85,2.22);
 \node[right] at (4.97,2.01) {Common square};
\end{tikzpicture}
\caption{The sixteen possible parity classes after projection.
The two prisms occupy the eight marked positions. Each other
position can receive at most one site. The diagram records indices
only, without prescribing the geometry of the dual cell.}
\end{figure}

The old sites $\V=V\cap U$ are exactly $T^2\setminus\{p\}$ or $T^2$. In fact $R_0,R_1$ would complete four positions on a row or column with every difference an edge color. Either $R_2$ or $s$, paired with $(2,0)$, forces $R_0$ by the diagonal rule. Use the transposed argument for $C_i$.

For each nonzero high part $h$ write $W_h$ for the low positions occupied in that coset. By injectivity these sets are disjoint, and avoid $\V$. The possible nonempty sets are as follows.
\begin{enumerate}
\item A subset of a single row or column of index $3$, of size at most three.
\item A subset of $\{R_0,R_1,C_0,C_1,s\}$ containing at least one $R_j$ and at least one $C_i$.
\item A singleton $p$, a pair $\{p,R_2\}$ or $\{p,C_2\}$, or the whole square $\{p,R_2,C_2,s\}$.
\end{enumerate}
Indeed a pair $R_2,C_i$ with $i=0,1$ forces $(i,2)$ in that same coset, impossible. The same argument excludes $C_2,R_j$ with $j=0,1$. Either $R_2,C_2$ or $p,s$ forces the whole indicated square. Pairing $p$ with $R_j$ or $C_i$ of index zero or one also forces an occupied old position in the new coset. Four positions in a single row or column violate the edge color rule.

The set $\V+\V$ fills $U$. Each desired pair of coordinate differences can be realized by two old positions, since for two nonzero differences the two possible opposite pairings of the corresponding rectangle cannot both use $p$. Hence any occupied coset of $U$ lies in $V+V+V$. Since $K$ is nonempty, at most two nonzero cosets are occupied.

\subsubsection{The case of two exterior cosets}

Suppose both $W_h,W_{h'}$ are nonempty, with $h\ne h'$. Then $K$ lies in the single remaining coset. Its low positions lie in
\[
           \bigcap_{z\in W_h+W_{h'}} (\Omega+z),
                \qquad \Omega=U\setminus\V.
\]
Thus a pair of difference $u$ in either exterior set confines $K$ to a translate of $\Omega\cap(\Omega+u)$.

For $u=(a,0)$ with $a=2,3$, this intersection is the single column of index $3$. The same holds for $a=1$ if $p$ is old. The endpoint difference $w=X+Y$ must be zero or a single-coordinate edge color in that column direction. The endpoint lemma now fails, since $K\cup(K+w)$ lies in one column but $\V\cap(\V+w)$ meets both columns of indices $0,1$. The same exclusion holds in the other direction.

For $u=(3+i,3+j)$ with $i,j=0,1$, the intersection consists of $R_j,C_i$ alone. If this difference occurs, the other exterior set must be a singleton. In fact a second difference $v$ there would require a nonempty intersection of this two-point set with its translate by $v$, hence $v=u$, which would reuse the same two low positions. The first exterior set also has just those two points. A further $R$ or $C$ would give another difference of this type, confining $K$ to two translated two-point sets of different differences. Their intersection has at most one element, impossible by Lemma~\ref{Edge_Stars_Revised:endpoint} with $w=0$. Adding $s$ would give an excluded single-coordinate difference.

It follows that either one exterior set is the pair $R_j,C_i$ and the other is a singleton, or all differences internal to an exterior set are among $(1,0),(0,1),(1,1)$, with even these unavailable if $p$ is old. This conclusion uses the list in the preceding section.

\paragraph{Two observations about axes.}
A prism axis needs three disjoint pairs of its color. An axis with nonzero high part joins two fixed occupied cosets, since at most three of the four cosets are occupied. Thus each of the two cosets must have at least three sites. Moreover the four-site square in case 3 of the list cannot supply these three sites. Any three of its sites include a diagonal pair of color $(1,1)$. In such a prism the pair would have to be a base edge or a square diagonal with the high axis, both impossible by the fixed diagonal rule.

Consequently in the two-exterior-coset case every prism axis lies in $U$. The same is true with a single exterior set of case 3. If $p$ is absent, the only possible axes are then $(1,0),(0,1)$ in these cases. Indeed the other four single-coordinate colors have only two old pairs, each difference $(3+i,3+j)$ has only one old pair and at most one exterior pair, and the remaining colors are fixed diagonals. A second odd square through an initial edge is impossible with just the two initial axes, which determine the whole square from a single edge.

If $p$ is old and there are two exterior sets, no single-coordinate pair is added. Every prism must then be a standard slab of $T^2$ between two rows or two columns. Indeed each single-coordinate color has exactly three pairs, and a reversal of one pair against another would turn an edge color into a diagonal. Other colors cannot be edges by the full old grid. Starting with the two marked slabs, parity at each square forces all six slabs, giving the conclusion. This reasoning also handles the case of no exterior sets when $p$ is old. With no exterior set and $p$ absent the preceding two-axis argument applies.

\subsubsection{A crossed exterior set}

It remains to handle a single exterior set $W_h$. Suppose first it is of case 2. Put
\[
              I=\{i:C_i\in W_h\},\qquad J=\{j:R_j\in W_h\}.
\]
Transpose if needed to have $1\le |I|\le |J|\le2$. In this section a position denoted $C_i,R_j$ or $s$ carries high part $h$. All other displayed site positions are old unless specified. We write $\bar j=1+j$ for $j=0,1$.

Consider the initial edge $E_j=\{(0,j),(1,j)\}$ for $j=0,1$. A second odd square through it must use a further pair of difference $(1,0)$. The only choices are $\{(0,2),(1,2)\}$ and, if $|I|=2$, $\{C_0,C_1\}$. Each choice requires a prism with the other axis at that square.

\paragraph{The old pair.}
Here that other axis is $d=(0,2+j)$, since $(1,2+j)$ is a known diagonal. The third axial pair in its prism must be the old pair $\{(2,j),p\}$, requiring $p$ old, or the exterior pair $\{R_{\bar j},s\}$. If $k=\bar j$ belongs to $J$, the old choice fails. In the old prism all three pairs have the same orientation since all old row differences are edge colors. The resulting square diagonal color $(3+i,3+k)$ for any $i\in I$ occurs on $C_i,R_k$, forcing the absent exterior position $(i,k)$.

For the exterior choice let $(3,t)$ be its member in the same triangular base as $E_j$, with $t=3$ or $k$. Both members of $E_j$ must lie in one base since their difference is an edge color. The two new square diagonals have high part $h$ and low positions
\[
                       (3+x,2+t),\qquad x=0,1.
\]
If $t=k$, add the diagonal with $x=1+i$ to $C_i$ for any $i\in I$. The result is the old site $(2,j)$, so $C_i+d$ must occur, impossible. If $t=3$ and $p$ is old the same test gives $p$ instead, again impossible. If $t=3$ and $|J|=2$, apply the displayed diagonal to $R_j$ to obtain the old site $(x,k)$. This would force $R_j+d=R_2$ in the exterior set, impossible.

Thus with $p$ old or $|J|=2$ choose any $j$ with $\bar j\in J$ to exclude both choices of the third axial pair. In the remaining case $p$ is missing and $|J|=1$. Choose $j\in J$ so that neither third pair is even available.

\paragraph{The exterior pair.}
This alternative requires $|I|=|J|=2$. The other axis $w$ has high part $h$ and low position $(l,3+j)$ for $l=0,1$. For $l=0$ there is no third pair. For $l=1$ the only possible third old site is $(2,j)$ paired with $s$, or $p$ paired with $R_{\bar j}$. In the first case the three old sites must form a base, so $w+(2,0)$ is a square diagonal color. It occurs on $R_{\bar j}$ and $(0,2)$, forcing the absent exterior position $(0,2)+w$. In the second case $p$ and $(0,j)$ cannot form an edge, since their diagonal has a second opposite pair in the full old grid. They must then form a square diagonal in the prism. The second opposite pair $(0,2),(2,j)$ again forces $(0,2)+w$.

This excludes both ways to place a second odd square through the chosen $E_j$, a contradiction.

\subsubsection{One exterior row}

By transposition it remains to consider a nonempty exterior set in row $3$ only. Its size is at most three.

\paragraph{A missing old corner.}
Suppose $p$ is absent. The two initial edges $\{(i,0),(i,1)\}$, $i=0,1$, must each lie on a second odd square. Using row $2$ for the opposite edge would need an axis $(2+i,0)$, which has only two pairs. The crossed choice $(2+i,1)$ is already a known diagonal. Thus for each $i$ the opposite edge is exterior, and the second axis has nonzero high part. Such a prism needs all three exterior sites, paired with the three sites of old row $i$. These three old sites are a base since all their differences are edge colors.

Write the exterior positions as $(3,\delta+T)$, with the unique $\delta\in F$ obtained by translating the missing index of $T$ to the missing index of the exterior row. Both new prisms must match the rows with this same shift. Reindex that exterior row by $T$ via this shift. We have three marked row prisms on rows $0,1$ and the exterior row, one per pair. On each column pair $\{j,2\}$, $j=0,1$, parity at the square in rows $0,1$ forces the corresponding column prism. Indeed the row prism is unique there and the column axis has just three pairs, with orientation fixed by the row edge colors. Thus at least five of the six prisms on these three rows are marked. The only exterior sites relative to this new grid are the two old sites of row $2$, with a column step between them.

\paragraph{All old corners and at most two new sites.}
Suppose $p$ is present and there are at most two exterior sites. No axis can have nonzero high part. Each row prism is the unique standard slab over a pair of old rows, and each column prism over columns other than the possibly affected column pair is unique as well. Here the affected pair, if any, is determined by the difference of the two exterior sites.  At least two column pairs are unaffected. The initial row prism forces the slabs for both unaffected column pairs by parity at their squares. In turn either such slab forces all three row prisms. The old grid has at least five marked prisms, and the only possible exterior pair has a column color.

\paragraph{Four complete rows.}
Now suppose $p$ is present and the exterior row has three sites. As above reindex it by $T$ using the shift $\delta$. The sites have parities
\[
                     u_i+v_j,\qquad i\in L=\{0,1,2,*\},\quad j\in T,
\]
where $u_i=(i,0)$ for $i\in T$, $u_*=(3,\delta)+h$, and $v_j=(0,j)$. The four row origins are affinely independent in a subspace complementary to the column plane in their joint span. A difference changing both indices occurs only twice, so cannot be an axis. A row axis has three pairs and gives the unique slab over two rows. A column axis has four pairs and uses some three rows. The orientations of the three pairs must agree. Otherwise $u_i+u_k$ for two of those rows would be a diagonal color with the specified column step. Its occurrence in the third column would require a fourth column position in each row, impossible.

Let $\Gamma$ be the nonempty graph on $L$ whose edges are the marked row prisms. For each column pair, the marked triples of rows for its column prisms have binary boundary $\Gamma$, by even incidence at each square. Therefore $\Gamma$ is a triangle or a four-cycle. In the triangle case the triples at each column pair consist of that single triangle or the other three triples, since the only nonempty binary two-cycle on four vertices consists of all four triangles. If any column pair selects the triangle of $\Gamma$, its three rows supply three marked row prisms and a marked column prism. Otherwise any other triple has three marked column prisms and one marked row prism. In the four-cycle case each column pair selects two triples. Some triple is selected at least twice, and contains two edges of $\Gamma$. Again its three rows supply at least four marked prisms. In each case all other sites form a single row.

\paragraph{The witness.}
Every grid used above has at least one marked prism of each type, hence a marked row triangle and a marked column triangle meeting at a single site. The displayed sum rule for their nine positions follows from the row and column coordinates. The span of each chosen triple of row origins has binary affine dimension two independent of the column plane, and excludes any fourth row origin. This also holds in the missing-corner case by the nonzero high part of the new row origin. For the original grid any exterior positions already lie in other cosets. Thus the affine-span and exterior-color requirements both hold. This proves the incidence assertion. \hfill$\square$

\subsection{Real discrepancies}\label{Edge_Stars_Revised:real}\label{Edge_Stars_Revised:ss5}
To finish Theorem~\ref{Edge_Stars_Revised:main}, first lift every pure binary vector to an integral vector of $\ker B$. Fix its axis $w$ and take the section of \S\ref{Prism_Periods:ss1} at a $w$-facet. In detail, normalize the corresponding covector by $\eta(w)=1$, and translate one pair to $0,w$. The sites have heights in $[0,1]$, and the extreme sites occur in pairs $r,r+w$. The other sites are intermediate. The link at $e$ in the plane $\eta=1/2$ is a three-sphere $\Sigma$ tiled by the paired facets and the sections of the intermediate tiles. Prisms of axis $w$ are edges of this subdivision. At such an edge the three incident two-cells correspond to the three lateral squares, since the paired facets are themselves in the section. Its endpoints are the two $4$-cells of the prism in $D$.

Use the indicator of the pure family on those edges, zero elsewhere. It is closed over $\F_2$ because all square degrees are even. Thus it has a potential on the vertices of $\Sigma$. Lift that potential to the integers with values $0,1$ and take differences along edges, with the orientations used to define $b_R$. The differences still vanish on the unmarked edges. Their sums on the boundaries of the two-cells vanish over the integers. With the other axes set to zero these are exactly the equations $B b=0$, up to reversing a whole row, because for each square one is comparing its other direction to $w$ around the link. This gives the required integral lift.

The binary spanning assertion now also gives real spanning by these lifts and the product changes. Indeed choose lifts of a basis extracted from the binary generating family. An odd minor proves their independence over $\R$, while
\[
             \dim_\R\ker B\le \dim_{\F_2}\ker(B\bmod 2)
\]
by the same minor argument on $B$. Thus all real discrepancies are linear combinations of changes on the products of triangles and real closed contributions supported at one axis.

For a real closed contribution at $w$, extend the increments by zero to the other edges of $\Sigma$ and take a real potential $h$. It is constant at the vertices of each intermediate three-cell since none of its edges is a prism edge of axis $w$. Lemma~\ref{Prism_Periods:num1} shows that all intermediate constants agree, except possibly if $D$ is centrally symmetric with exactly two intermediate sites. In this last case the same conclusion holds for inversion-invariant directed increments.

To ensure the invariance when needed, if $e$ is the contact of an opposite pair of tiles, average the initial $4$-cell log scalings with their images under the inversion in the midpoint of $e$. This preserves the prescribed ratios. The resulting $b$ is invariant for the action on directed increments, including sign reversal when the order of endpoints reverses. Average the spanning decomposition just obtained under the same involution. Product changes remain linear combinations of product changes. Each pure contribution remains supported on its original axis, with invariant directed increments. This deals with every exceptional case of the lemma.

Subtract the common intermediate constant from $h$, or make no subtraction if there are no intermediate sites. Any endpoint of a link edge corresponding to a prism of axis $w$, at which $h$ is nonzero, now corresponds to a $4$-cell with every site paired. Indeed its primal face is contained in a paired facet in the section, so an intermediate site containing it would give an incident intermediate cell. Every site of extreme height in that face has its partner there as well. In this $4$-cell one can change the log scales of all $w$ edges by an arbitrary common amount. No triangle contains such an edge, since its third site would be strictly intermediate by the triangle midpoint calculation \S\ref{Product_Cells:ss2}. Squares retain equality on opposite sides. In particular no prism in this cell can have a $w$ edge in its triangular base.

Apply the change $-h$ to the $w$ scales at the all-paired vertices corresponding to $4$-cells incident to $w$ prisms. This produces exactly the prescribed pure contribution in $b$, since the horizontal-minus-axial ratio changes by $h$. A prism in the same $4$-cell with axis $u\ne w$ has no $w$-edge. Its joining edges have axis $u$, and its triangular bases contain no $w$-edge by the preceding argument. Thus the change leaves the ratios on all such prisms unchanged. All contributions in the decomposition can therefore be removed by subtracting the corresponding changes. On each shared prism the two scalings now agree up to a constant. Agreement on all other $3$-cells is automatic, and going around a square gives just one ratio there. This proves Theorem~\ref{Edge_Stars_Revised:main}. \hfill$\square$
\par\endgroup

\section{Matching scales around one polygon}\label{sec:Triangle_Products}
\begingroup
\newcommand{\supp}{\operatorname{supp}}
\renewcommand{\TT}{\Delta^2\times\Delta^2}
\newcommand{\TI}{\Delta^3\times I}
\newcommand{\OI}{O\times I}
\newcommand{\Hex}{\mathcal H}
\newcommand{\pr}{\operatorname{pr}}
\noindent A polygon dual to a product of two triangles can get a prescribed scale ratio from several different edges. We show that these prescriptions agree in dimension six. The proof combines a cancellation identity on actual squares with a comparison in a moving two-dimensional section. It uses no Euclidean realization of the dual complex.

\subsection{Statement and conventions}\label{Triangle_Products:ss1}
Use the canonical face-to-face lattice tiling by $P+\Lambda$ with $P=-P$ in dimension six. Assume that there is no free direction and no cubical dual $3$-cell. The dual cell $\D(J)$ of a tiling face $J$ records all tiles containing $J$, identified with their centers, with incidences reversed from those of cofaces of $J$. A \emph{square} is a parallelogram dual $2$-cell. A \emph{prism} is a triangular-prism dual $3$-cell. We use the standard list of dual $3$-cells and the free-direction criterion as in \cite[\S2]{G}.

All references to cells are combinatorial or use the given tiling geometry. For example, a transverse link at $J$ is a cell subdivision of a sphere by a complete polyhedral fan. Taking the dual subdivision and coning gives the dual ball $\D(J)$. When two dual cells at a vertex have a common site, their intersection is a common face. Indeed, in the tile of that site take the smallest face containing both primal faces. It is the same in every such tile by the face-to-face property.

A \emph{scaling at a primal edge} $e$ assigns positive scales to the unit facet normals on the dual edges in $\D(e)$. It suffices to assign these to edge occurrences, with no extra identifications of repeated directions. Orient from the first site to the second. Scaled normals sum to zero around triangles and opposite square sides have equal scales. Assume such scalings are available, with no consistency required across different $e$. In particular, it suffices to have local choices on the $4$-cells in $\D(e)$ compatible up to factors on their common $3$-cells, as in Section~\ref{sec:Edge_Stars_Revised}. Indeed in logarithms the differences of those choices are constant on common $3$-cells. They telescope around any $2$-cell by evaluation on one edge there. This is a closed cochain on the dual of the boundary four-sphere, so it is exact. Subtracting constants gives a scaling.

Consider a dual $4$-cell of type $\TT$. Write $\D(F)=G=A+B$ for such a product, dual to a polygon $F$. The site sums follow from the actual parallelograms, by translating a corner to zero. Each scaling at an edge on the boundary of $F$ restricts to a scaling on $G$ with one free multiplier per factor before the rest of the scaling is taken into account. By the \emph{ratio} we mean the quotient of these two multipliers in a fixed order, relative to fixed triangle scalings. A \emph{product edge} is a primal edge whose dual $5$-cell is a triangle times a tetrahedron.
\begin{thm}\label{Triangle_Products:num1}\label{Triangle_Products:main}
The ratios on $G$ prescribed by all boundary edges of $F$ other than product edges agree, for arbitrary choices of the edge scalings. On a product edge the ratio can be adjusted arbitrarily by scaling one factor.
\end{thm}
The last adjustment also affects other polygons. The theorem concerns one polygon at a time.

\subsection{The product coordinates}\label{Triangle_Products:ss2}
We set up two cases together. Use $\D(F)=A+B$ where $A=\{0,a_1,a_2\}$ and $B$ is a triangle or an interval with a vertex at zero. In the interval case $F$ is a primal three-face. Put $M=\lin(F-F)$. The facet normal for each edge of either factor annihilates $M$ and the other factor's directions. In fact the corresponding facet and its translates by the other factor all contain $F$.

For clarity, let $L=\{0,u,w\}$ be a triangular factor. Scale the normals $N_u,N_w$ at $u,w$ so $N_w-N_u$ is the positive scaled normal directed from $u$ to $w$. This determines the scales up to a factor. Evaluating the three bisector equations at a common point gives $N_u(w)=N_w(u)$. Moreover
\[
       0<N_u(w)<\min\{N_u(u),N_w(w)\}.
\]
Indeed $u/2,w/2$ are in the relative interiors of their respective facets of $P$, giving the upper bounds. In the tile at $u$, the point $(u+w)/2$ is strictly inside the inequality for $-u$, giving $N_u(w)>0$. Thus the two-by-two matrix is symmetric positive definite. This also proves that in any triangle the third site lies strictly between the other two levels of the normal of their joining edge.

Write $E_L=\lin L$ for each factor and $H=E_A\oplus E_B$. The calculation and the annihilations give
\[
                  \R^6=H\oplus M.
\]
Choose Euclidean coordinates on each triangular block for the positive form above, and make an interval generator of length one. The blocks are orthogonal in these coordinates. We continue to use covectors for the scaled normals, so changing coordinates does not change any comparison of scale ratios. Write $\Gamma_L$ for the lattice generated by $L$, $h_L$ for the circumcenter of $L$ and $\Hex_L$ for the Voronoi cell of $\Gamma_L$ at zero. For the triangle, $\Hex_L$ is the hexagon cut out by the three pairs of bisectors of $u,w,w-u$. Its vertices are
\[
                 h_L,\ h_L-u,\ h_L-w
                 \quad\text{and their negatives}.
\]
Indeed the strict inequalities above give the cyclic order $h_L,u-h_L,h_L-w,-h_L,h_L-u,w-h_L$. The determinant area formula gives $|\det(u,w)|$ for this hexagon. It contains the Voronoi cell of equal area. For an interval the cell is $[-1/2,1/2]$.

With $h=(h_A,h_B)$ and $\Gamma=\Gamma_A\oplus\Gamma_B$ this proves
\begin{equation}\label{Triangle_Products:strips}
 P\ \subseteq\ \Hex_A\times\Hex_B\times M,\qquad
 F\ \subseteq\ \{h\}\times M,\qquad
                    \Lambda\cap H=\Gamma.
\end{equation}
For the last assertion, translating $F$ into $P$ by all negatives of grid sites and taking differences gives
\[
 P-P\ \supseteq\ \operatorname{conv}(A-A)\times
                   \operatorname{conv}(B-B)\times(F-F).
\]
The two horizontal components of differences can be chosen independently. Each coset of $\Gamma$ in $H$ has a representative interior to this product. On a triangular block round both coefficients to $[-1/2,1/2]$, taking opposite signs at a double tie, so the sum has absolute value strictly less than one. On the interval just round to the nearest integer. Packing excludes any nonzero lattice point in $\inter(P-P)$.

The lattice in $H$ has full rank there, so the projection of $\Lambda$ to $M$ is a lattice. Call the sites with the same $M$-projection $p$ a group, restricting each time to the sites incident at the point or face in question. For $p$ in the projected lattice let $\phi(p)$ be its horizontal shift modulo $\Gamma$, well defined by \eqref{Triangle_Products:strips}. It is additive. A group incident at a point of $F$ consists of all horizontal choices nearest to $h$ in $\phi(p)+\Gamma$, paired with $p$. Necessity follows by \eqref{Triangle_Products:strips}. For sufficiency, from any one incident lift all other tied choices can be reached by individual block edge steps. At such a step the appropriate strip is tight, and the actual facet pairing gives the next tile. This also proves simultaneous occurrence along $F$ wherever any one lift of the group occurs.

On a triangular block $L$ there are one, two or three choices. Three choices have positions $L$ for zero shift, called an \emph{aligned triple}, or $2h_L-L$ for the other triple tie. Two choices differ by a block edge vector. On an interval there are two choices precisely for zero shift. We call a shift \emph{active on a block} if it is nonzero modulo the block lattice. No equality of the projection of $P$ with the product of two hexagons is needed.

\subsubsection{The formula from a scaling}\label{Triangle_Products:integrate}
Suppose a face $J\subset F$ carries a local scaling on $\D(J)$. Its scaled normals integrate to covectors $f(x)$ on sites, with $f(0)=0$, because the oriented sums vanish on all $2$-cells and the dual cell is a ball. For any two sites $x,y$ of $\D(J)$, set $C(x,y)=(P+x)\cap(P+y)$. A path in $\D(C(x,y))$ shows that $f(y)-f(x)$ annihilates differences of points of $C(x,y)$. In particular it annihilates $(x+y)/2-o$ for $o\in J$, by central symmetry of the contact. Expanding and using $f(x)(x)=2f(x)(o)$ and $f(y)(y)=2f(y)(o)$ from the pairs with site zero gives
\[
                       f(x)(y)=f(y)(x).
\]
The fixed grid has $f(a+b)=(\alpha a,\beta b,0)$ for $a\in A,b\in B$, identifying block vectors with covectors, for some $\alpha,\beta>0$. By the displayed symmetry and the within-group edge steps, every site $x$ has
\begin{equation}\label{Triangle_Products:scaling}
       f(x)=(\alpha x_A,\beta x_B,\mu_p),\qquad p=x_M,
\end{equation}
with a single $\mu_p$ for its whole group. The within-group steps are genuine dual edges since the displacements are actual facet vectors. In particular a cross edge from the grid to a group $p$ has row
\[
             (\alpha d_A,\beta d_B,\mu_p),
\]
where $d$ is its oriented displacement. If both blocks are active, both $d_A,d_B$ are nonzero, so this edge alone fixes the ratio $\alpha/\beta$.

\subsubsection{A product in the local fan}\label{Triangle_Products:aligned}
Suppose $\D(J)$ consists of the grid and one further group with zero shift on one block $L$. Every site then occurs in an aligned copy of $L$. In the tangent fan at a relative interior point of $J$ the chambers are products of the sectors for $L$ and chambers in the complementary space. Here is a direct justification. No facet can join different copies at different $L$ positions, since exchanging the positions gives a distinct pair with the same midpoint. The two contacts would have to agree, whereas a facet has just two incident tiles. A facet between copies at the same position translates to all positions. Its normal therefore annihilates $E_L$, since all those translated facets contain $J$. Within each copy all facets are the actual $L$ facets, whose normals vanish on the complementary space. Intersecting the defining halfspaces of each chamber proves the product assertion. The complementary fan occurs as an actual transverse fan by moving a short distance into the interior of an $L$ sector and staying at the apex in the complementary space.

\subsection{Cancellation on squares}\label{Triangle_Products:cancel}\label{Triangle_Products:ss3}
We first show why the only dual $4$-cells that can change the ratio on one square between two scalings are $\TT$, $\TI$ and $\OI$, where $I$ is an interval and $O$ an octahedron.

If a square lies in a dual square pyramid of the cell, its ratio is fixed by the connected set of triangles on the pyramid. Otherwise any incident dual $3$-cell of that square is a prism, since cubes are excluded. Use the preceding coordinates with the prism as $A+B$ and $B$ the interval. Let $J$ be the primal polygon of the dual $4$-cell, a facet of the three-face $F$ dual to the prism.

In this case $\D(J)$ has exactly two projected groups. We give the section argument, also used in \S\ref{Product_Cells:ss2}. The projection of $P$ onto $H$ equals $\Hex_A\times\Hex_B$ in this case. Indeed translating $F$ into $P$ gives three corners at both interval endpoints and inversion gives the remaining corners. All fibers over this product have full dimension in $M$, by convex interpolation. At base coordinate $h$, distinct groups have section cells with disjoint interiors in $M$. Otherwise take an interior point common to the two fibers. Any tight facet at that point annihilates $M$ and hence is a lift of a base facet, by the projection equality and dimension. For nearby generic horizontal coordinates, choose in each group the lift nearest to that coordinate. It is among the original ties. Its base inequalities are now strict, while the other inequalities stay strict. This contradicts disjoint tile interiors. Thus at a relative interior point of $J$ only one group can join the grid group. Indeed the grid fiber is $F$ in this affine space. It is the face cut out by the base corner, of the same dimension and containing $F$. Any other fiber through $J$ fills a one-sided neighborhood in $M$ there, since it is full-dimensional and contains $J$. At least one other group is necessary by the strict face inclusion.

If both shifts are active, some cross edge exists by connectivity. Formula \eqref{Triangle_Products:scaling} fixes the ratio on the prism and hence on the chosen square. If a shift is zero, the product description in Section~\ref{Triangle_Products:aligned} applies. With $L=A$ the complementary dual $2$-cell must be a triangle, since a square would give a cube with a side of $A$. With $L=B$ the complementary dual $3$-cell cannot have square faces, for the same reason. It is a tetrahedron or octahedron. This proves the assertion. In a $\TI$ or $\OI$ the relative scales of the edges of the three-dimensional factor are fixed by triangles, just as within each factor of a $\TT$.

At a primal vertex $v$ and any polygon through it, compare the two boundary scalings there on the polygon's dual $4$-cell. On a $\TT$ call their difference in the logarithm of the ratio the \emph{discrepancy}, up to the order of the two scalings. It is nonzero on all nine squares if nonzero on one.
\begin{lem}[Real square cancellation]\label{Triangle_Products:num2}\label{Triangle_Products:square}
If a $\TT$ at $v$ has nonzero discrepancy, then at each of its nine squares there is another $\TT$ at $v$ with nonzero discrepancy containing that square.
\end{lem}
\begin{proof}
Fix a square and order its two directions. Its link in the boundary of $\D(v)$ is a two-sphere. This is also seen by taking the dual of the vertex figure at $v$ in the primal four-face of the square. The link regions are dual $5$-cells and carry numbers equal to the logarithmic differences of the two square scales. Orient the sphere. Give a directed link edge the change of number across it from left to right. The sum of outgoing values at each link vertex vanishes by telescoping.

Only edges for the three product types above can carry nonzero values. Each joins two vertices for prisms through the given square. In $\TI$ and $\OI$ those prisms have the same axis. In $\TT$ their axes are the two different square directions. Sum the zero divergences over the prism vertices with one chosen axis. Only contributions from $\TT$ remain, with signs. A single nonzero one is impossible.
\end{proof}

\subsection{Labels of the polygon}\label{Triangle_Products:labels}\label{Triangle_Products:ss4}
From here on $A,B$ are both triangles and $F$ is the polygon dual to $G=A+B$. Write $[x]$ for parity in $\Lambda/2\Lambda$. The \emph{color} of two incident sites is $[x]+[y]$. Distinct sites at a point have distinct parities, since otherwise their contact midpoint is itself a lattice center. Equal colors imply lattice translates of contacts, and of the full sets of incident sites, because the contact midpoints differ by a lattice vector and are in the respective relative interiors. In particular an edge color determines its displacement up to sign. A square diagonal color forces the translated square, with either diagonal allowed.

Let $U$ be the span of the grid parities. It has dimension four since nine distinct parities cannot lie in a three-space. It is the direct sum of the two factor planes, and its fifteen nonzero colors are all grid edge or square diagonal colors. Let $W=(\Lambda/2\Lambda)/U$. The image of $[x]$ in $W$ is its \emph{label}. At any fixed point of $F$ sites of the same label have equal $M$-projection, by the grid colors. Conversely equal projection implies the same label by \eqref{Triangle_Products:strips}. Thus labels index the groups at the point. Group zero is precisely $G$. In computations within a coset of $U$ we choose a lift as origin. The two remaining parity coordinates belong to $\Gamma_A/2\Gamma_A$ and $\Gamma_B/2\Gamma_B$, since $\Gamma\cap 2\Lambda=2\Gamma$ by \eqref{Triangle_Products:strips}.

Say that an edge of $F$ \emph{uses} the nonzero labels of sites in its dual. An edge uses at least one label. Neighboring edges have disjoint label sets, since at their common vertex every lift of one group occurs simultaneously along $F$. A common site would then contain all of $F$ in its tile, by the face property. Hence an edge uses at most two of the three nonzero labels.

\begin{lem}\label{Triangle_Products:num3}\label{Triangle_Products:parallel}
If an edge $e$ uses a label $i$ with projected site $p$, any occurrence of $i$ on $F$ has projected site $p$ or $-p$. An occurrence off $e$ has projected site $-p$. Two edges using a label are parallel.
\end{lem}
\begin{proof}
Take one site of the label at each occurrence and pair each with the nine grid sites. The two sets of nine colors in a common coset of size sixteen overlap. Translate the contact of one matching pair onto the one at $e$. In $\D(e)$ a pair with label sum $i$ must be between the grid and the group of label $i$, since at least one of the other two labels is absent. This gives the assertion up to sign. Equal projection would give exactly the same lifts at both occurrences by \eqref{Triangle_Products:strips} and facet pairing. An occurrence off $e$ would force the extra tile to contain $F$.

For the parallelism assertion, a path in the dual of the matching contact at $e$, joining the two members of the pair, includes a facet joining a grid site to an exterior site. Its normal restricts nontrivially to $M$. A zero restriction would put all of $F$ in that facet, contrary to the exterior site. This restriction annihilates the direction of $e$ and by contact translation also that of the other edge.
\end{proof}

For each edge $e$ of $F$, there is a binary plane disjoint from the nonzero colors of pairs in $\D(e)$. Indeed the absence of a free direction gives, by \cite[Lemma~2.14]{G}, a dual triangle whose three facet normals are all nonzero on the direction of $e$. Its three colors form the nonzero vectors of a plane, and none can occur in $\D(e)$ by the contact rule. This plane is complementary to $U$. Projection along it into $U$ is injective on the sites in $\D(e)$, with the grid occupying a three-by-three rectangle in a four-by-four array of parities. Each other group occupies a Cartesian product, by the independent tie choices. Thus
\begin{equation}\label{Triangle_Products:bound}
 \text{no exterior group at an edge has two or more choices on both blocks.}
\end{equation}
Indeed any such product meets the grid. We will repeatedly use the converse form of the same free-direction test. If all facet colors in a binary hyperplane have normals annihilating one nonzero vector, the vector is free, since the three colors of any triangle sum to zero. A color represented by a nonfacet contact cannot occur as a facet color.

\subsection{Edges using one label}\label{Triangle_Products:one}\label{Triangle_Products:ss5}
Suppose $e$ uses one label with projected site $p$. If both block shifts are active, call $e$ active. A cross facet exists by connectivity and \eqref{Triangle_Products:scaling} fixes the ratio. Otherwise call $e$ inactive. In that case the exterior group is an aligned triple on one factor times a singleton on the other, by \eqref{Triangle_Products:bound}. Section~\ref{Triangle_Products:aligned} makes the dual a product of a triangle and a dual $3$-cell of four sites, hence a triangle times a tetrahedron. Conversely every product edge in $F$ is of this form, since the $\TT$ facets of that product take a triangular face of the tetrahedron and the whole triangle factor. Rectangular sides give the same triangle translated over the fourth vertex.

\subsubsection{Actual facets on the interface}
At a relative interior point of $e$, only the two groups $0,p$ occur. In the plane with horizontal coordinate $h$ they cover a small disk by two closed half-disks. Indeed the grid and $p$ lifts each share their sections, by facet pairing, and a cross facet cuts this plane in the line of $e$, by the nonzero restriction in Lemma~\ref{Triangle_Products:parallel}. Thus nearby interior points on opposite sides belong exclusively to the two respective groups. This persists for small changes of horizontal coordinate, by local finiteness. At generic $z\in H$ near $h$ each of the two groups has just one possible lift, with horizontal coordinate the nearest point to $z$ in its shifted lattice. A short transverse segment between the two sides gives a genuine cross facet between these lifts. In fact an open set in each side is covered by just its single tile, and the entire neighborhood in question by the two. They both contain $e$ since the lifts are among the original ties at $h$.

On a triangular block the local nearest-site diagram at $h_L$ for zero shift is a three-ray fan. A nonzero shift has no wall, a line, or the inverse three-ray fan. A line shares at most one of the original rays. For the inverse fan the original and opposite rays are distinct by nondegeneracy of the triangle. Consequently on an active block the differences of the two nearest choices change across at least two nonparallel unshared original rays. The changes are two different nonzero block parities. Thus the relative displacements have at least three different parities on that block. More precisely subtract any fixed lift of $p$ and reduce the two remaining coordinates modulo $2\Gamma_A,2\Gamma_B$. All combinations of the two sets of block choices arise as cross facet colors, by independent perturbations of $z_A,z_B$.

\subsubsection{Opposite occurrences}
For later use suppose two groups project to $p,-p$, respectively, and take representatives with block coordinates $y,z$ on a block $L$. Then $y+z\in\Gamma_L$. If the block shift is active,
\begin{equation}\label{Triangle_Products:parity}
                        y+z\notin 2\Gamma_L.
\end{equation}
Otherwise the average of $h_L-y$ and $h_L-z$ in $\Hex_L$ is $h_L$ minus a lattice vector, hence a hexagon vertex. Both points must equal that vertex, which gives zero shift.

\begin{lem}\label{Triangle_Products:num4}\label{Triangle_Products:paired}
If two edges both use just the same one label, they are active and their ratios agree.
\end{lem}
\begin{proof}
Their projected sites are opposite by Lemma~\ref{Triangle_Products:parallel}. Suppose one shift is zero on $A$. Then both groups are aligned on $A$ and singletons on $B$. Pair each group with the grid. This gives all four $A$ parities and three $B$ parities per group in the coset above the label. The triples of $B$ parities differ by \eqref{Triangle_Products:parity} and together cover all four. Thus every color above the label is represented at one of the parallel edges. Those colors together with $U$ form a binary hyperplane whose facet normals annihilate the common edge direction. This is impossible. The same holds interchanging factors.

Both edges are therefore active. The cross facet colors of each contain a product of at least three parities in each block, as just proved. The two products overlap since in each factor two triples in a four-element set intersect. The origin used for the coset can be taken as any fixed lift of $p$ on one side and its negative on the other. A common facet color gives a common displacement up to sign and the same facet normal up to scale and sign. Both block displacements are nonzero, so \eqref{Triangle_Products:scaling} gives the same ratio.
\end{proof}

\subsection{How another product can meet the grid}\label{Triangle_Products:meet}\label{Triangle_Products:ss6}
Two distinct $\TT$ cells at $v$ containing a common square meet in either that square or a prism. Indeed their intersection is a common face, by the dual incidence relation. In the prism case they share, say, $A+\{b_i,b_j\}$ for two rows of $B$. The other product supplies a translated copy of $A$ in an exterior group, over one new row, by its actual rectangular sides. In particular the $A$ shift of that group is zero.

In the square case choose the common corner as zero and write the second product as
\begin{equation}\label{Triangle_Products:new}
             \{0,a,t\}+\{0,b,s\},\qquad a\in A,\quad b\in B.
\end{equation}
The three sites $s,t,s+t$ have distinct nonzero labels, since none lies in the grid. Write $p=s_M$, $q=t_M$, $r=p+q$. If the label of $s+t$ occurs at either boundary edge through $v$, that edge also contains the site $s+t$ in its dual by simultaneous occurrence. Then its dual contains the whole square with corners $0,s,t,s+t$, since this is the dual of the contact between $0$ and $s+t$. This would use all three labels. Thus the two edges through $v$ use just one label each, with groups $p$ and $q$ respectively.

\subsubsection{An edge using two labels}\label{Triangle_Products:two}
Suppose a boundary edge $e$ uses labels $i,j$. Its neighbors use just the third label $k$ and are parallel by Lemma~\ref{Triangle_Products:parallel}. All possible edges are in two directions, so $F$ is a parallelogram. Its two $k$ edges are active with equal ratios, by Lemma~\ref{Triangle_Products:paired}.

Choose a representative of $k$ on each of the opposite edges and pair each with the grid. In the coset above $k$ these give two three-by-three rectangles. By \eqref{Triangle_Products:parity} their omitted rows differ and their omitted columns differ. Thus the uncovered positions are two, differing in both coordinates. A pair of sites from the $i$ and $j$ groups at $e$ must have one of these two colors. Otherwise translate the contact from a matching pair on a $k$ edge. Its dual includes a cross facet with nonzero restriction to $M$ annihilating the direction of that edge, as in Lemma~\ref{Triangle_Products:parallel}. This would have to annihilate the direction of $e$ as well. Hence each group at $e$ is a singleton, since two choices in one group differing on just one block, paired with a fixed site in the other group, give two colors differing on just that block.

Every used label now has both block shifts active wherever it occurs, by Lemma~\ref{Triangle_Products:parallel}. Thus there is no exterior aligned triple anywhere on this polygon. At either end of $e$ a second $\TT$ sharing a prism is impossible. A second $\TT$ meeting just in a square is also impossible, by the observation after \eqref{Triangle_Products:new}. Real square cancellation, Lemma~\ref{Triangle_Products:square}, makes the discrepancy zero at each end. The opposite edge gives the same conclusion if it uses two labels. If it uses one, its ends have no exterior aligned triple and are covered by Lemma~\ref{Triangle_Products:compare} below together with Lemma~\ref{Triangle_Products:square}. We count every two-label edge as active.

\subsection{Comparison at a shared square}\label{Triangle_Products:section}\label{Triangle_Products:ss7}
\begin{lem}\label{Triangle_Products:num5}\label{Triangle_Products:compare}
Suppose a second $\TT$ in $\D(v)$ meets $G$ exactly in a square, and both boundary edges of $F$ through $v$ are active. Their ratios agree.
\end{lem}
\begin{proof}
Use \eqref{Triangle_Products:new} and its notation. There are two one-label edges with projected sites $p,q$. Denote the coefficients \eqref{Triangle_Products:scaling} of their scalings by $\alpha_i,\beta_i$ and the exterior covectors by $\mu_i$, $i=p,q$. The restrictions $\mu_p,\mu_q$ are independent, since each is a nonzero covector annihilating the corresponding edge direction. Write $v=(h,y_0)$ and set
\[
                     x_1=\mu_p(y-y_0),\qquad x_2=\mu_q(y-y_0)
\]
for $y\in M$.

\smallskip\noindent\textbf{The four regions.}
At horizontal coordinate $h$ the four groups $0,p,q,r$ occupy the four quadrants near $v$ in the order
\[
       0:\ (-,-),\qquad p:\ (+,-),\qquad q:\ (-,+),\qquad r:\ (+,+).
\]
Indeed $0,s,t,s+t$ form a true square. Its opposite facets are translates, hence give the same two separating lines for the four groups in this section. All lifts of each group share their section at $h$. There are no other groups and the tiles cover the neighborhood, proving the assertion. In particular a point strictly inside one quadrant near $v$ is covered only by that group.

Take a small square in the $x_1,x_2$ plane centered at the origin, and perturb the horizontal coordinate to a generic $z$ close to $h$. Only the original four groups occur, by local finiteness, and each now has just one possible lift. Around each corner of the small square the same single group persists. Near the crossing of each side with the old separating line only the two adjacent groups can occur. By choosing the neighborhoods first and using compactness of the boundary away from them, we have exactly one transition per side. The existence of a true interface between the two corresponding lifts follows from an open segment crossing as in Section~\ref{Triangle_Products:one}. This argument works in every open chamber of the nearest-site diagrams near $h$. In particular it never assumes that arbitrary pairs of hexagon corners lift to points of $P$.

\smallskip\noindent\textbf{Rows on the four interfaces.}
For $i=p,q$ the near interface from $0$ to $i$ has oriented row
\begin{equation}\label{Triangle_Products:row}
          N(d)=(\alpha_i d_A,\beta_i d_B,\mu_i)
\end{equation}
by \eqref{Triangle_Products:scaling}. Here $d$ is the displacement of the selected lifts. The same formula holds on the far interface, from $q$ to $r$ for $i=p$ and from $p$ to $r$ for $i=q$, with the same normalization. To prove this, first take the known facet on the far interface translated across the square $0,s,t,s+t$. Its normal has nonzero restriction on $M$, so the relative interior of the facet projects onto open subsets of $H$ arbitrarily close to $h$. Its lifts consequently occur for a generic horizontal coordinate and satisfy \eqref{Triangle_Products:row} by translation. The oriented normals on the far interface always admit the normalization $\mu_i$. All lifts of each of the two groups contain the same open portion of the original interface ray at $h$ and occupy their respective sides there.

Move through the chambers of the two nearest-site diagrams for the far interface. At a generic shared wall the two sites change by the same vector, so the facet is translated and \eqref{Triangle_Products:row} persists. At a wall of just one diagram let the displacement change from $d$ to $d-u$, where $u$ is an oriented block edge vector. There is a true triangular ridge at the wall. Indeed, near an interior segment of the original interface ray only the two groups occur. Over the relatively open three-dimensional wall in $H$ the changing group has both tied lifts wherever it occurs, by facet pairing. The separating interface contains a segment in each such section. This gives dimension at least four and exactly three incident sites, hence codimension two. After normalization, the triangle relation and its midpoint identity give
\[
       N(d)-N(d-u)=c N_u,\qquad
                 N(d)(d-u)=N(d-u)(d),
\]
where $N_u$ is the Euclidean covector of $u$ in its block, extended by zero. For the second identity the two displacements either start at the same site or end at the same site, in which case reverse both. The equations yield $cN_u(d)=N(d)(u)$. The third site of the triangle is strictly intermediate in the $N_u$ direction, so $N_u(d)\ne0$. Substituting \eqref{Triangle_Products:row} determines $c$ as the coefficient of the block of $u$. This proves \eqref{Triangle_Products:row} for the new displacement. A generic path crosses only these wall types, proving the claim throughout.

\smallskip\noindent\textbf{Offsets of the two parallel pairs.}
Write
\[
 L_a(z_L)=\min_{\xi\in\phi_L(a)+\Gamma_L}\|z_L-\xi\|^2,\qquad
 \delta_L=L_r-L_p-L_q+L_0,\qquad L=A,B,
\]
where the subscript $a$ ranges over $0,p,q,r$ and $\phi_L$ denotes the shift on the indicated block. For each $i$ subtract the coordinate of the near interface from that of the far one, in $x_1$ for $i=p$ and $x_2$ for $i=q$. By \eqref{Triangle_Products:row} and the facet midpoint equations the two differences are
\begin{align}
 \Delta_p&=\mu_p(q)+\tfrac12(\alpha_p\delta_A+\beta_p\delta_B),\label{Triangle_Products:offset1}\\
 \Delta_q&=\mu_q(p)+\tfrac12(\alpha_q\delta_A+\beta_q\delta_B).\label{Triangle_Products:offset2}
\end{align}
For example the near $p$ interface has $\mu_p(y)=\mu_p(p)/2+
(\alpha_p(A_p-A_0)+\beta_p(B_p-B_0))/2$. On the far one the midpoint in $M$ moves by $q$ and the two distance differences become $A_r-A_q,B_r-B_q$. Both offsets vanish at $h$.

For generic $z$ the four regions of the small square are convex, with the four transitions on the boundary already described. They either meet in one point, or have two triple junctions joined by a segment separating a diagonally opposite pair. Indeed, after suppressing redundant vertices, Euler's formula gives $E=V+3$ for the number $E$ of interior edges and $V$ of interior vertices. Four edge ends are on the boundary, so $\sum_{\rm interior}(\deg-2)=2$. Each incident interface extends from its boundary transition to a junction since no pair has a second transition on the boundary. If there are two triple junctions they are connected by the remaining segment. In the one-point case both offsets are zero. In the other case the differences of the coordinates of the junctions are the two offsets up to sign. The joining interface has a fixed direction as long as the lifts and adjacency are fixed, since it comes from a facet of those two tiles. By avoiding the lower-dimensional images, a generic horizontal fiber meets each tiling face transversely or misses it. At a triple junction the three facet restrictions have a positive dependence and the two external lines are transverse, so the joining line is parallel to neither coordinate direction.

On each block there is an open sector where the gradient of $\delta_L$ is nonzero. Indeed $\delta_L$ is continuous piecewise affine. Each of the active shifts $p,q$ shares at most one of the three rays of the original fan. On a remaining ray $L_0$ has a nonzero derivative jump, and any simultaneous jump of $L_r$ has the same sign, since squared nearest distances minus the common quadratic term are minima of affine functions. Thus the gradient changes across that ray.

Choose the product of two such open sectors. The first offset has nonzero gradient there by \eqref{Triangle_Products:offset1}, so on a smaller open set it is nonzero. Pass to a still smaller open chamber on which the four lifts and the diagonal choice are fixed. Such chambers suffice because there are only finitely many faces and affine inequalities locally. The direction of the joining segment now makes the two offsets proportional by a nonzero constant. Differentiating \eqref{Triangle_Products:offset1}--\eqref{Triangle_Products:offset2} in the two independent blocks yields
\[
                 \frac{\alpha_p}{\alpha_q}
                   =\frac{\beta_p}{\beta_q}.
\]
This proves the lemma.
\end{proof}

\subsection{An aligned triple away from its edge}\label{Triangle_Products:hidden}\label{Triangle_Products:ss8}
At a vertex $v$ of $F$ call an exterior group \emph{hidden} if it occurs on neither boundary edge there. It may still have a label used on some other edge of $F$.

\begin{lem}\label{Triangle_Products:num6}\label{Triangle_Products:hiddenbound}
Suppose a hidden group has a label used on another edge. For either specified triangular factor, the group can supply a new $\TT$ along at most one of the three grid prisms consisting of that factor times a side of the other triangle.
\end{lem}
\begin{proof}
Specify $A$ and suppose the group supplies such a product. It contains an aligned $A$ triple. The case of an edge using two labels is excluded by Section~\ref{Triangle_Products:two}. Let $e$ use the hidden label and let $p$ be its projected site. By Lemma~\ref{Triangle_Products:parallel} the hidden group projects to $-p$. Its alignment on $A$ implies that the group at $e$ is aligned there too, and has a singleton on $B$ by \eqref{Triangle_Products:bound}. Write $z$ for that singleton's $B$ position, $B=\{0,u,w\}$, and $h'=h_B$.

First we exclude two or three $B$ choices in the hidden group. We are free to name any vertex of $B$ as origin, translating the grid and the point under consideration by that vertex. Choose a hidden lift $Y$ with $A$ position zero and $B$ position $y$. In the coset of the hidden label use $[Y]$ as origin. If $Z$ is the lift at $e$ with $A$ position zero, then $Y+Z\in\Gamma_B$ and its $B$ position is $y+z$. Pairing the group at $e$ with the grid therefore represents all four $A$ colors and the three relative $B$ positions
\begin{equation}\label{Triangle_Products:three}
                 [y+z]+\{0,[u],[w]\}
                 \quad\text{in }\Gamma_B/2\Gamma_B.
\end{equation}

If there are two choices, name them $y,y+u$. The common side of $\Hex_B$ and $\Hex_B+u$ has endpoints $h'$ and $u-h'$. Thus
\[
               y=t(2h'-u),\qquad 0<t<1.
\]
The lattice point $y+z$ is the nearest one to $h'+y$, since $z$ belongs to the opposite shifted group. This is $w$. Indeed $h'+y$ is on the open segment from $h'$ to $3h'-u$, and $3h'-u-w$ is interior to $\Hex_B$. To check the latter, its scalar products with $u,w,w-u$ are
\[
 \tfrac12\|u\|^2-u\cdot w,\quad
 \tfrac12\|w\|^2-u\cdot w,\quad
 \tfrac12(\|w\|^2-\|u\|^2),
\]
strictly within the three strip bounds. Formula \eqref{Triangle_Products:three} now omits $[u]$. For any $a,a'\in A$ the pairs
\[
                 (a+u,a'+Y),\qquad (a,a'+Y+u)
\]
have the same midpoint. They are distinct and all sites occur at $v$. This excludes a facet for every omitted color.

With three choices, the nonzero $B$ shift implies an inverse triple. Choose $y=2h'$ so the positions are $y-B$. Now $y+z=u+w$, by the same interior calculation at $3h'$. Formula \eqref{Triangle_Products:three} omits zero. For any $a,a'\in A$ the three pairs
\[
                         (a+b,a'+Y-b),\qquad b\in B
\]
have the same midpoint, again excluding a facet for every omitted color. In either case we have accounted for all colors above the label, each represented at $e$ or incapable of being a facet. Together with $U$ this makes the direction of $e$ free, a contradiction.

There remains a single hidden $B$ position $y$. Suppose it supplies products along two different sides of $B$. Their union gives actual edges from the new row to each of the three old rows at equal $A$ position. On each of the two triangles the old side has zero restriction to $M$. Since the triangles share a new edge, the corresponding cross normals restrict to one common line of covectors on $M$. These restrictions are nonzero because the new row is exterior. Pairing the hidden group with the grid gives all four $A$ colors and the three relative $B$ positions $\{0,[u],[w]\}$. At zero relative $A$ position at least one of these colors overlaps \eqref{Triangle_Products:three}. Thus one of the three cross facets has a translate at $e$, so all three restrictions annihilate the direction of $e$. The contacts at nonzero relative $A$ positions are square diagonals in the new products. Finally \eqref{Triangle_Products:parity} makes the two triples of $B$ positions distinct, so they cover all four. The direction of $e$ is again free. This contradiction proves the bound.
\end{proof}

\subsection{Agreement around the polygon}\label{Triangle_Products:ss9}
\begin{proof}[Proof of Theorem~\ref{Triangle_Products:main}]
Consider two adjacent active edges of $F$. A two-label edge has already been treated in Section~\ref{Triangle_Products:two}. Suppose the two edges use one label each and give different ratios at $v$. Lemma~\ref{Triangle_Products:compare} rules out any second $\TT$ meeting $G$ in just a square. By Lemma~\ref{Triangle_Products:square} every one of the nine squares must then be covered by other products sharing whole prisms. The nine squares of $G$ are indexed by pairs consisting of a side of $A$ and a side of $B$. Each prism covers one row or one column. Covering all nine requires all three rows or all three columns, since an omitted row and column leave their intersection uncovered.

Interchange factors so there are new products on $A$ times each side of $B$. The aligned copies of $A$ in these products cannot come from the two active groups. Thus all have the third label and come from one hidden group. Lemma~\ref{Triangle_Products:hiddenbound} shows that its label is unused on all edges of $F$.

The remaining two labels then give only two directions of edges. Thus $F$ is a parallelogram, with one label on each pair of parallel edges. The opposite ratios coincide by Lemma~\ref{Triangle_Products:paired}, so the discrepancy must be nonzero at all four vertices. At every vertex we therefore have a hidden group of the same unused label and three new $\TT$ cells as above. The chosen aligned factor may vary with the vertex.

At each vertex three such cells supply at least twelve different colors above the unused label, represented by contacts whose duals use only the grid and the hidden group. To verify the count, again call the aligned factor $A$. On the other factor each extra row used on a side of $B$ must be strictly intermediate between the levels of its endpoints in the corresponding edge normal. There cannot be exactly two tied $B$ rows. They would differ by a $B$ edge vector and hence take the extreme levels for that side, leaving no intermediate row. With a singleton row, the pairs to the old three rows give three distinct relative $B$ parities. With three rows they are $B$ or $2h_B-B$. For the side with endpoints $b_i,b_j$, the intermediate row has the index $k$ of the third vertex, since reversing the triangle reverses both extreme levels. Pairs from this row to the two endpoints, over all three sides, give the three distinct nonzero parities $[b_k+b_i]$ relative to the common shift of the triple. All four $A$ colors occur independently by the product. These are actual edges or square diagonals in the new cells, as claimed.

The sets of at least twelve colors at any two vertices intersect in the common coset of size sixteen. Both corresponding contact duals have just the two groups in question. Translating one contact onto the other shows that the hidden projected sites agree up to sign. One projected site cannot occur at two vertices. Its lifts would be the same by \eqref{Triangle_Products:strips} and the tie rule. At adjacent vertices this puts the unused label on an edge, and at opposite vertices it puts an exterior tile in the relative interior of $F$. At most two vertices are therefore possible, contradicting the required four. This proves adjacent agreement.

Finally, every inactive edge uses a label occurring on no other edge, by Section~\ref{Triangle_Products:two} and Lemma~\ref{Triangle_Products:paired}. If there is at most one inactive edge, adjacent agreement suffices. With two inactive edges the remaining edges can use just the third label, and two such edges agree by Lemma~\ref{Triangle_Products:paired}. With three inactive edges there are no further edges. Thus all active edges agree. Since the scalings were arbitrary, the argument also fixes the ratio at a two-label edge by comparison with its one-label neighbors. The independent change on a product edge follows from its product structure.
\end{proof}

\begin{cor}\label{Triangle_Products:num7}\label{Triangle_Products:geometry}
If $F$ has an inactive edge, each edge uses one label, all three labels occur and every inactive edge has an unpaired label. Two adjacent inactive edges force $F$ to be a triangle.
\end{cor}
\begin{proof}
Section~\ref{Triangle_Products:two} rules out two-label edges. With just two labels both would have to be paired for boundedness, contradicting Lemma~\ref{Triangle_Products:paired}. Two adjacent inactive edges leave only one possible label for all remaining edges. If there were more than one remaining edge, consecutive ones would be parallel.
\end{proof}
\par\endgroup

\section{One adjustment for four polygons}\label{sec:Product_Edges}
\begingroup
\renewcommand{\TT}{\Delta^2\times\Delta^2}
\noindent Work in dimension six, in the centered canonical lattice tiling by $P$. Assume $P$ is irreducible, has no free direction and has no cubical dual $3$-cell. Use positive scales on oriented unit facet normals. A local scaling of a dual cell makes their sums zero around each triangle and assigns equal scales to opposite square sides. By Section~\ref{sec:Edge_Stars_Revised}, at each primal edge $e$ we can make coherent choices on its dual $5$-cell. Indeed the choices on its $4$-dimensional boundary cells glue by subtracting additive constants in the logarithms. The differences on common $3$-cells are closed on the dual of the boundary four-sphere by telescoping at each $2$-cell, so they are exact. We call this a scaling at $e$.

A \emph{product edge} is a primal edge whose dual is a product of a triangle and a tetrahedron. All such products below are products of actual site sets and incidences. At a product edge, ratios of scales within a factor are fixed by the triangle equations. One can change the scale of an entire factor independently.
\begin{thm}\label{Product_Edges:num1}\label{Product_Edges:main}
The edge scalings can be chosen so that on every $\TT$ all scalings around its primal polygon give the same ratios. The choices can be made equivariant under lattice translations and center inversion.
\end{thm}

\subsection{Facts used from the polygon argument}\label{Product_Edges:ss1}
We specify the inputs from Section~\ref{sec:Triangle_Products}. For a polygon $F$ dual to a $\TT$ the binary space of the nine grid sites, after an origin choice, is four-dimensional. In the quotient of dimension two use the three nonzero classes as labels for exterior sites. These labels are distinct from the colors of a pair of sites, which use all six bits. The sites of one label incident to a given vertex of $F$ are called a group.

\begin{enumerate}
\item An edge of $F$ uses the labels of its incident exterior sites. Each label occurs on at most two edges, parallel when there are two. The groups occur simultaneously along $F$ whenever any one of their sites occurs. An edge at which one triangle factor can be rescaled independently is called inactive. It is precisely a product edge, and uses one label. Its exterior group consists of a translate of that triangle factor, called an aligned triple. Its label occurs on no other edge. If there is such an edge, every edge of the polygon has just one label, and all three labels occur. Indeed the two-label case in Section~\ref{sec:Triangle_Products} has no inactive edges.
\item All other edges of $F$ are active. Their scalings give the same ratio across the two factors of $\TT$. A single group at an active edge has neither shift zero, meaning there is no aligned triple in either factor.
\item Suppose a group occurs at a vertex of $F$ but on neither of the two edges there, and its label occurs on another edge. For a specified factor, this group can extend the grid to other $\TT$ cells along at most one of the three prisms consisting of that factor times a side of the other triangle. This is the restriction on a group with an aligned triple proved in Section~\ref{sec:Triangle_Products}. Such an extension necessarily contains that translated triangle of sites.
\item At a vertex of $F$ the difference in the two edge scalings on the grid must be zero if even one grid square belongs to no other $\TT$ at that vertex. In fact, this applies if all the other $\TT$ cells at one square have zero difference. This is real square cancellation from Section~\ref{sec:Triangle_Products}, applied with any valid choices of scalings.
\end{enumerate}

We recall that, if the only available edge labels on a polygon were two, both would have to occur twice by boundedness. More generally a polygon with an inactive edge and two further distinct unpaired labels is a triangle. A polygon with two inactive edges has either one or two other edges, all of the same third label. In the latter possibility those two edges cannot be consecutive since they are parallel.

\subsection{Transport between endpoints of a product edge}\label{Product_Edges:ss2}
Write the twelve sites at the product edge $e=vw$ as
\[
                 C=A+B,\qquad A=\{0,a,a'\},\quad
                 B=\{b_0,b_1,b_2,b_3\},\quad b_0=0.
\]

The two sets of directions are mutually annihilated by the other factor's normals, by translation across actual squares. Put $B_i=B\setminus\{b_i\}$. The four $\TT$ facets of $C$ are $G_i=A+B_i$, dual to polygons $F_i$.

The parity span $U$ of $C$ has dimension five. The three nonzero vectors of the plane $U_A$ of $A$ are edge colors. Modulo that plane the four sites of $B$ are distinct. If their sum were zero in this quotient, one pair color would equal another, or equal the sum of the other and an $A$ edge color. The former is impossible for a tetrahedron by the binary rectangle rule in Section~\ref{sec:Edge_Stars_Revised}. The latter identifies an edge color with a square diagonal. Thus the four projected parities are affinely independent. In particular the five directions generating $C$ are also independent over $\R$ by reduction in lattice coordinates.

For the rest of this section take parities modulo $U_A$, denoting the three-dimensional space $U/U_A$ by $W$. Write $d_i$ for the image of $b_i$, $I=\{d_0,d_1,d_2,d_3\}$, and
\[
                           \delta=d_0+d_1+d_2+d_3.
\]
Then $W$ is the disjoint union of $I$ and $I+\delta$. In the full parity space the colors between sites of $C$, including zero, are all of $U$ except the four above $\delta$.

Call sites at $v$ or $w$ not in $C$ exterior. Since $[C]+[C]+[C]=U$, the endpoint lemma of Section~\ref{sec:Edge_Stars_Revised} puts them in the other coset of $U$. In the binary quotient modulo $U_A$ choose a fixed origin for the exterior coset to identify it with $W$. Denote the nonempty sets of resulting exterior residues at $v,w$ by $S,T\subset W$, respectively. We are free to translate $S,T$ together. At the same time use a different, real projection, writing $\bar x$ for the image of a lattice vector in $\R^6/\lin A$. We display $b_i$ also for $\bar b_i$ when working in this quotient, where the four are still affinely independent.

There are three elementary rules for the exterior sites.
\begin{enumerate}
\item At one endpoint, sites of one residue have identical real projection. If residues differ by $d_i+d_j$ for $i\ne j$, the projections differ by $\pm(b_i-b_j)$. Indeed the full colors force translated grid edges or diagonals. We impose no rule for difference $\delta$.
\item All sites in one residue have a common shift on the $A$ plane modulo $\Gamma=\Z a+\Z a'$. Project onto this plane along the common kernel of the two independent $A$ normals. This projection is defined by the positive definite triangle calculation in \S\ref{Product_Cells:ss2}. Sites at the same endpoint with residues differing by any value other than $\delta$ have the same shift. All tied lifts in the $A$ plane occur by facet pairing. In fact $P$ projects to its Voronoi hexagon, the projected coordinate of $v,w$ is the circumcenter of $A$, and adjacent choices at a tie are exchanged by the actual facet vectors in $A-A$. A zero shift gives precisely the three aligned choices of $A$. The triangle lattice is saturated in its plane by \S\ref{Product_Cells:ss2}, applied to any grid prism.
\item Take exterior sites $x$ at $v$, $y$ at $w$. If the sum of their residues is $d_i+d_j$, including $i=j$, choose old sites $r\in A+b_i$, $s\in A+b_j$ with $[r]+[s]=[x]+[y]$. This is possible because $A+A$ in parity covers $U_A$. The two sites
\[
             x'=(x-y+r+s)/2,\qquad y'=(y-x+r+s)/2
\]
are exterior at $v,w$ respectively. This is endpoint transport in Lemma~\ref{Edge_Stars_Revised:num2}, applied in both directions. In particular $x'-y'=x-y$ and $x'+y'=r+s$.
\end{enumerate}

\begin{lem}\label{Product_Edges:num2}\label{Product_Edges:four}
At neither endpoint do the exterior projections contain a translate of all four $b_i$. Moreover $S\cap T=\varnothing$.
\end{lem}
\begin{proof}
First suppose a full translate $X+B$ occurs at $v$ in real projection. Its residues are a translate of $I$, by saturation of the triangle lattice. Choose the exterior origin to make them $I$.

There are no further residues at $v$. Indeed one of residue $\delta+d_i$ would have a projection differing from $X+b_j$, for each $j\ne i$, by $\pm(b_k-b_l)$, with $\{i,j,k,l\}$ the four indices. In the affine coordinates on $B$, after subtracting $X$, its coefficients on the three indices other than $i$ would be two $+1$ and one $-1$, yet the coefficient at each possible $j$ must be $+1$. This is impossible.

At $v$ consider the edge of $F_i$ other than $e$. Its exterior sites must come from $X+B_i$. To see this, take any lift above $X+b_i$. By the common shift and the tie rule all four rows with the same $A$ coordinate occur. Thus this lift has a neighbor above $X+b_j$ at displacement $b_j-b_i$ for each $j\ne i$. The normal from row $i$ to row $j$ is nonnegative on the direction from $v$ into $F_i$, since the grid tile of row $j$ stays present. It is strictly positive along the other edge of $F_i$. Otherwise the tile of row $i$ would occur there as well, whereas its intersection with $F_i$ is $e$. This excludes every lift above $X+b_i$ from that edge.

The remaining exterior sites are a single group modulo the grid $G_i$ and occur simultaneously. They consist of a whole aligned $B_i$ triangle at each tied $A$ position. By the polygon edge bound in Section~\ref{sec:Triangle_Products}, a group at an edge cannot have two choices on both factors. Thus there is just one $A$ position, and the adjacent edge is inactive with aligned factor $B_i$.

Now suppose some exterior residue occurs at both ends. Transport this pair using $i=j$ for each of the four indices. The formulas give all four translates at both ends, say $X+B$ and $Y+B$. Write the matched pair in projection as $X+b_i,Y+b_j$. Transport using all identical old row pairs shows
\[
          X=(X-Y+b_i-b_j)/2,\qquad Y=(Y-X+b_j-b_i)/2.
\]
Indeed a fixed nonempty finite set cannot equal a nontrivial translate of itself. Hence $X+Y=0$ and $i=j$. The residues at the two ends agree row by row. On each $F_i$ the two edges next to $e$ are therefore inactive with the same label. This contradicts the unpaired property. We have proved disjointness independently of the initial full-translate supposition.

It remains to exclude a full translate at just one end, say $S=I$ with projections $X+B$. Then $T\subseteq I+\delta$. Choose an exterior $y$ at $w$ with residue $\delta+d_j$. For each $i\ne j$ take $x$ projecting to $X+b_i$. Transport using the complementary indices $k,l$. The projection of $x'$ is
\[
            \frac{X-\bar y+\sum_m b_m-b_j}{2}=X+b_f,
\]
independent of $i$. The residue of $y'$ is $\delta+d_i+d_j+d_f$. This belongs to $I+\delta$ only if $f=i$ or $f=j$, and thus $f=j$ since $i$ varies. We obtain a site $y'$ of residue $\delta+d_i$ with $\bar y'=\bar y+b_j-b_i$. Repeating with this site in place of $y$ gives the same displayed left side, now required to equal $X+b_i$. This is impossible.
\end{proof}

\begin{lem}\label{Product_Edges:num3}\label{Product_Edges:uniform}
All exterior sites at $v$ have a common shift in the $A$ plane modulo $\Gamma$, and similarly at $w$. The two shifts are negatives of each other unless $S,T$ are singleton sets differing by $\delta$.
\end{lem}
\begin{proof}
The shift is constant except possibly when $S$ consists of precisely two residues differing by $\delta$, by rule 2 and connectivity of the complete graph minus opposite pairs on at least three vertices. Suppose these two shifts $p,s$ are distinct. For any exterior site at $w$ of shift $r$, both transports are available by disjointness. Their outputs at $v$ have shifts $p',s'$ in $\{p,s\}$ satisfying
\[
                 2p'=p-r,\qquad 2s'=s-r
                 \quad\bmod\Gamma.
\]
Hence $p',s'$ are distinct. Preserving $p,s$ would imply $r=-p=-s$. So they are interchanged and $r=p-2s=s-2p$ is fixed for every exterior site at $w$. But the two outputs at $w$ have distinct shifts $-p',-s'$, a contradiction. This proves uniformity at both ends. A single available transport now proves the assertion on opposite shifts.
\end{proof}

\subsection{Endpoints with nonzero shift}\label{Product_Edges:ss3}
Call $v$ \emph{aligned} for $e$ if its common exterior shift on $A$ is zero, and \emph{ordinary} otherwise. Denote by $f_i$ the other edge of $F_i$ at $v$.

\begin{lem}\label{Product_Edges:num4}\label{Product_Edges:three}
At an ordinary endpoint at most one $f_i$ is inactive on $F_i$.
\end{lem}
\begin{proof}
An inactive neighbor on $F_i$ must have an aligned $B_i$ triple, at just one $A$ position. Suppose there are two, say on $F_3$ and $F_2$. Their real projections have the form $X+B_3,Y+B_2$. Their residue sets are $I\setminus\{d_3\}$ and $t+(I\setminus\{d_2\})$ after a common choice of origin. The two triples have the same $A$ position, since their shift is common and all tied choices occur.

Use binary integers $(d_0,d_1,d_2,d_3)=(0,1,2,4)$ and set
\[
 L_0=\{0\},\qquad L_\delta=\R^6/\lin A,\qquad
 L_{d_p+d_q}=\{\pm(b_p-b_q)\}\quad(p\ne q).
\]
Rule 1 puts $Y-X$ in
\[
 \bigcap_{k=0,1,2}\ \bigcap_{l=0,1,3}
             \left(b_k-b_l+L_{t+d_k+d_l}\right).
\]
Substitution gives
\[
\begin{array}{c|cccccccc}
t&0&1&2&3&4&5&6&7\\ \hline
\text{intersection}&\{0\}&\varnothing&\varnothing&\varnothing&
 \varnothing&\varnothing&\{b_2-b_3\}&\varnothing.
\end{array}
\]
To check the table by hand, put $z=Y-X$. Whenever
$t=d_k+d_l$, rule 1 forces $z=b_k-b_l$. For $t=0,6$
this gives $0,b_2-b_3$, respectively, and substitution verifies
the remaining conditions. For $t=1$ the pairs $(k,l)=(0,1),(1,0)$
give opposite nonzero values. For $t=7$ the same pairs require
$z+b_1$ and $z-b_1$ both to lie in $\{\pm(b_2-b_3)\}$,
contrary to independence. For $t=2,3$, the pairs $(2,0),(2,1)$,
respectively, force $z=b_2,b_2-b_1$. In the first case the pair
$(0,1)$ requires $b_2+b_1\in\{\pm(b_2-b_1)\}$.
In the second the pair $(1,0)$ requires
$b_2-2b_1\in\{\pm b_2\}$. Both are impossible.
Exchanging the triples and interchanging indices $2,3$ excludes
$t=4,5$ in the same way.

The first possibility is excluded by Lemma~\ref{Product_Edges:four}. In the second one, the lifts over $Y+b_0$ and $X+b_0$ differ by exactly $b_2-b_3$. The facet normal for this step is strictly positive on the ray of $f_3$ from $v$, since the old tile of row 2 remains present while the one of row 3 does not. But the tile above $X+b_0$ must stay present on this ray against its neighbor above $Y+b_0$, requiring a nonpositive value. This contradiction proves the lemma.
\end{proof}

\begin{lem}\label{Product_Edges:num5}\label{Product_Edges:ordinary}
At an ordinary endpoint of $e$ there is a unique choice of the relative scale of $A$ and $B$ in $C$ that agrees with every adjacent active edge $f_i$ on $G_i$.
\end{lem}
\begin{proof}
Each active $f_i$ prescribes a unique relative scale, since triangle equations determine the ratios throughout the tetrahedron. Compare two prescriptions, from $f_i$ and $f_j$. Write $k,l$ for the two remaining indices. For each of the three sides $a_*$ of $A$ consider the square
\[
                     R=a_*+\{b_k,b_l\}.
\]
Among the $\TT$ cells in $C$ only $G_i,G_j$ contain it. Let $H$ be another $\TT$ at $v$ through this square. The intersection of two dual cells in a vertex star is a common face, by duality with the local tiling fan. Thus $H\cap C$ is either $R$ or a prism through it.

The square alone is impossible. With origin a corner of $R$, write $H=\{0,u,X\}+\{0,w,Y\}$ with $u,w$ along its sides. Then $X,Y,X+Y$ would all be exterior to $C$. The first two have sum in the old parity space and the third must be outside it. A shared prism $A+\{b_k,b_l\}$ is likewise impossible since its extension in $H$ would require an exterior aligned $A$ triple. Hence the shared prism must be $a_*+B_i$ or $a_*+B_j$.

In the first case the extension uses an aligned $B_i$ triple outside $C$. It cannot belong to the group at $f_i$, since that edge is active, or to that at $e$. Its label is the third one on $F_i$. That label occurs on the polygon by the unpaired property of $e$. Item 3 of the polygon argument now allows at most one choice of $a_*$. Similarly at most one is excluded by the second case. There remains a square through which the only $\TT$ cells are $G_i,G_j$.

Set the ratio on $C$ to agree with $f_i$. The discrepancy at $G_i$ is now zero, so real square cancellation makes the discrepancy at $G_j$ zero. This proves pairwise agreement and hence the assertion by Lemma~\ref{Product_Edges:three}.
\end{proof}

If both ends are ordinary, their prescriptions agree. Indeed each uses at least three of the four indices. On any common index the two active edges have the same ratio by the polygon argument.

\subsection{Aligned endpoints}\label{Product_Edges:ss4}
Let $L$ denote the primal four-face with dual $A$ at the origin. Write $\pi$ for projection to the $A$ plane along the common kernel of its two normals. Its value on $L$ is the circumcenter $h$ of $A$.

\begin{lem}\label{Product_Edges:num6}\label{Product_Edges:split}
If $v$ is aligned for $e$, the fan of tiles at $v$ splits as the product of the triangle fan and a four-dimensional fan in $\ker\pi$. Every edge of $L$ at $v$ is a product edge with triangle factor $A$. Every polygon of $L$ at $v$ is dual to a $\TT$, and every facet of $L$ there to a prism with triangle factor $A$.
\end{lem}
\begin{proof}
Every site in $\D(v)$ belongs to a triple $z+A$ with $\pi z=0$. This follows for exterior sites by the tie rule and holds for the original grid. A facet at $v$ between distinct triples must join corresponding positions. Indeed the projections at different positions meet only on a line segment in the common hexagon diagram. A facet projecting to a line would have its normal vanishing on $\ker\pi$ and would be a paired facet over a side of the hexagon, inside a single triple. A facet between corresponding positions is translated to facets between the other corresponding positions, still containing $v$, as both sites are incident there. Its normal therefore annihilates $\lin A$. The cones of each triple are consequently the three planar sectors times a common cone in $\ker\pi$, and the latter cones form a complete four-dimensional fan. Incidences are products since all cells are faces of tile cones.

Horizontal dual cells in this fan are actual dual cells of the tiling, seen by perturbation into an open triangle sector. For an edge of $L$ at $v$ the horizontal dual $3$-cell cannot have a square, as the product of that square with an edge of $A$ would give a cube. It is a tetrahedron or an octahedron. The latter would give $18$ sites at the primal edge, impossible by the nonfree bound of $16$ in Section~\ref{sec:Contact_Separation}. Similarly the polygon and facet cases have horizontal dual cells a triangle and an edge. These products are literal sums of site sets.
\end{proof}

\begin{lem}\label{Product_Edges:num7}\label{Product_Edges:both}
No product edge has two aligned endpoints.
\end{lem}
\begin{proof}
Suppose $e$ has two. For every polygon of $L$ through $e$, the side at each endpoint other than $e$ is inactive with the same aligned factor $A$, by Lemma~\ref{Product_Edges:split}. These three edges exhaust the polygon, since each uses its own unpaired label. On each of the two new edges the endpoint opposite $e$ is aligned as well. Indeed at that vertex the other new edge supplies an exterior triple with zero shift on $A$, and Lemma~\ref{Product_Edges:uniform} applies to the new edge.

The graph of edges of $L$ in which we move between consecutive sides of polygons is connected. This follows from connectivity of the edge graph and of the vertex figures. The argument propagates to all of $L$. In particular every facet of $L$ has dual a prism with triangle factor $A$.

Write $L=h+K$ with $K\subseteq\ker\pi$, and $Z=\pi P$ for the planar hexagon. At each facet of $L$ the joining edge of the prism gives a supporting facet of $P$ whose normal annihilates $\lin A$, because of the three translated equalities. Its restriction cuts out that facet of $L$, since on the dual side the joining edge together with the triangle spans the prism as a face. These supporting inequalities give $P\subseteq Z+K$. Conversely $P$ contains $h-z+K$ for all $z\in A$, by translation from the three tiles on $L$. Symmetry gives $-K\subseteq K$, hence equality. All six vertices of $Z$ therefore have the entire fiber $K$. Convexity gives $P=Z+K$, contradicting irreducibility.
\end{proof}

For a product edge with just one ordinary endpoint, Lemma~\ref{Product_Edges:uniform} gives singleton exterior residue sets at both endpoints. At the ordinary one no neighbor $f_i$ can be inactive, since a translated $B_i$ triple needs three distinct residues. Thus at that endpoint all four prescriptions apply.

\subsection{Comparison at consecutive inactive edges}\label{Product_Edges:ss5}
Give every product edge the ratio prescribed by its ordinary endpoints. The preceding lemmas show existence and uniqueness. At a polygon $F$ with grid $G$ we check the remaining comparisons, those between consecutive inactive edges $e,e'$ at a vertex $v$. Use $C=A+B$ for $e$ and $G=G_i=A+B_i$.

If $v$ is aligned for $e$, the other edge $e'$ is also aligned there with factor $A$, by Lemma~\ref{Product_Edges:split}. By Corollary~\ref{Triangle_Products:geometry}, $F$ is a triangle. Its third edge joins the other endpoints of $e$ and $e'$. Both are ordinary by Lemma~\ref{Product_Edges:both}, so all four prescriptions apply at each of them by the observation following that lemma. In particular, the third edge is active and prescribes the same ratio on $G$ for both $e$ and $e'$.

Suppose $v$ is ordinary for $e$. Then $e'$ has aligned factor $B_i$ in its product $C'$ and $v$ is ordinary for $e'$ too. To see the latter, the missing row $A+b_i$ supplied by $e$ consists of exterior sites for $e'$. They cannot have zero shift on $B_i$, as the group at $e$ has just a singleton in that factor. The uniformity lemma applies. At each product all three other $\TT$ facets thus have zero discrepancy at $v$, by Lemmas~\ref{Product_Edges:three} and~\ref{Product_Edges:ordinary}.

Fix a square $R$ of $G$. We claim every other $\TT$ through $R$ at $v$ is contained in $C$ or $C'$. Indeed a $\TT$ meeting $G$ in a prism must add a translated $A$ or $B_i$ triple. The first triple must belong to $C$ since $v$ is ordinary there, and the second must belong to $C'$ for the same reason. The whole $\TT$ is then a face of that product.

Suppose instead its intersection with $G$ is only $R$. Choose a corner of $R$ as origin and write the new $\TT$ as
\[
                      \{0,u,X\}+\{0,w,Y\}.
\]
The sites $X,Y,X+Y$ use the three distinct nonzero labels modulo the grid. Two of these labels belong to the groups at $e,e'$. Every site at $v$ of one of those labels occurs along the respective edge. The sum $X+Y$ cannot be such a site, since the contact of $0$ and $X+Y$ forces $X,Y$ there as well. Thus after interchanging names $X$ is in $C$ and $Y$ is in $C'$. As $0,X$ are adjacent, $X$ must be the missing tetrahedron site in the same $A$ position as $0$. Likewise $Y$ is the new site in the same $B_i$ position as $0$. Consequently $Y+B_i$ in these translated coordinates, together with $Y+X$, supplies an exterior translate of the whole tetrahedron $B$ at $v$, impossible by Lemma~\ref{Product_Edges:four}.

The claim proves that every other $\TT$ at $R$ has zero discrepancy. Square cancellation gives zero discrepancy for $G$. All comparisons on $F$ now agree, as adjacent active edges agree by Section~\ref{sec:Triangle_Products}, and at a mixed pair the inactive edge is ordinary there and follows the active prescription.

Choose initial scalings periodically, one per orbit. These comparisons hold on all polygon translates. The adjustment on a product edge changes just the relative scale between its two factors. All equations used are affine linear in logarithms of scales, so averaging with the centrally inverted family preserves them. This completes Theorem~\ref{Product_Edges:main}. \hfill$\square$
\par\endgroup

\section{Passing to one weight per facet pair}\label{sec:Cubical_Subcomplex}
\begingroup
\newcommand{\supp}{\operatorname{supp}}
We now explain how to recover a single weight for every opposite pair of facets. This argument applies in arbitrary dimension.

\subsection{Statement}\label{Cubical_Subcomplex:ss1}
Use the canonical face-to-face lattice tiling $P+\Lambda$ by a centered parallelohedron, as in \cite[\S2]{G}. Use actual dual incidences. A cell is cubical if its face lattice is that of a cube, including points and intervals. Here and below a dual square is a parallelogram. Use local logarithmic scalings on the edge occurrences of dual cells as in Section~\ref{sec:Scaling_Classes}. Thus exponentiating and multiplying the oriented unit normals gives zero cyclic sum around each triangle, and opposite square sides have the same positive scale. Agreement of two restrictions means that the logarithmic values agree up to an additive constant.

\begin{thm}\label{Cubical_Subcomplex:num1}\label{Cubical_Subcomplex:main}
Let $m$ be the maximum dimension of a cubical dual cell. Suppose $m+3\le k\le d$. On every dual $k$-cell suppose we have a local logarithmic scaling, equivariant under lattice translations. Assume that on each product $\Delta^2\times\Delta^2$ occurring as a dual four-cell, the restrictions from its incident $k$-cells agree. Then $P$ is affinely Voronoi.
\end{thm}
The necessity of the scaling conditions follows by pulling back Euclidean Voronoi normals using the affine realization. In particular, in the absence of cubical three-cells and in dimension at least five the choices on $5$-cells suffice.

We also prove a variant in which some of the highest-dimensional cubical cells can be allowed. We use the topological dual cellulation on $\R^d$, realized by dual blocks of the barycentric subdivision of the given tiling. Its cells are closed topological balls with spherical boundary. The subdivision by chains of dual faces is the same as the barycentric subdivision by chains of primal faces with the order reversed. All topological arguments will be made upstairs. This avoids assumptions that the quotient cellulation is regular or that the site sets form a geometric realization.

\subsection{The complex of noncubical faces}\label{Cubical_Subcomplex:ss2}
Let $\mathcal C$ be the union of all cubical dual cells. It is a subcomplex of dimension $m$. For $j\le d$ let $U_j$ be the simplicial complex whose vertices are the noncubical dual cells of dimension at most $j$ and whose simplices are chains of inclusions among these cells. Thus $U_j$ is a subcomplex of the barycentric subdivision.

\begin{lem}\label{Cubical_Subcomplex:num2}\label{Cubical_Subcomplex:top}
Under $m+3\le k\le d$, $U_k$ is connected and $H^1(U_k;\R)=0$.
\end{lem}
\begin{proof}
First $U_d$ is a deformation retract of $\R^d\setminus|\mathcal C|$. In each simplex of the barycentric subdivision discard all barycentric weights at cubical cells and renormalize the remainder, using the straight homotopy. This is well defined off $|\mathcal C|$ and agrees on shared faces of simplices. Since $\mathcal C$ has codimension at least three, this complement is connected and simply connected. For example, join two points by a generic polygonal path avoiding the subcomplex. Approximate a loop in the complement by a polygonal one there, and fill it by a piecewise linear disk in general position with respect to the subcomplex. The disk has dimension two, so misses it. Only finitely many simplices are involved on a compact neighborhood of the filling.

For $j>k$ the step from $U_{j-1}$ to $U_j$ adjoins, for each dual $j$-cell $D$, a cone on the complex $L_D$ of chains of its proper noncubical faces. These cones have disjoint interiors and meet only along the old complex. As before, $L_D$ retracts from the complement in $\partial D$ of the cubical subcomplex there. This boundary is a piecewise linear $(j-1)$-sphere and the subcomplex has dimension at most $m\le j-4$. Thus $L_D$ is connected and simply connected by the same general position argument. Coning each such complex preserves connected components and first homology, by the relative chain sequence for a cone. For an infinite family the relative simplicial chain complex is the direct sum of the separate cone pairs. Descending from $d$ proves the lemma.
\end{proof}

\begin{lem}\label{Cubical_Subcomplex:num3}\label{Cubical_Subcomplex:noncube}
Every noncubical cell of dimension at most $k$ has a triangular face. For each such cell $D$, the restrictions of all the incident $k$-cell scalings give the same differences between the logarithmic values on all edges belonging to triangles in $D$.
\end{lem}
\begin{proof}
Every cell of dimension at most $k$ lies in a $k$-cell, so it has a local scaling. By Theorem~\ref{Scaling_Classes:num1}, if it has no triangle its edge classes all give independent direct interval factors and it is cubical. Otherwise the difference of two scalings on $D$ is constant on each edge class, where the classes are generated by triangular faces and opposite square sides. For any two classes involving triangles, the same theorem provides an actual product of two triangles in $D$ witnessing both. On this product the restrictions in question agree by hypothesis, so the two class constants coincide.
\end{proof}

In this application of Section~\ref{sec:Scaling_Classes}, the dimension of $D$ can exceed six. Only the interval and triangle-product conclusions of that theorem are used.

\subsection{Removing transition constants}\label{Cubical_Subcomplex:ss3}
First average the input logarithmic scalings with their images under inversion $x\mapsto -x$. All their constraints are affine linear in the logarithms and preserved by inversion, so this preserves the hypotheses. For each vertex $D$ of $U_k$ choose a local scaling $h_D$ by restriction from an incident $k$-cell. Choose the restrictions periodically. Average again with their images under inversion to make the $h_D$ equivariant under both symmetries. Lemma~\ref{Cubical_Subcomplex:noncube} still applies to their differences on edges belonging to triangles.

On an inclusion $D\subset E$ in $U_k$ define
\[
                       c(D,E)=h_E(a)-h_D(a)
\]
using an arbitrary edge occurrence $a$ belonging to a triangle of $D$. Extend by reversal with a minus sign. Lemma~\ref{Cubical_Subcomplex:noncube} makes this independent of the choice. In a chain of three faces one can use the same triangular edge in all three comparisons, so $c$ is a real cocycle on $U_k$. It is invariant under lattice translations and inversion.

By Lemma~\ref{Cubical_Subcomplex:top} write $c(D,E)=p(E)-p(D)$. Under inversion $p$ changes by a constant, necessarily zero since the inversion has order two. Each translation changes $p$ by a constant, and conjugation by inversion replaces it by the inverse translation. Its constant is therefore also zero. The adjusted values $h_D-p(D)$ now agree on every triangular edge under inclusion, and are invariant under translation and inversion on corresponding occurrences.

In particular we have logarithmic values on the edges of every dual triangle. When triangles occur in one dual three-cell, these values agree with the restrictions of one local scaling on that cell. We next show that this gives one value per opposite pair of facets of $P$.

\subsection{Agreement at a fixed direction}\label{Cubical_Subcomplex:ss4}
Fix a signed facet vector $w$ of $P$, write $F_w=P\cap(P+w)$ and use its outward covector $\eta$ normalized by $\eta(w)=1$. Put $H=\{\eta=1/2\}$ and $\Delta=\Lambda\cap\ker\eta$. In the section by $H$, the sites of heights zero and one are paired across translates of $F_w$. Every other site of a tile meeting $H$ is at strictly intermediate height. The section cells are one copy of each paired facet and the full-dimensional intersections with the intermediate tiles. They tile $H$ face-to-face, since intersections are faces on restriction and the full-dimensional overlaps are just the indicated paired facets.

A section wall between a paired cell and an intermediate cell is an actual ambient ridge with triangular dual. Indeed a square containing a $w$-edge would have both other sites paired as well. Give each such wall the adjusted logarithmic value at $w$ on its triangle. These data are invariant under $\Delta$ and $x\mapsto w-x$.

At a codimension-two face of the section incident to a labeled wall, all incident labeled walls have the same value. It is a face of a paired facet, hence an ambient codimension-three face. Its dual three-cell contains all the triangles in question and their $w$-edges. On this three-cell the triangular occurrences have one assigned local scaling. In a tetrahedron, a square pyramid or an octahedron, all equal edge labels have equal scales. For a direct check, a tetrahedron has distinct directions. In a pyramid the repeated edges are opposite sides of its base. In an octahedron opposite edges have equal scales since central inversion gives another local scaling, which differs by a constant on the connected triangular faces, and the constant vanishes on applying inversion twice. A triangular prism has its corresponding triangular edges matched across squares. These are all possible three-cells with triangles by \cite[Theorem~2.7]{G}.

Prescribe an increment equal to the wall value when crossing from an intermediate cell into a paired cell, its negative in reverse, and zero between cells of the same type. Around each codimension-two face the increments sum to zero by the preceding equality and the alternation of entries and exits. Thus they integrate to a potential on the section cells, using the dual cellulation of the contractible space $H$. This potential is invariant under $x\mapsto w-x$ and under translations by $\Delta$, by the same conjugation argument as for $p$. All paired cells have one potential value since they are translates by $\Delta$.

To see that all intermediate cells at the labeled walls have a common potential value, translate two such wall triangles to $0,w,a$ and $0,w,b$. Put $g=\eta(a)$ and $h=\eta(b)$, both strictly between zero and one. When $g=h$ the two cells are translates by $\Delta$. When $g+h=1$ invert one in $w/2$ to get equality of heights. When $g+h>1$ invert both to reduce to $g+h<1$. In the last case the intermediate site $a+b$ gives a section cell adjacent to both. In fact $F_b$ reaches height $1/2$ since it meets $F_w$, and its minimum height is $h-1/2$ by central symmetry. Consequently $a+F_b$ meets $H$ in its relative interior. This gives the first adjacency and interchanging $a,b$ gives the second. The increments across these adjacencies are zero, as required.

The wall values are therefore a single constant. Every triangle with a $w$-edge gives such a wall after translation, so all occurrences of that label agree. This argument makes no assumption that $\Delta$ has full rank in the direction space of $H$.

\subsection{The metric and a local homology variant}\label{Cubical_Subcomplex:ss5}
For a label absent from all triangles choose any logarithmic value. Write $p_t=p_{-t}$ for the resulting values on all signed facet vectors and $n_t$ for the outward unit normal. Define $q_t=e^{p_t}n_t$. The oriented sum vanishes on every dual triangle by construction, and on every square by opposite-side cancellation. On the simply connected dual complex upstairs these covectors integrate to a function on the sites. Taking zero value at zero gives a homomorphism on $\Lambda$ by translation invariance of the increments. Extend it linearly to a map $Q$ with $Qt=q_t$.

The divergence theorem, using the centroids $t/2$ of the facets, gives
\[
   \vol(P) I=\sum_{\{\pm t\}} |F_t|\,t n_t^{T},
   \qquad
   \vol(P) Q=\sum_{\{\pm t\}} |F_t|\, e^{p_t} n_t n_t^{T}.
\]
Here $|F_t|$ is the facet area and the sums are over one representative per pair. Thus $Q$ is symmetric positive definite. The $Q$-Voronoi cell of $\Lambda$ is contained in $P$ by the inequalities at its facet vectors. Both have the lattice covolume, so they coincide. The map $Q^{1/2}$ gives the asserted affine realization, finishing the proof of Theorem~\ref{Cubical_Subcomplex:main}. \hfill$\square$

\begin{cor}\label{Cubical_Subcomplex:num4}\label{Cubical_Subcomplex:variant}
Assume $m\le d-3$, and choose $3\le k\le d$. For each noncubical dual $j$-cell $D$ with $j>k$, let $C_D$ be the cubical subcomplex in its boundary. Suppose
\[
      \widetilde H_{j-2}(C_D;\R)=
      \widetilde H_{j-3}(C_D;\R)=0
                     \qquad\text{for each such }D.
\]
Then the scaling and product agreement hypotheses of Theorem~\ref{Cubical_Subcomplex:main} at order $k$ still suffice. When $k=3$ the product condition is vacuous.
\end{cor}
\begin{proof}
In the proof of Lemma~\ref{Cubical_Subcomplex:top} only noncubical cells are added. By Alexander duality in the $(j-1)$-sphere $\partial D$, the two homology conditions are exactly the vanishing of reduced cohomology in degrees zero and one of its complement of $C_D$.
Thus each attaching complex $L_D$ is connected or empty and has zero first homology. Adding its cone preserves first homology and cannot merge different old components. This gives $H^1(U_k;\R)=0$ and at most one component, since $U_d$ is connected. If $U_k$ is empty there are no triangles and the metric argument works with arbitrary positive scales. Otherwise the rest of the proof applies directly. For $k=3$, a product of two triangles cannot be a face of any cell being compared, so the agreement in Lemma~\ref{Cubical_Subcomplex:noncube} requires no extra input.
\end{proof}

In particular if $m=2$, then order four suffices whenever the square subcomplex in the boundary of each dual five-cell has zero second real homology. Only that homology group requires a test, because for $j>5$ both indicated degrees exceed two. At order four every product of triangles is itself a maximal cell under consideration, so there is no separate compatibility condition. Nonvanishing homology in the variant would only leave a possible period for the particular geometric cocycle. One still has to compute or constrain that period.
\par\endgroup
\section{Proof of the six-dimensional theorem}
\begin{proof}
Center the six-dimensional tile as in Section~\ref{setup}. If it is
an affine product of two lower-dimensional parallelohedra, apply the
results through dimension five to both factors \cite[\S1 and
Theorem~4.1]{G}. In orthogonal coordinates the Voronoi cell of the
direct sum of their lattices is the product of the two cells.
If we are given a decomposition only as a product of polytopes,
the factors satisfy the Venkov--McMullen conditions by taking
products of faces in one factor with the entire other factor.
We may therefore assume indecomposability.

A free direction suffices by Corollary~\ref{Free_Directions:six},
and a cubical dual three-cell suffices by
Theorem~\ref{Cubical_Dual_Cells:main}. Exclude both cases from now on.

First let $J$ be any polygon of the tiling. A three-face of $\D(J)$
is a tetrahedron, octahedron, square pyramid or triangular prism.
If some such face is a prism, apply Theorem~\ref{Product_Cells:local}.
Otherwise Theorem~\ref{Four_Cell_Coherence:main} applies. In either
case the four-cell admits a local scaling.

Next fix a tiling edge $e$. Theorem~\ref{Edge_Stars_Revised:main}
allows us to choose the scalings on the four-dimensional facets of
$\D(e)$ so that their logarithms differ by constants on common
three-faces. In the cellulation dual to the boundary four-sphere of
$\D(e)$ put the difference, target minus source, on each oriented
edge. Around a two-cell all these differences can be evaluated
on a single edge of the common dual two-face, so their sum telescopes.
As $H^1(S^4;\R)=0$, these differences are differences of vertex
values. Subtracting the corresponding value from each logarithmic
scaling makes the restrictions agree. The facets containing any
given edge of $\D(e)$ are connected through their common three-faces
containing that edge, by the link. Thus the choices define one scaling
on $\D(e)$. We can do this separately for each translation orbit.

Theorem~\ref{Triangle_Products:main} gives the same relative scale
on any product of two triangles from all incident edges other than
those whose dual cells are a triangle times a tetrahedron.
Theorem~\ref{Product_Edges:main} handles those edges simultaneously.
Its inversion-invariant periodic choices give exactly the agreement
on products of two triangles required in
Theorem~\ref{Cubical_Subcomplex:main}. Indeed the maximum dimension
$m$ of a cubical dual cell is at most two, since any cube of higher
dimension contains a three-cube. We may therefore take $k=5$ in
$m+3\le k\le6$. The resulting single weight for each facet
pair gives the affine map and lattice of Proposition~\ref{metric}.
\end{proof}
\end{document}